\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={A Nash-Kuiper theorem for perfect fluids in general relativity},pdfauthor={Sebastian Drazsky}}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\ang}{\operatorname{ang}}

\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\ginv}{g^{-1}}
\newcommand{\uh}{\hat u}
\newcommand{\ufl}{\hat u_{\flat}}
\newcommand{\sg}{\sqrt{|g|}}
\newcommand{\Rp}{\mathcal{R}}
\newcommand{\Sp}{\mathcal{S}}
\newcommand{\Gp}{\mathcal{G}}
\newcommand{\Kd}{\mathcal{K}}
\newcommand{\Dc}{\mathcal{D}}
\newcommand{\qv}{\mathsf{q}}
\newcommand{\cm}{\mathsf{m}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\responsibility}[1]{#1}
\newcommand{\step}[1]{\par\addvspace{4pt plus 1.5pt}\noindent\emph{#1}\ }

\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=1.6em,itemsep=2pt,topsep=3pt}
\allowdisplaybreaks[1]
\begin{document}

\title[A Nash--Kuiper theorem for perfect fluids]{A Nash--Kuiper theorem for perfect fluids\\ in general relativity}
\author{Sebastian Drazsky}
\address{Independent researcher}
\urladdr{https://sebastiandrazsky.com}
\date{1 January 2027}

\begin{abstract}
We prove a Nash--Kuiper theorem for Einstein's equations with a perfect fluid, for every barotropic law with $\eps+p>0$. Let $g_0$ be a smooth Lorentzian metric and $J_0$ a smooth conserved timelike current. Suppose that the energy tensor of $g_0$ is $p\,g_0^{-1}+\kappa J_0J_0$ plus a positive definite tensor, $\kappa=(\eps+p)/n^2$, that its trace is $3p-\eps$, and that $J_0$ is longer than $n$. Then arbitrarily $C^1$-close to $g_0$ there is a $C^2$ metric that solves Einstein's equations exactly, at every point, for a perfect fluid with the given smooth energy density $\eps$, pressure $p$ and particle density $n$, and with a conserved current. The velocity is only continuous. Conversely, if such metrics converge in $C^1$ and their $\eps$, $p$ and $n$ converge locally uniformly to values allowed by the law, the limit satisfies the same conditions with non-strict inequalities. There are families of solutions that coincide on a given region and differ in density or pressure elsewhere. As applications, every stationary asymptotically flat vacuum field of positive mass, with or without symmetry, is outside a very large sphere exactly the field of a stationary body of dust, or of a fluid with any law from a large class (for the Kerr field and one stiff law outside this class such bodies were known), and every smooth solution of the Einstein--Vlasov system with particles of one mass and locally bounded velocities is a $C^1$ limit of dust solutions. The proof is a convex integration in the manner of Nash, with the metric itself as the potential of the energy tensor, to our knowledge the first for Einstein's equations with a fluid. For dust and all other laws determined by $3p-\eps$, a version with densities arbitrarily close to the given ones is verified in Lean~4.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The question}
In general relativity a spacetime is described by a Lorentzian metric $g$ on a four-dimensional manifold, and the matter in it by a symmetric tensor $T^{ab}$, the energy tensor. In units in which the gravitational constant and the speed of light are $1$, Einstein's equations are
\[
G^{ab}[g]=8\pi T^{ab},\qquad G_{ab}=R_{ab}-\tfrac12Rg_{ab}.
\]
Here $R_{ab}$ is the Ricci tensor and $R=g^{ab}R_{ab}$ the scalar curvature of $g$. The tensor $G$ is an expression in $g$ and its derivatives up to second order, linear in the second derivatives, and $\nabla_aG^{ab}=0$ holds for every metric. For a perfect fluid
\[
T^{ab}=(\eps+p)u^au^b+pg^{ab},
\]
with the energy density $\eps$, the pressure $p$ and the velocity $u$, a vector field with $g(u,u)=-1$. A \emph{law of matter} gives $p$ and the particle density $n$ as functions of $\eps$, and the current $nu$ of the particles is conserved, $\nabla_a(nu^a)=0$. Dust is the case $p=0$, $\eps=n$; radiation is the case $\eps=3p$.

Suppose now that the fluid moves on scales that are too small to be resolved. An observer who sees only averages finds a smooth metric whose energy tensor is \emph{not} that of a perfect fluid, because the unresolved motion acts like an additional stress. Which stresses can arise in this way? Stated for metrics: \emph{which smooth metrics are limits of exact solutions of Einstein's equations with a perfect fluid of a given law?}

Huneau and Luk ask for the high-frequency limits of solutions to the Einstein--Euler and the Einstein--massive Vlasov system in Problem 8.14 of their survey \cite{HuneauLuk2024survey}. In their setting the metrics converge uniformly, and the derivatives up to some order $K\ge1$ grow at most like the corresponding powers of the frequency; for $K=1$ the first derivatives stay bounded. We consider a smaller class than theirs with $K=1$: the metrics converge in $C^1$. For this class, and for fluids with velocities that are continuous but need not be more regular, we describe the limits up to the difference between strict and non-strict inequalities. In general we assume in addition that $\eps$, $p$ and $n$ converge locally uniformly.

\subsection{Results}
For dust the main result can be stated without further preparation. Products such as $J_0J_0$ are tensor products, and a symmetric tensor $A^{ab}$ is called positive definite if $A^{ab}\xi_a\xi_b>0$ for all covectors $\xi\ne0$. For a timelike vector field $J_0$ we write $|J_0|=(-g_0(J_0,J_0))^{1/2}$; for all other objects $|\cdot|$ is the Euclidean norm of the components.

\begin{theorem}[dust]\label{thm:dust}
Let $g_0$ be a smooth Lorentzian metric on an open set $\Omega\subset\RR^4$, $T_0=G[g_0]/8\pi$, and suppose that $n:=-\tr T_0>0$. Let $J_0$ be a smooth timelike vector field with $\nabla_aJ_0^a=0$, $|J_0|>n$, and
\begin{equation}\label{eq:dustcond}
T_0-\tfrac1n\,J_0J_0\quad\text{positive definite.}
\end{equation}
Then for every $\eta>0$ there are a metric $g\in C^2(\Omega)$ and a continuous vector field $u$, $g(u,u)=-1$, with
\[
G^{ab}[g]=8\pi\,n\,u^au^b\ \text{ at every point},\qquad \nabla_a(nu^a)=0\ \text{ in the sense of distributions},
\]
and $|g-g_0|+|\partial g-\partial g_0|\le\eta$. As $\eta\to0$, $\sg\,nu\to\sqrt{|g_0|}J_0$ in the sense of distributions.
\end{theorem}

The density $n$ of the exact solution is the given function. Only the velocity, and with it the curvature, oscillates. In a rest frame of $T_0=\mathrm{diag}(E,p_1,p_2,p_3)$ the condition $T_0>0$, $\tr T_0<0$ says $p_i>0$ and $E>p_1+p_2+p_3$. The energy tensor of a gas of massive particles without collisions has these properties. Small-scale motion of dust can therefore have the same effect on the averaged metric as the pressure of a hot gas.

Theorem~\ref{thm:dust} is the case of dust in Theorem~\ref{thm:B}, which holds for every barotropic law with $\eps+p>0$: radiation, laws whose sound speed passes through the value $c_s^2=\frac13$ of radiation, and laws with negative pressure are allowed. The conditions on $g_0$ and $J_0$ are then
\begin{equation}\label{eq:introsub}
T_0-p\,g_0^{-1}-\kappa J_0J_0>0,\qquad|J_0|>n,\qquad \kappa=\frac{\eps+p}{n^2},\qquad \tr T_0=3p-\eps ,
\end{equation}
where $\eps,p,n$ are given functions on $\Omega$, related by the law. The exact solution has exactly this energy density, pressure and particle density. If \eqref{eq:introsub} holds we speak of a \emph{strict subsolution}.

The inequalities are necessary up to strictness. If metrics $g_\nu$ of exact solutions converge in $C^1$ and their $\eps$, $p$ and $n$ converge locally uniformly to functions that are related by the law, then the limit of the metrics and a weak limit of the currents satisfy \eqref{eq:introsub} with $\ge$ (Theorem~\ref{thm:C}). For the metric alone, without the current, nothing has to be assumed about the densities if $p=c_s^2\,\eps+\mathrm{const}$ with a constant $c_s^2\ne\frac13$, dust included, or if the fluid is radiation. Such a statement also holds for many laws with variable $c_s^2$, for instance for $p=K\eps^\gamma$, $\gamma>1$, at densities with $c_s^2<\frac13$ (Proposition~\ref{prop:convex}). For dust and for radiation there are such statements with the current, too (Theorem~\ref{thm:D}). For the current of other laws the hypothesis cannot be omitted in general; Example~\ref{ex:stiff} shows this for $p=\eps$.

The solutions are far from unique. Theorem~\ref{thm:E} gives families of the cardinality of the continuum of solutions that coincide on a prescribed region, for instance for $x^0\le0$, and differ in density or pressure elsewhere. No two of them can be embedded isometrically into one spacetime in such a way that the embeddings agree on this region.

There are two applications. The first concerns an old question in relativity: which bodies can produce the Kerr metric? We show that every stationary asymptotically flat vacuum field with positive mass (precisely: every field of the form \eqref{eq:end}), without any assumption of symmetry, is outside every sufficiently large sphere exactly the field of a stationary body of perfect fluid. The law can be prescribed if $dn/n=d\eps/(\eps+p)$ and if at low density $0\le p\le K\eps^\gamma$ with $\gamma>\frac43$ and $c_s^2\ne\frac13$ (Theorem~\ref{thm:F}). For the Kerr metric itself the existence of a body of perfect fluid is not new. An earlier proof by the author \cite{Drazsky2026Kerr}, public since 29 December 2026, gives bodies with a smooth flow and the stiff law $p=\eps-\eps_s$, $\eps_s>0$ constant, in which the speed of sound is that of light. New here are the exterior fields without symmetry and the laws above, dust included, for which $c_s^2<\frac13$. The price is a velocity that is only continuous. Neither theorem contains the other; they are compared after Theorem~\ref{thm:F}. The second application is a statement about kinetic theory. Every smooth solution of the Einstein--Vlasov system with particles of one mass whose velocities are locally bounded is a $C^1$ limit of dust solutions. The proper density of the dust is minus the trace of the energy tensor of the gas, and the current of the dust converges to that of the gas (Theorem~\ref{thm:G}).

\subsection{The idea of the proof}\label{sec:idea}
Fix a constant covector $k$ that is not null, and a large number $\lambda$. Take a fast oscillation $g'=g+\lambda^{-2}H(x,\lambda\,k\cdot x)$. The metric changes by $O(\lambda^{-2})$ and its first derivatives by $O(\lambda^{-1})$, but $T[g]:=G[g]/8\pi$ changes by a quantity of order one, because $G$ is linear in the second derivatives. By the choice of $H$ this change can be any tensor $X(x,\lambda\,k\cdot x)$ that has mean zero in its last variable and satisfies $X^{ab}k_b=0$. (If $k$ is null this is false.) In this sense the metric is a potential of second order for the energy tensor, and the equation $\nabla_aT^{ab}=0$ holds automatically. In the construction of continuous solutions of the Euler equations one has to invert the divergence at this place, which is a main difficulty there. For bounded solutions De Lellis and Sz\'ekelyhidi \cite[Section 3]{DeLellisSzekelyhidi2009} also use a potential of second order; there it is an auxiliary object for the linear conservation laws, while here it is the unknown of the equation itself.

Let $T=p\ginv+\kappa JJ+A$ with $A>0$ be given. We write $A$ as a sum of terms $b\,\sigma ff$ with vector fields $f$, functions $\sigma\ge0$ and a factor $b$ that is equal or close to the factor $\kappa$ of $JJ$. To remove one of these terms we let the current run on a loop $\Gamma(\theta)$ in the plane spanned by $J$ and $f$, with mean $J$ and with $\int\Gamma\Gamma\,d\theta=JJ+\sigma ff$. All vectors of the loop have the same Lorentzian length, which means that the fluid keeps its proper density. We choose $X=b(\Gamma\Gamma-\int\Gamma\Gamma)$. Then
\[
T'-b\,\Gamma\Gamma=T-bJJ-b\,\sigma ff:
\]
the resolved flow has taken over this part of the stress. The covector $k$ has to annihilate $J$ and $f$. These are two linear conditions on a covector in four dimensions, so $k$ exists; it also exists in the stationary case, where there is the third condition $k(\partial_0)=0$. As $k$ annihilates the timelike vector $J$, it is spacelike. The ripples of the metric are therefore carried along with the mean flow of the fluid. They are not gravitational waves.

The length of $\Gamma$ is constant, so the trace of $X$ vanishes, and the trace $\tr T=3p-\eps$ is changed only by the small errors of the construction. If $3p-\eps$ determines the state of the fluid, that is, if the squared sound speed is nowhere $\frac13$, these errors need not be removed: we simply let $\eps$, $p$ and $n$ be the functions that belong to the new trace. The law of matter absorbs the error, and no differential equation has to be solved. For $c_s^2=\frac13$ this fails, since for $\eps=3p$ the trace is zero whatever $p$ is. Then the scalar curvature $R=-8\pi\tr T$ has to be corrected such that the trace of Einstein's equations holds exactly. The linearised scalar curvature maps ten functions to one, and its formal adjoint has a symbol that is injective for every covector $\xi\ne0$, null covectors included. This makes it possible to correct $R$ by a small change of the metric with compact support, unless the kernel of the adjoint obstructs it. The functions in this kernel correspond to the static potentials that obstruct local deformations of the scalar curvature in Riemannian geometry \cite{Corvino2000}. We remove them by a small change of the metric at the beginning. All this is more work (Section~\ref{sec:exact}), but it applies to all laws, and density, pressure and particle density keep exactly their prescribed values.

Finally, the metric is to be of class $C^2$ and the velocity continuous. As in the work of Nash the stress is therefore removed in infinitely many steps. In step $q$ the remaining stress is about $\tau_q$, a small energy density with $\tau_{q+1}=\tau_q/9$, and the velocity and the second derivatives of the metric change by a multiple of $\tau_q^{1/2}$, which is summable.

\subsection{Relation to earlier work}\label{sec:comparison}
\subsubsection*{Isometric embeddings and fluids in flat space}
Nash \cite{Nash1954} and Kuiper \cite{Kuiper1955a,Kuiper1955b} proved that a strictly short embedding into a Euclidean space can be approximated uniformly by isometric embeddings of class $C^1$, if the codimension is at least two (Nash) or one (Kuiper). Gromov built a general theory on the method \cite{Gromov1986,Spring1998}. De Lellis and Sz\'ekelyhidi carried it over to the incompressible Euler equations, first for bounded velocities \cite{DeLellisSzekelyhidi2009,DeLellisSzekelyhidi2010}, then for continuous and H\"older continuous ones \cite{DeLellisSzekelyhidi2013,DeLellisSzekelyhidi2014}; every exponent below Onsager's $\frac13$ was reached in \cite{Isett2018,BuckmasterDeLellisSzekelyhidiVicol2019}. The notion of a subsolution, a flow with an additional stress that stands for the unresolved motion, is theirs. For compressible flow, bounded entropy solutions are not unique \cite{DeLellisSzekelyhidi2010,Chiodaroli2014,ChiodaroliDeLellisKreml2015,Markfelder2021}, and neither are continuous ones \cite{GiriKwon2022}. Two results in flat space are close to Theorem~\ref{thm:B} in different respects. D\k{e}biec, Skipper and Wiedemann \cite{DebiecSkipperWiedemann2023} pass from a subsolution of the isentropic Euler equations to exact weak solutions with the same density, only the momentum being changed. Mao and Qu \cite{MaoQu2026} construct weak solutions of the compressible Euler equations with a momentum in $C^\gamma$ for every $\gamma<\frac13$. See also \cite{MaoQu2024,CarrilloFeireislGwiazdaSwierczewska2017}. That kinetic solutions are subsolutions for a fluid was observed by Brenier and Moyano for incompressible flow \cite{BrenierMoyano2022}; compare \cite{SzekelyhidiWiedemann2012}.

\subsubsection*{Small-scale structure in relativity}
Limits of metrics with small-scale oscillations were studied by Burnett \cite{Burnett1989} and by Green and Wald \cite{GreenWald2011,GreenWald2013}. There the metrics converge uniformly and their first derivatives stay bounded. Gravitational waves can then carry energy in the limit, and limits of vacuum metrics can contain massless matter \cite{HuneauLuk2018,HuneauLuk2024trilinear,HuneauLuk2025,GuerraTeixeira2025,Touati2025}. According to the preprint \cite{Alexandre2026}, which has not been refereed, the limit solves Einstein's equations with massless matter without collisions, as Burnett conjectured, whenever smooth vacuum metrics converge locally uniformly to a smooth metric and their first derivatives are bounded in $L^{\mathsf p}_{loc}$ for some $\mathsf p>3$; only vacuum metrics are treated there. Green and Wald allow matter that satisfies the weak energy condition, and they show that the effective energy tensor of the small-scale gravitational field is traceless. In our class the first derivatives converge, and this effective tensor is zero. The additional stress is contained in the weak limit of the energy tensors of the matter: each of these is the tensor of a fluid, their limit need not be. The pressure that arises here from dust is therefore no contradiction to the theorem of Green and Wald. Vacuum metrics are closed under convergence in $C^1$.

\subsubsection*{Curvature conditions}
Metrics with prescribed curvature conditions were constructed by small changes in $C^0$ by Lohkamp \cite{Lohkamp1994,Lohkamp1995}; see \cite{Nardmann2004} for pseudo-Riemannian metrics with prescribed scalar curvature. Several recent preprints treat the scalar curvature of Riemannian metrics by rapid oscillations. Wan \cite{Wan2026} proves that every metric whose scalar curvature is at least a constant $\kappa_0$ (with $\kappa_0\le0$ if the manifold is open) is a locally uniform limit, with bounded first derivatives, of metrics with scalar curvature equal to $\kappa_0$. This describes a closure exactly; Theorems~\ref{thm:B} to~\ref{thm:D} do so up to the difference between strict and non-strict inequalities. Touati and Wan \cite{TouatiWan2026} give a local version, in which the error of an oscillating ansatz is removed by a correction with compact support. Rifford and Mahamat \cite{RiffordMahamat2026} prescribe a lower scalar curvature exactly by changes that are small in $C^0$; for a mixed form of convex integration for relations of second order see \cite{AliouaneRiffordTheilliere2025}. In these papers there is one scalar equation, the metrics are Riemannian, and the limits are in $C^0$. Here the metrics are Lorentzian, the equation is that of the full Einstein tensor with a fluid, and the limits are in $C^1$. The operators in Section~\ref{sec:exact} follow an idea of Bogovskii. A general theory of such operators and their use for initial data are given in \cite{IsettMaoOhTao2025,MaoOhTao2023}, and other methods for the scalar curvature in \cite{Corvino2000,CorvinoSchoen2006}. An analogue of the theorem of Nash and Kuiper for the constraint equations of general relativity was announced by Luk, Mao, Oh and Tao in talks in autumn 2026. We know only the abstracts of these talks.

\begin{table}[t]
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.0cm}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}p{3.45cm}>{\raggedright\arraybackslash}p{3.0cm}@{}}
\toprule
& Nash, Kuiper & De Lellis, Sz\'ekelyhidi (continuous Euler flows) & Burnett; Green, Wald; Huneau, Luk & this paper\\
\midrule
unknown & map $v\in C^1$ & velocity $v\in C^0$, pressure & vacuum metrics (Green, Wald: also with matter) & $g\in C^2$, $u\in C^0$\\
equation & first order, holds pointwise & weak form & pointwise & second order in $g$, holds pointwise\\
subsolution & $g-Dv^{\mathsf T}Dv>0$ & $v\otimes v+P\,\mathrm{Id}+\mathring R$, stress $>0$ & none & $T-p\ginv-\kappa JJ>0$, $|J|>n$\\
convergence & $C^0$ & weak & $C^0$, $\partial g$ bounded & $C^1$; $T$ weakly\\
source of the limit stress & none & velocity & gravitational waves (massless) & velocity of the fluid (massive for dust)\\
\bottomrule
\end{tabular}
\medskip
\caption{Four problems with small-scale oscillations.}\label{tab:compare}
\end{table}

\subsubsection*{What is new}
Table~\ref{tab:compare} compares the settings. The scheme of convergence in this paper is that of Nash, and the relaxation is that of De Lellis and Sz\'ekelyhidi. We know of no earlier use of convex integration for a relativistic fluid, or for Einstein's equations with a fluid (searches up to 31 December 2026). New are, to our knowledge, that the unknown metric itself serves as the potential, that the law of matter absorbs the error in the trace, the description of the limits, and the applications. For Theorem~\ref{thm:F} there is a restriction: bodies of perfect fluid with the exterior field of Kerr, and of many other axisymmetric vacuum fields, were constructed in \cite{Drazsky2026Kerr} by a different method and for one stiff law. New in Theorem~\ref{thm:F} are the exterior fields without symmetry, the laws with $c_s^2<\frac13$, the metric of class $C^2$ across the surface, and the non-uniqueness. A single step is \emph{easier} here than for continuous incompressible flows, for the reason given in Section~\ref{sec:idea}. For readers who know Gromov's theory we add that his theorems on open ample relations do not apply directly: the relation is closed, it is not ample in the direction $k$, and the current must stay conserved.

\subsection{What the theorems do not say}\label{sec:limits}
The velocity is only continuous, and the proof gives no H\"older exponent for it. This is probably not only a defect of the method: according to a result that is announced in Section~\ref{sec:sharp} but not proved here, most strict subsolutions for dust are not limits of dust solutions with velocities in $C^{0,\alpha}$, $\alpha>\frac13$, in particular not of smooth ones. We make no statement about solutions with smooth initial data. The common past of the solutions in Theorem~\ref{thm:E} is itself only known to have the low regularity considered here, so no failure of determinism for smooth data is claimed, and nothing is said about maximal developments. ``Close'' always means close in $C^1$ in the given coordinates.

Dust in these solutions should not be called freely falling. The equation $u^a\nabla_au^b=0$ holds only in the form $\nabla_a(nu^au^b)=0$, and the flow lines of a continuous vector field need not be unique and need not be geodesics. In particular the bodies of Theorem~\ref{thm:F} are not models of stars. Their radius is not estimated, and the proof works only for very weak fields. The theorem says that the exterior field alone does not exclude a perfect fluid as its source. The motion takes place on all scales at once, down to arbitrarily small ones, so the model of a perfect fluid is used far beyond the range in which it describes matter. Whether such states occur in nature, whether they are stable, and whether they are limits for small viscosity is not discussed.

The theorems do show the following. Einstein's equations, the law of matter and the local conservation laws of energy, momentum and particle number, taken together at this regularity, do not restrict the averaged metric and the averaged current any further than the inequalities above, up to the case of equality.

\subsection{How to read this paper}
Section~\ref{sec:main} contains the definitions and all theorems, and the proofs follow in Sections~\ref{sec:loops} to~\ref{sec:vlasov}. The proof of Theorem~\ref{thm:A} for laws with $c_s^2\ne\frac13$ (Sections~\ref{sec:loops} to~\ref{sec:iteration}) uses only calculus and a covering lemma; Section~\ref{sec:exact} on the scalar curvature, which is needed for the other laws, can be skipped at first reading. Table~\ref{tab:order} lists the order of the choices. For conserved currents and laws parametrised by $3p-\eps$, dust included, Theorem~\ref{thm:A} has been checked completely in the proof assistant Lean, whereas Theorem~\ref{thm:B} has not been checked in this generality; Section~\ref{sec:ai} gives the details.

\section{Main theorems}\label{sec:main}

\subsection{Conventions}\label{sec:conv}
The signature is $(-,+,+,+)$, and $\Omega$ is an open subset of $\RR^4$ with coordinates $x^0,\dots,x^3$. Indices $a,b,c,\dots$ run from $0$ to $3$ and are raised and lowered with the metric in question; $\ginv$ is the inverse metric, $|g|=-\det g$. For every $C^2$ metric we \emph{define}
\[
T^{ab}[g]:=\frac1{8\pi}G^{ab}[g],\qquad \tr T:=g_{ab}T^{ab}=-\frac{R[g]}{8\pi}.
\]
Einstein's equations are then statements about $T[g]$. For vectors $v,w$ we write $vw$ for the tensor $v^aw^b$. A tensor $A^{ab}$ is \emph{positive definite}, $A>0$, if $A(\xi,\xi)=A^{ab}\xi_a\xi_b>0$ for all covectors $\xi\ne0$; $A\ge0$ is defined in the same way. For a timelike vector $J$ let $|J|=(-g(J,J))^{1/2}$ and $\uh=J/|J|$. For every other object $|\cdot|$ without an index is the Euclidean norm of the components. The timelike vector field $J$ defines the future. The equation $\nabla_aV^a=0$ is always meant as $\partial_a(\sg\,V^a)=0$ in the sense of distributions; for a continuous metric and a locally integrable $V$ this makes sense. Smooth means $C^\infty$. A function or tensor is \emph{independent of $x^0$} if all its components are; when this is used, $\Omega=\RR\times\Omega'$ with $\Omega'\subset\RR^3$. The vector $\partial_0$ need not be timelike. For functions $\eta$ that measure errors we write $\eta:\Omega\to(0,1)$; they are continuous, positive, and may tend to $0$ at $\partial\Omega$. The letter $\delta$, with or without an index, denotes small positive numbers, and $\chi$ smooth cut-off functions.

\subsubsection*{Angle, and the norm that belongs to a current}
The \emph{angle} $\ang(J,J')$ of two future timelike vectors is their hyperbolic distance, $\cosh\ang(J,J')=-g(\uh,\uh')$. (In relativity it is called the relative rapidity.) It satisfies the triangle inequality. For a timelike vector $J$ let $|\cdot|_J$ be the norm on tensors of every type that belongs to the positive definite inner product
\[
g+2\ufl\ufl,\qquad \ufl=g(\uh,\cdot).
\]
In an orthonormal frame with first vector $\uh$ it is the Euclidean norm of the components. If $\vartheta=\ang(J,J')$, then for every tensor $S$ with $m$ indices
\begin{equation}\label{eq:normchange}
e^{-m\vartheta}|S|_J\le|S|_{J'}\le e^{m\vartheta}|S|_J .
\end{equation}
For vectors this is seen in the frame in which $\uh'=\cosh\vartheta\,\uh+\sinh\vartheta\,e$: the two null directions of the plane of $\uh,e$ are stretched by $e^{\pm\vartheta}$, and the orthogonal directions are not changed. For covectors and tensors it follows by duality and by taking products. If $J/|J|$ stays in a compact set of timelike directions, $|\cdot|_J$ and $|\cdot|$ are equivalent.

\subsection{Laws and subsolutions}

\begin{definition}[law]\label{def:law}
A \emph{law} is an open interval $I$ with smooth functions $\eps,p,n:I\to\RR$ of a parameter $s\in I$ such that
\[
w:=\eps+p>0,\qquad n>0 .
\]
We put $\kappa:=w/n^2$.
\end{definition}

The parameter $s$ is used because each of $\eps$, $p$ and $3p-\eps$ can fail to be a good variable, for instance if the density is constant or if $c_s^2$ takes the value $\frac13$. For $J=nu$ the energy tensor of the fluid is $wuu+p\ginv=p\ginv+\kappa JJ$, and its trace is $4p-w=3p-\eps$. In the applications $n$ is the density of particles, and $dn/n=d\eps/(\eps+p)$. The proofs do not use this relation, but it matters for the interpretation. Where it fails, a \emph{smooth} fluid that satisfies both $\nabla_aT^{ab}=0$ and $\nabla_a(nu^a)=0$ has constant density along its flow lines and no expansion. That the theorems below give many solutions also for such laws is an effect of the low regularity. Nothing is assumed about the squared sound speed $c_s^2=dp/d\eps$, not even $0\le c_s^2\le1$. It is different from $\frac13$ exactly where $s\mapsto3p-\eps$ has a nonzero derivative (if $\eps'\ne0$).

\begin{definition}[strict subsolution]\label{def:sub}
A \emph{strict subsolution} for a law on $\Omega$ is a triple $(g,J,s)$ that consists of a smooth Lorentzian metric, a smooth timelike vector field and a smooth function $s:\Omega\to I$ with
\begin{gather}
\tr T[g]=3p(s)-\eps(s),\qquad \nabla_aJ^a=0,\label{eq:sub1}\\
A:=T[g]-p(s)\ginv-\kappa(s)JJ\ \text{ positive definite},\qquad |J|>n(s).\label{eq:sub2}
\end{gather}
If all this holds except perhaps $\nabla_aJ^a=0$, we speak of a strict subsolution \emph{without conservation}.
\end{definition}

By the first equation in \eqref{eq:sub1}
\begin{equation}\label{eq:trA}
\tr A=(4p-w)-4p+\kappa|J|^2=\kappa\,(|J|^2-n^2),
\end{equation}
which means that the second condition in \eqref{eq:sub2} says $\tr A>0$. For an exact solution $A=0$ and $|J|=n$. If $s\mapsto3p-\eps$ is injective, $s$ is determined by $g$ and need not be mentioned.

The tensor $A$ is the energy tensor of the unresolved motion. Suppose that at a point a fluid of fixed density has a fluctuating current $\mathsf j$ with $|\mathsf j|=n$ and the mean $J=\langle\mathsf j\rangle$. The mean energy tensor is then $p\ginv+\kappa\langle\mathsf j\mathsf j\rangle$, and
\[
A=\kappa\,\big(\langle\mathsf j\mathsf j\rangle-\langle\mathsf j\rangle\langle\mathsf j\rangle\big)
\]
is $\kappa$ times the covariance of the current. We call $A$ the \emph{stress}, although it also contains the energy of the unresolved motion. In a rest frame of $T=\mathrm{diag}(E,p_1,p_2,p_3)$ the condition $T>p\ginv$ is $p_i>p$, together with $E>-p$, and the trace says $E=\eps+\sum_i(p_i-p)$. The averaged matter has principal pressures that all exceed the pressure $p$ of the fluid, and the energy of the unresolved motion is $\sum_i(p_i-p)$.

\begin{example}\label{ex:laws}
\emph{Dust:} $p=0$, $\eps=n=s\in(0,\infty)$, $\kappa=1/n$. \emph{Radiation:} $p=s>0$, $\eps=3p$, $n=c\,p^{3/4}$ with a constant $c>0$; then the first equation in \eqref{eq:sub1} is $R[g]=0$, and $\kappa=4c^{-2}p^{-1/2}$. A gas of radiation need not have a conserved number of particles; here $n$ is, up to a constant factor, its entropy density. \emph{A cosmological constant} $\Lambda$ corresponds to $p\mapsto p-\Lambda/8\pi$, $\eps\mapsto\eps+\Lambda/8\pi$; this leaves $w$ unchanged and gives again a law.
\end{example}

\subsection{Exact solutions near subsolutions}

\begin{mainthm}[laws with $c_s^2\ne\frac13$]\label{thm:A}
Let a law with $\frac{d}{ds}(3p-\eps)\ne0$ on $I$ be given, a strict subsolution $(g_0,J_0,s_0)$ for it on $\Omega$, and a continuous $\eta_0:\Omega\to(0,1)$. There are a Lorentzian metric $g\in C^2(\Omega)$, a continuous $s:\Omega\to I$ and a continuous unit timelike vector field $u$ with
\begin{enumerate}
\item $G^{ab}[g]=8\pi\big[(\eps(s)+p(s))u^au^b+p(s)g^{ab}\big]$ at every point of $\Omega$;
\item $\nabla_a(n(s)u^a)=0$ in the sense of distributions;
\item $|g-g_0|+|\partial g-\partial g_0|+|s-s_0|\le\eta_0$, and $\sg\,n(s)u^a=\sqrt{|g_0|}J_0^a+\partial_b\beta^{ab}$ with a continuous antisymmetric $\beta$, $|\beta|\le\eta_0$; moreover $J_0$ is timelike for $g$ and $g(u,J_0)<0$, which says that $u$ and $J_0$ lie in the same half of the light cone;
\item if $\Omega=\RR\times\Omega'$ and $g_0,J_0,s_0,\eta_0$ are independent of $x^0$, then $g,s,u$ can be chosen independent of $x^0$.
\end{enumerate}
For a strict subsolution without conservation the same holds with $\partial_a(\sg\,n(s)u^a)=\partial_a(\sqrt{|g_0|}J_0^a)$ in place of \textup{(ii)}.
\end{mainthm}

\begin{mainthm}[all laws]\label{thm:B}
For every law, every strict subsolution $(g_0,J_0,s_0)$ and every continuous $\eta_0:\Omega\to(0,1)$ there are $g$ and $u$ as in Theorem~\textup{\ref{thm:A}} with $s=s_0$. The density, the pressure and the particle density of the exact solution are thus \emph{equal} to the smooth functions $\eps(s_0)$, $p(s_0)$, $n(s_0)$. The last sentence of Theorem~\textup{\ref{thm:A}} holds here, too.
\end{mainthm}

Theorem~\ref{thm:B} contains Theorem~\ref{thm:A}. The proof of Theorem~\ref{thm:A} is much shorter, however, and it gives more in Theorem~\ref{thm:E}(a). The formula with $\beta$ in (iii) says that the currents are close in a weak sense: by Stokes' theorem the number of particles that cross a fixed compact piece of a hypersurface with smooth boundary changes by at most a constant times $\sup\eta_0$. The version without conservation is of use when only the metric matters, see Proposition~\ref{prop:metricsub}. In \textup{(iv)} the function $\eta_0$ has to be independent of $x^0$: a metric that is independent of $x^0$ and satisfies (iii) with an $\eta_0$ that tends to $0$ for $x^0\to\infty$ would be equal to $g_0$.

If $\eta_0\le\dist(x,\partial\Omega)^2$ near $\partial\Omega$, then $g-g_0$, extended by $0$, is of class $C^1$ across $\partial\Omega$. Whatever $g_0$ is outside $\Omega$, for instance vacuum, is then not changed. Lemma~\ref{lem:boundary} says when the extension is of class $C^2$, and Lemma~\ref{lem:glue} that the current stays conserved.

\subsection{What is necessary}

\begin{mainthm}[limits, every law]\label{thm:C}
Let a law be given. Let $g_\nu\in C^2(\Omega)$, measurable functions $s_\nu:\Omega\to I$ and measurable unit timelike vector fields $u_\nu$ satisfy \textup{(i)} and \textup{(ii)} of Theorem~\textup{\ref{thm:A}} for $\nu=1,2,\dots$. Let $g_\nu\to g$ in $C^1_{loc}(\Omega)$ with a time-orientable $g\in C^2(\Omega)$, let the $u_\nu$ be future directed, and let $s_\nu\to s$ locally uniformly with a continuous $s:\Omega\to I$. Then $\tr T[g]=3p(s)-\eps(s)$, a subsequence of $J_\nu:=n(s_\nu)u_\nu$ converges weakly in $L^2_{loc}$ to a field $J\in L^\infty_{loc}$ with $\nabla_aJ^a=0$, and almost everywhere
\begin{equation}\label{eq:weaksub}
T[g]-p(s)\ginv-\kappa(s)JJ\ge0,\qquad |J|\ge n(s).
\end{equation}
\end{mainthm}

Let now $(g,J,s)$ be a smooth triple with a time-orientable $g$. If it is a strict subsolution, it is a limit in the sense of Theorem~\ref{thm:C}: take the solutions of Theorems~\ref{thm:A} or~\ref{thm:B} with $\eta_0=1/\nu$. If it is such a limit, it satisfies the conditions of Definition~\ref{def:sub} with $\ge$ in place of $>$. This describes the limits for every law, up to the difference between strict and non-strict inequalities. In Theorem~\ref{thm:C} the convergence of $s_\nu$ is a hypothesis; the proof uses only that $\eps$, $p$ and $n$ converge along $s_\nu$. For some classes of laws it can be dropped, in part only for the metric alone.

\begin{mainthm}[limits without a hypothesis on the densities]\label{thm:D}
Let $g_\nu\in C^2(\Omega)$ and $g_\nu\to g$ in $C^1_{loc}(\Omega)$, $g\in C^2(\Omega)$, $T=T[g]$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Affine laws, metric alone.} Let $p=c_s^2\,\eps+\mathrm{const}$ with a constant $c_s^2\ne\frac13$, for instance dust with or without a cosmological constant, or let $\eps$ be constant. Along such a law $p=\Pi(3p-\eps)$ with an affine function $\Pi$. If the $g_\nu$ satisfy \textup{(i)} of Theorem~\textup{\ref{thm:A}} with measurable $s_\nu,u_\nu$, then
\begin{equation}\label{eq:affine}
T-\Pi(\tr T)\,\ginv\ge0,\qquad \tr T\le4\,\Pi(\tr T).
\end{equation}
For dust this is $T\ge0$, $\tr T\le0$.
\item \emph{Dust with its current.} Let $g$ be time-oriented and $T[g_\nu]=n_\nu u_\nu u_\nu$ with measurable $n_\nu>0$ and future directed unit timelike $u_\nu$. Put $n:=-\tr T$. A subsequence of $n_\nu u_\nu$ converges in the sense of distributions to a field $J\in L^\infty_{loc}$, and
\begin{equation}\label{eq:dustcurrent}
n\ge0,\qquad n\,T-JJ\ge0,\qquad |J|\ge n\qquad\text{almost everywhere,}
\end{equation}
with $J=0$ where $n=0$. If all $n_\nu u_\nu$ are conserved, so is $J$. Conversely, let $g$ and $J$ be smooth, $J$ future timelike, $\nabla_aJ^a=0$, and let all inequalities \eqref{eq:dustcurrent} be strict everywhere. Then $(g,J)$ is a limit of this kind of solutions with conserved currents.
\item \emph{Radiation.} Let the $g_\nu$ solve Einstein's equations with $\eps_\nu=3p_\nu$ and continuous $p_\nu\ge0$, $u_\nu$. Then $\tr T=0$ and $T\ge0$. Conversely, every smooth time-orientable metric $g$ with $\tr T=0$ and $T>0$ is a $C^1_{loc}$ limit of $C^2$ solutions with $\eps=3p$, without conservation of $n$, and the pressure of all these solutions can be any prescribed smooth $p>0$ with $T>p\ginv$.
\item \emph{Radiation with its current.} Let $n=cp^{3/4}$, $c>0$. If in \textup{(c)} also $n(p_\nu)u_\nu\to J$ in the sense of distributions, then there is a measurable $\hat p\ge0$ with
\begin{equation}\label{eq:radcurrent}
\hat p^{1/2}\,(T-\hat p\,\ginv)\ge4c^{-2}JJ,\qquad |J|\ge c\,\hat p^{3/4}\qquad\text{almost everywhere.}
\end{equation}
Conversely, let $g$ and $J$ be smooth, $\nabla_aJ^a=0$, $\tr T=0$, and let at every point $x$ both inequalities \eqref{eq:radcurrent} be strict for some number $\hat p=\hat p(x)>0$. Then $(g,J)$ is a limit of this kind of solutions with conserved currents, whose pressures are all equal to one smooth function.
\end{enumerate}
\end{mainthm}

We add four comments. (1) Proposition~\ref{prop:convex} extends the first inequality of (a) to laws for which $p$ is a convex function of $3p-\eps$. (2) In (a) nothing is said about the current. For $p=\eps$ a limit of the currents can violate the inequality $|J|\ge n$ if the densities do not converge uniformly; see Example~\ref{ex:stiff}. The reason is that $n$ is a strictly concave function of $\eps$, as for all laws with $c_s^2>0$ and $dn/n=d\eps/(\eps+p)$. (3) The function $\hat p$ in (d) need not be the limit of the pressures, and as (c) shows, the limit metric does not determine the pressure. (4) In (d) the hypothesis $\tr T=0$ in the converse cannot be omitted, since it holds for all limits and does not follow from \eqref{eq:radcurrent}. For instance, let $T=\mathrm{diag}(1,\frac15,\frac15,\frac15)$, $c=1$, and let $J$ be at rest with length $N$. For $\hat p=0.15$ both inequalities are strict if $0.0582<N^2<0.1113$, but $\tr T=-0.4$.

For metrics alone, without a current, the existence of a subsolution is a purely algebraic condition.

\begin{proposition}\label{prop:metricsub}
Let $g$ be a smooth time-orientable metric on $\Omega$ and $s:\Omega\to I$ smooth with $\tr T[g]=3p(s)-\eps(s)$. A smooth $J$ for which $(g,J,s)$ is a strict subsolution without conservation exists if and only if $T[g]-p(s)\ginv$ is positive definite.
\end{proposition}

\begin{proof}
Necessity is clear from \eqref{eq:sub2}. Let $\bar T=T[g]-p(s)\ginv>0$. The two quadratic forms $\bar T$ and $\ginv$ can be diagonalised together, since $\bar T$ is definite: $\bar T=a_0e_0e_0+\sum_ia_ie_ie_i$ in an orthonormal frame, $a_0,\dots,a_3>0$, and $\tr \bar T=-a_0+\sum a_i=-w(s)$. The endomorphism $\bar T^{ac}g_{cb}$ has the eigenvector $e_0$ with the eigenvalue $-a_0<0$; the other eigenvalues $a_i$ are positive. The eigenvalue $-a_0$ is therefore simple, $a_0$ is a smooth function and $e_0$ spans a smooth line field, hence is a smooth vector field on $\Omega$ if we choose it future directed. Let $J=Ne_0$ with $\kappa N^2=w+\frac12\sum a_i$, where $\sum a_i=a_0-w>0$. Then $A=\frac12(\sum a_i)e_0e_0+\sum a_ie_ie_i>0$ and $\kappa N^2>w=\kappa n^2$.
\end{proof}

With Theorem~\ref{thm:B} and Theorem~\ref{thm:D}(a) this describes the metrics that can be approximated by metrics of dust if the conservation of rest mass is not required. Every smooth time-orientable metric with $T>0$ and $\tr T<0$ is a $C^1_{loc}$ limit of dust metrics, and every $C^1_{loc}$ limit of class $C^2$ satisfies $T\ge0$ and $\tr T\le0$.

\subsection{Locality and non-uniqueness}

\begin{mainthm}\label{thm:E}
Let $Z\subset\Omega$ be relatively closed.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let two strict subsolutions for the same law on $\Omega$ coincide on $Z$. In the situation of Theorem~\textup{\ref{thm:A}} the exact solutions for them, with the same $\eta_0$, can be chosen such that they coincide on $Z$, if $Z$ is the closure in $\Omega$ of its interior. In the situation of Theorem~\textup{\ref{thm:B}} this is possible if near every point of $\partial Z\cap\Omega$ the set $\Omega\setminus Z$ is, in suitable Cartesian coordinates of $\RR^4$, the region above the graph of a Lipschitz function. (Examples are a half-space and the outside of a ball.)
\item Let $\Omega$ be connected, $Z\ne\Omega$, and let $Z$ have interior points. Let $(g_0,J_0,s_0)$ be a strict subsolution for a law with $(\eps',p')\ne(0,0)$ on $I$. For every $\eta_0$ there is a family of solutions $(g,u,s)$, of the cardinality of the continuum, with $s$ smooth and with the properties \textup{(i)}, \textup{(ii)}, \textup{(iii)} of Theorem~\textup{\ref{thm:A}}, that all coincide on $Z$ and have the following property. If $g$ and $g'$ are the metrics of two different members, then $(\Omega,g)$ and $(\Omega,g')$ do not have $C^2$ isometric embeddings into one four-dimensional Lorentzian manifold with a metric of class $C^2$ that agree on $Z$. In particular there is no $C^2$ isometry $\Psi:\Omega\to\Omega$ from $g$ to $g'$ that is the identity on $Z$.
\end{enumerate}
In the stationary case both parts hold with $Z=\RR\times Z'$, solutions independent of $x^0$, and the condition in \textup{(a)} for $Z'\subset\Omega'\subset\RR^3$.
\end{mainthm}

The condition on the law in (b) holds for all laws $p=p(\eps)$ and all laws $\eps=\eps(p)$. If $x^0$ is a time function and $Z=\{x^0\le0\}$, the solutions in (b) are different continuations of the same past: there is no larger spacetime with a $C^2$ metric that contains two of them with their common past identified. Developments of the same initial data \cite{FouresBruhat1958,ChoquetBruhatGeroch1969} are compared in relativity in this sense. The non-uniqueness is not caused by signals that enter through $\partial\Omega$. Let the surfaces $x^0=\mathrm{const}$ be spacelike and let $Z$ be the complement of a small ball that lies just above $\{x^0=0\}$. If the ball is small and close enough to this surface, and if $\eta_0$ is small, it lies in the domain of dependence of a compact part of $\{x^0=0\}$ for all metrics of the family, and the solutions differ only there.

Two restrictions have to be kept in mind. The common past is only known to be of the low regularity of Theorem~\ref{thm:A}. And the solutions of the family differ in density or pressure; we do not claim that solutions with the same density and pressure can differ in this way.

\subsection{Applications}

\subsubsection*{Bodies with a given exterior field}
Consider a law $p=p(\eps)$ with
\begin{equation}\label{eq:lawL}
\begin{gathered}
p\ \text{smooth on }(0,\eps_1),\qquad 0\le p\le K_{\mathcal L}\,\eps^\gamma\ \text{ with }\gamma>\tfrac43,\qquad p'(\eps)\ne\tfrac13,\\
n=\eps\exp\Big(-\int_0^\eps\frac{p(\eps')\,d\eps'}{\eps'(\eps'+p(\eps'))}\Big),
\end{gathered}
\end{equation}
for some $\eps_1>0$. The formula for $n$ is the solution of $dn/n=d\eps/(\eps+p)$ with $n/\eps\to1$ for $\eps\to0$. This is a condition at low density only, as $\eps_1$ may be small; dust satisfies it. Let further
\begin{equation}\label{eq:end}
\begin{gathered}
g_{\rm end}=g_M+\mathsf k\ \text{ smooth on }\ \RR\times\{|x|>r_0\},\ \text{ independent of }x^0,\qquad T[g_{\rm end}]=0,\\
\partial^m\mathsf k_{00},\ \partial^m\mathsf k_{jl}=O(|x|^{-3-m}),\qquad \partial^m\mathsf k_{0j}=O(|x|^{-2-m})\qquad(m=0,1,2,\dots),
\end{gathered}
\end{equation}
where $g_M$ is the Schwarzschild metric of mass $M>0$ in isotropic coordinates,
\[
g_M=-\Big(\frac{1-M/2|x|}{1+M/2|x|}\Big)^2(dx^0)^2+\Big(1+\frac M{2|x|}\Big)^4|dx|^2 .
\]

This form is not a restriction. Call a vacuum metric on $\RR\times\{|x|>r_0\}$ \emph{stationary and asymptotically flat} if its components do not depend on $x^0$, if $g_{00}$ and $g^{00}$ are negative and bounded away from $0$, if the spatial part is positive definite, and if for some $\alpha>\frac12$ the components differ from those of the flat metric by $O(|x|^{-\alpha})$, with first and second derivatives $O(|x|^{-\alpha-1})$ and $O(|x|^{-\alpha-2})$. Every such metric with mass $M>0$ has the form \eqref{eq:end} in suitable coordinates. This is a consequence of the expansion at infinity of Beig and Simon \cite{BeigSimon1981,Kundu1981a}, for which we refer to the review \cite[Sections 2.3 and 3.1]{BeigSchmidt2000}. The following steps are needed. The components $g_{0j}$ become $O(|x|^{-2})$ after a change $x^0\to x^0+F(x)$ of the time coordinate, which removes a gradient; a parameter of NUT type does not occur, because the field is given on a product by a globally defined one-form. In suitable coordinates, which are harmonic for the conformal space metric up to a high order in $1/|x|$, the first terms of the expansion are those of the Schwarzschild metric, apart from terms with the dipole moment of the mass. This moment is removed by a translation, since $M\neq0$. The angular momentum then enters in $\mathsf k_{0j}$ and the quadrupole moment in $\mathsf k_{00}$. Finally the harmonic radius is replaced by the isotropic one, $r_{\rm harm}=r+M^2/4r$.

\begin{mainthm}[sources of stationary fields]\label{thm:F}
Let \eqref{eq:lawL} and \eqref{eq:end} hold. There is a number $R_0$, which depends on the field and on the law, such that for every $R\ge R_0$ there is a metric $g\in C^2(\RR^4)$, independent of $x^0$, with the following properties. For $|x|\ge R$ it is equal to $g_{\rm end}$. On $\RR^4$ it solves Einstein's equations at every point for a perfect fluid with the law \eqref{eq:lawL}, whose density is continuous on $\RR^4$, positive for $|x|<R$ and zero for $|x|\ge R$, and whose velocity is continuous for $|x|<R$; and $\nabla_a(nu^a)=0$ holds on $\RR^4$. The vector field $\partial_0$ is timelike everywhere. There is a family of the cardinality of the continuum of such metrics, no two of which are related by a $C^2$ isometry of $\RR^4$ that is the identity for $|x|\ge R$.
\end{mainthm}

This applies to the Kerr metric with $M>0$ and every value of its parameter $a$, the angular momentum divided by the mass; $|a|>M$ is allowed. We do not estimate $R_0$, and it is large. In numerical tests of the construction in Section~\ref{sec:bodies} for the Kerr metric and dust, with $\mathsf e=2$ and cut-off functions built from $\exp(-1/t)$, the required inequalities failed for $R=10^3M$. For $R=10^5M$ they held at all tested points if $a=0.9M$, but not if $a=3M$; for $R=10^6M$ they held in both cases. These numbers depend on the cut-off functions. The bodies of Theorem~\ref{thm:F} therefore have very weak fields, and nothing is said about sources of Kerr fields near a horizon.

There are vacuum fields as in \eqref{eq:end} whose only Killing fields are the multiples of $\partial_0$ \cite{Reula1989,Friedrich2007,Acena2009}. Since a Killing field that vanishes on an open set vanishes everywhere on a connected manifold, the corresponding bodies have no other Killing field either. The theorem also shows that the exterior field determines neither the law of matter nor the density profile.

\subsubsection*{Theorem~\ref{thm:F} and known results on stationary bodies}
For dust Theorem~\ref{thm:F} gives isolated stationary bodies without any pressure. There are several results that seem to exclude this. In Newton's theory an isolated, axially symmetric, rotating body of dust cannot be stationary; it collapses to a disk (see \cite{SchaudtPfister2001} and the introduction of \cite{Guerlebeck2009}). In general relativity stationary, axisymmetric, rotating dust was excluded under various assumptions: for asymptotically flat solutions whose density is positive everywhere \cite{Caporali1978}, for rigid rotation with homogeneous density \cite{Guerlebeck2009}, for large classes of rotating bodies under a condition on the potential \cite{Pfister2010}, and recently for dust that moves along the orbits of the two Killing fields of a circular spacetime (a preprint; its author states that it was produced by an AI system and that no human referee has checked the proofs) \cite{DAmbrosio2026}. Roos showed that rotating dust cannot be a source of the Kerr metric under his assumptions of symmetry \cite{Roos1977}. For slowly and rigidly rotating stars of perfect fluid with $0\le p\le\eps$ and a density that does not increase outwards, a Kerr exterior at small spin is excluded, by the expansion to second order in the spin, in \cite{PC8853} (a proof written by an AI system and not refereed). Stationary bodies of a viscous and heat-conducting fluid are axisymmetric \cite{Lindblom1976}, and static bodies of perfect fluid are spherical under conditions on the law \cite{BeigSimon1992,LindblomMasoodulAlam1994,MasoodulAlam2007}.

Theorem~\ref{thm:F} does not contradict these results. As far as we can judge (some of these papers were available to us only in abstracts), all of them assume more about the motion of the matter: that it is static, or follows the Killing fields, or is in thermal equilibrium, together with a certain regularity. Here the metric is independent of $x^0$, but the velocity of the fluid is only continuous and need not be a combination of Killing fields. In the construction it varies on arbitrarily small scales, and this motion supports the body, as the random motion of the stars supports a star cluster. Accordingly, if the exterior field is static but not spherical and the law satisfies the conditions of the theorems on static bodies, the interior is not static.

Roos \cite{Roos1976} constructed perfect-fluid sources of stationary axisymmetric vacuum fields, Kerr included, near a suitable boundary surface, not for a whole body; whether this can be continued to a whole body is discussed in \cite{Makino2019}. Whole bodies were constructed in \cite{Drazsky2026Kerr}, see below. Other known sources of the Kerr metric include disks \cite{Israel1970,BicakLedvinka1993} and fluids with anisotropic pressure \cite{HernandezPastoraHerrera2017}; see \cite{Krasinski1978} for the older literature.

\subsubsection*{An earlier proof for the Kerr metric}
In \cite{Drazsky2026Kerr} the author, also with the use of AI, answered Problem PC-46 of the platform Physics Commons, which asks for a rotating body of perfect fluid with the exterior field of Kerr. For every $a/M\ne0$ and all sufficiently small $M/R$ there is a stationary, axisymmetric body of radius about $R$ whose exterior is exactly the Kerr metric. The fluid has the law $p=\eps-\eps_s$ with a constant $\eps_s>0$, and $p>0$ inside. At the surface $p=0$, and the density jumps from $\eps_s$ to $0$; the metric is of class $C^1$ there and smooth on both sides. The velocity is smooth up to the surface. The fluid rotates and also circulates in the planes through the axis. The proof solves a free boundary problem by an iteration of Newton type and does not use convex integration. The existence of these bodies has also been proved in Lean, with a velocity of class $C^1$ up to the surface. A supplement, which has only a written proof, treats in the same way all stationary, axisymmetric vacuum fields with $M>0$ that are symmetric under reflection in the equatorial plane and have a convergent expansion on the axis; there the velocity is in general only Lipschitz continuous. These texts have not been refereed by a journal. That a meridional circulation can compensate the flattening by the rotation, and formal power series for such bodies, were already in the public work log of an earlier submission to the same problem by another author \cite{PC8853}.

Theorem~\ref{thm:F} neither contains these results nor follows from them. It adds the following. The exterior field needs no symmetry. The law can be any law as in \eqref{eq:lawL}, dust included; all of them have $p'(\eps)<\frac13$, while the speed of sound in \cite{Drazsky2026Kerr} is that of light. The density goes to zero continuously at the surface, and the metric is of class $C^2$ there. For one exterior field, one law and one radius there is a continuum of different bodies. On the other hand the law $p=\eps-\eps_s$ does not satisfy \eqref{eq:lawL}. The velocity in Theorem~\ref{thm:F} is only continuous, we do not claim that the body is axisymmetric if the exterior field is, and there is no formal proof. Whether the Kerr metric has a source with a smooth flow and a speed of sound below that of light is not answered by either text.

\subsubsection*{Collisionless matter}
Let $\mathcal H_x$ be the set of future unit timelike vectors at $x$ and $dv$ its invariant measure. A gas of particles of mass $1$ without collisions is described by a density $\mathfrak f(x,v)\ge0$, $v\in\mathcal H_x$, that is constant along geodesics. Its energy tensor and its current are $\int vv\,\mathfrak f\,dv$ and $\int v\,\mathfrak f\,dv$.

\begin{mainthm}[dust and gases]\label{thm:G}
Let $g$ be a smooth time-oriented metric on $\Omega$ and $\mathfrak f\ge0$ a continuous function on the bundle of the $\mathcal H_x$, $x\in\Omega$, such that over every compact subset of $\Omega$ its support is compact. Let
\[
T^{ab}=\int_{\mathcal H_x}v^av^b\,\mathfrak f\,dv,\qquad J_0^a=\int_{\mathcal H_x}v^a\,\mathfrak f\,dv\qquad\text{be smooth},\qquad \nabla_aJ_0^a=0,\qquad G[g]=8\pi T .
\]
Let $n=\int \mathfrak f\,dv$ and $\Omega_0=\{n>0\}$. There are metrics $g_\nu\in C^2(\Omega)$ and unit timelike vector fields $u_\nu$, continuous on $\Omega_0$, with
\[
G^{ab}[g_\nu]=8\pi\,n\,u_\nu^au_\nu^b\ \text{ at every point},\qquad \nabla_a(nu_\nu^a)=0\ \text{ on }\Omega,\qquad g_\nu=g\ \text{ outside }\Omega_0,
\]
$|g_\nu-g|+|\partial g_\nu-\partial g|\le1/\nu$ on $\Omega$, and $nu_\nu\to J_0$ in the sense of distributions.
\end{mainthm}

For a smooth solution of the Vlasov equation with velocities bounded on compact sets all hypotheses are satisfied. The Vlasov equation is used only through its consequences $\nabla_aT^{ab}=0$ and $\nabla_aJ_0^a=0$. The proper density of the dust is $n=-\tr T$. This is less than the density $|J_0|$ of the particles of the gas in their mean rest frame, and also less than their energy density. It follows that every smooth isolated body of collisionless matter with particles of one mass and bounded velocities, for which $T$ and $J_0$ are smooth across the surface, can be replaced by dust with the same exterior field. The body may be static, rotating or collapsing; for a static body we do not claim that the metrics $g_\nu$ are stationary. The distribution $\mathfrak f$ is not reproduced. Not even the exact metric of a gas determines it in general: according to the preprint \cite{Zou2026} there are infinitely many static solutions of the Einstein--Vlasov system that have the same metric, that of a perfect fluid, and different distributions of the velocities.

Smooth dust is a solution of the Einstein--Vlasov system in the sense of distributions \cite{Rendall1997}, and the initial data of collapsing dust can be approximated by data of a collisionless gas \cite{AndreassonRein2025}. That solutions of the Einstein--Vlasov system converge to dust in a singular limit is announced, as work of Feh\'ert\'oi-Nagy, in \cite[Section 1.5]{Smith2026}. Theorem~\ref{thm:G} is a statement in the opposite direction. Its converse is Theorem~\ref{thm:D}(b): limits of dust satisfy $T\ge0$ and $\tr T\le0$.

For massless particles there is an analogous statement. Let $\mathfrak f\ge0$ be a continuous density on the cones of future null vectors, with support as above, such that $T=\int vv\,\mathfrak f\,dv$ is smooth, $G[g]=8\pi T$, and $\mathfrak f(x,\cdot)$ is not identically $0$ for any $x$. Then $\tr T=0$ and $T>0$. By Theorem~\ref{thm:D}(c) $g$ is a $C^1_{loc}$ limit of solutions with a radiation fluid, without conservation of $n$.

\subsection{The current over long times}\label{sec:meaning}
The current is an additional restriction over long times. Let $g=-dt^2+t^{2\cdot0.6}|dx|^2$, a flat expanding universe. Its energy tensor has $E=1.08/8\pi t^2$ and the pressure $0.12/8\pi t^2$, so $T>0$, $\tr T<0$ for all $t>0$, and by Proposition~\ref{prop:metricsub} and Theorem~\ref{thm:B} it is a $C^1_{loc}$ limit of dust metrics if rest mass need not be conserved. A conserved homogeneous current has $J^0=N_0t^{-1.8}$. With $n=-\tr T=0.72/8\pi t^2$ the inequalities \eqref{eq:dustcurrent} give $n^2\le|J|^2\le(J^0)^2\le nE$. The quotient of the two bounds for $(J^0)^2$ is $E/n=1.5$, and $(J^0)^2t^4$ is proportional to $t^{0.4}$. Such a current therefore exists only on time intervals $[t_1,t_2]$ with $t_2/t_1\le1.5^{2.5}\approx2.76$. The physical reason is that a gas whose pressure remains proportional to its energy density during the expansion would have to convert rest mass into energy of motion.

\subsection{Remarks}\label{sec:remarks}
(1) \emph{Conservation laws.} In Theorems~\ref{thm:A} and~\ref{thm:B} energy, momentum and particle number are conserved locally and exactly, that is $\nabla_aT^{ab}=0$ and $\nabla_a(nu^a)=0$ in the sense of distributions. For flows without symmetry these are the usual conservation laws whose currents are functions of the density and the velocity only; plane-symmetric flows have infinitely many more \cite{LeFlochLeFloch2026}. They hold with equality, so the usual entropy inequality, which for a barotropic fluid is the balance of energy or of particles, does not select one of the solutions of Theorem~\ref{thm:E}. Laws that contain derivatives of $u$, such as the conservation of helicity and of circulation, have no meaning at this regularity.

(2) \emph{Weak-strong uniqueness.} On a fixed background a smooth flow is unique among weak solutions that satisfy an entropy inequality \cite[Section 6]{BeigLeFloch2014} (a sketch; see also \cite{LeFloch2013}, under the hypotheses given there). This is no contradiction to Theorem~\ref{thm:E}: the metrics of the family are different, and none of the solutions is known to be smooth. For the coupled system the question is open, see Section~\ref{sec:sharp}.

(3) \emph{Only three functions are used.} The proofs use a law only through the functions $p,w,n$ of $x$. In Theorem~\ref{thm:B} these may be any smooth functions with $w,n>0$ and $\tr T[g_0]=4p-w$.

\section{Loops}\label{sec:loops}

In this section $g$ is a Lorentzian inner product on $\RR^4$, $J$ is timelike, $f$ is a vector with $f^2:=g(f,f)>0$, and $\sigma\ge0$ is a number with
\begin{equation}\label{eq:Nstar}
N_*^2:=|J|^2-\sigma f^2>0 .
\end{equation}
We look for a loop $\theta\mapsto\Gamma(\theta)$ of vectors of \emph{constant length} with mean $J$ and $\int\Gamma\Gamma\,d\theta=JJ+\sigma ff$. Taking the trace of the second condition shows that the length must be $N_*$. So the loop has to stay on the hyperboloid $-g(P,P)=N_*^2$, and $J$, which lies above it, has to be its centre of mass. Figure~\ref{fig:loop} shows how this is done: the line through $J$ in the direction $f$ meets the hyperboloid in two points $P_-,P_+$, and the loop spends the right amount of time near each of them.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.75,>=Stealth]
  \draw[gray!60] (0,0)--(2.35,2.35);
  \draw[gray!60] (0,0)--(-2.35,2.35);
  \node[gray!80!black,font=\footnotesize,rotate=45] at (1.22,1.0) {light cone};
  \draw[thick,domain=-1.45:1.45,samples=80] plot ({sinh(\x)},{cosh(\x)});
  \node[font=\footnotesize,right] at (-1.88,2.2) {$-g=N_*^2$};
  \pgfmathsetmacro{\A}{1-0.0324}
  \pgfmathsetmacro{\B}{-0.522}
  \pgfmathsetmacro{\C}{-1.1025}
  \pgfmathsetmacro{\disc}{sqrt(\B*\B-4*\A*\C)}
  \pgfmathsetmacro{\sp}{(-\B+\disc)/(2*\A)}
  \pgfmathsetmacro{\sm}{(-\B-\disc)/(2*\A)}
  \coordinate (Pp) at ({\sp},{1.45+0.18*\sp});
  \coordinate (Pm) at ({\sm},{1.45+0.18*\sm});
  \pgfmathsetmacro{\ap}{ln(\sp+sqrt(\sp*\sp+1))}
  \pgfmathsetmacro{\am}{ln(\sm+sqrt(\sm*\sm+1))}
  \draw[line width=2.2pt,blue!60!black,domain=\am:\ap,samples=60] plot ({sinh(\x)},{cosh(\x)});
  \draw[dashed] ($(Pm)!-0.18!(Pp)$)--($(Pp)!-0.18!(Pm)$);
  \draw[->,thick] (0,0)--(0,1.45);
  \fill (0,1.45) circle (0.035) node[above left=-1pt,font=\small] {$J$};
  \fill[blue!60!black] (Pp) circle (0.045) node[above left=0pt,font=\small,black] {$P_+$};
  \fill[blue!60!black] (Pm) circle (0.045) node[above right=1pt,font=\small,black] {$P_-$};
  \draw[->,thick,red!70!black] (0,1.45)--(0.62,{1.45+0.18*0.62}) node[midway,above,font=\small] {$f$};
  \fill (0,0) circle (0.03) node[below,font=\small] {$0$};
  \node[blue!60!black,font=\footnotesize] at (0.4,0.86) {$\Gamma(\theta)$};
  \draw[->,gray] (-2.6,0.25)--(-2.6,0.85) node[above,font=\footnotesize,black] {$\uh$};
  \draw[->,gray] (-2.6,0.25)--(-2.0,0.25) node[right,font=\footnotesize,black] {$\hat e$};
\end{tikzpicture}
\caption{The plane spanned by $J$ and $f$. The loop $\Gamma$ runs back and forth on the thick part of the hyperbola and spends almost all of the time near $P_-$ and $P_+$. Its centre of mass is $J$. Its mean square exceeds $JJ$ by $\sigma ff$.}\label{fig:loop}
\end{figure}

\subsubsection*{The two points}
Since $J$ is timelike and $f$ is spacelike they are independent. Let $\hat e$ be the unit vector in $\spn(J,f)$ with $g(\hat e,\uh)=0$ and $g(\hat e,f)>0$. For $\sigma>0$ let $\bar a=g(J,f)/f^2$ and let
\[
r_\pm=-\bar a\pm(\bar a^2+\sigma)^{1/2}
\]
be the roots of $r^2+2\bar ar-\sigma=0$. Then $r_-<0<r_+$ and $r_+r_-=-\sigma$. The points $P_\pm=J+r_\pm f$ satisfy
\[
-g(P_\pm,P_\pm)=|J|^2-f^2(r_\pm^2+2\bar ar_\pm)=|J|^2-\sigma f^2=N_*^2 .
\]
On the segment between them $r^2+2\bar ar-\sigma\le0$, so $-g\ge N_*^2>0$ there. As $J$ lies on this segment, $P_\pm$ are future timelike. With the weights
\[
\mu_+=\frac{-r_-}{r_+-r_-},\qquad\mu_-=\frac{r_+}{r_+-r_-},\qquad\mu_++\mu_-=1,
\]
we have $\mu_+r_++\mu_-r_-=0$ and $\mu_+r_+^2+\mu_-r_-^2=-r_+r_-=\sigma$, hence
\begin{equation}\label{eq:twopoint}
\mu_+P_++\mu_-P_-=J,\qquad \mu_+P_+P_++\mu_-P_-P_-=JJ+\sigma ff .
\end{equation}
Let $\vartheta_\pm$ be the signed angles defined by $P_\pm=N_*(\cosh\vartheta_\pm\,\uh+\sinh\vartheta_\pm\,\hat e)$. Then
\begin{equation}\label{eq:sinh}
\sinh\vartheta_\pm=\frac{r_\pm\,g(f,\hat e)}{N_*},\qquad\vartheta_-<0<\vartheta_+ .
\end{equation}

\begin{lemma}[loops]\label{lem:loop}
Let $\mathcal Q$ be a compact set of quadruples $(g,J,f,\sigma)$ with $f^2>0$, $\sigma\ge0$ and \eqref{eq:Nstar}, and let $\eta_1>0$. There are a neighbourhood $\mathcal U$ of $\mathcal Q$ in the space of quadruples with $\sigma\in\RR$, a number $c_1>0$ and a smooth map $\Gamma:\mathcal U\times\RR/\ZZ\to\RR^4$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\int_0^1\Gamma\,d\theta=J$.
\item $\Gamma(\theta)$ lies in $\spn(J,f)$ and is future timelike, and $g(\Gamma,\Gamma)$ does not depend on $\theta$.
\item $\big|\int_0^1\Gamma\Gamma\,d\theta-JJ-\sigma ff\big|\le\eta_1$ on $\mathcal Q$.
\item $\Gamma\equiv J$ where $\sigma\le c_1$.
\item Where $\sigma>c_1$, $\ang(\Gamma(\theta),J)\le\vartheta_++|\vartheta_-|$ for all $\theta$.
\end{enumerate}
\end{lemma}

\begin{proof}
For a bounded measurable $1$-periodic function $\omega$ let $\omega_0$ be the number with $\int_0^1\sinh(\omega+\omega_0)\,d\theta=0$, that is $e^{2\omega_0}=\int e^{-\omega}/\int e^{\omega}$. Put $N_\omega=|J|/\int\cosh(\omega+\omega_0)$ and
\begin{equation}\label{eq:Gamma}
\Gamma=N_\omega\big(\cosh(\omega+\omega_0)\,\uh+\sinh(\omega+\omega_0)\,\hat e\big).
\end{equation}
Then (a) and (b) hold for every $\omega$, and $\Gamma$ is a smooth function of parameters if $\omega$ is. On a set of functions with $|\omega|\le\mathrm{const}$, the numbers $\omega_0$, $N_\omega$ and the tensor $\int\Gamma\Gamma$ are Lipschitz functions of $\omega$ in the norm of $L^1$. If $\omega=\omega_*$ is the step function with the value $\vartheta_+$ on $[0,\mu_+)$ and $\vartheta_-$ on $[\mu_+,1)$, then \eqref{eq:twopoint} gives $\omega_0=0$, $N_\omega=N_*$, and (c) with $\eta_1=0$.

It remains to make $\omega_*$ smooth, in $\theta$ and in the parameters, down to $\sigma=0$. Constants $K$ depend on $\mathcal Q$ only. On $\mathcal Q$ the $\vartheta_\pm$ are bounded, and $|\vartheta_\pm|\le K|r_\pm|$. So by \eqref{eq:twopoint} $\int\omega_*^2\le K\sum_\pm\mu_\pm r_\pm^2=K\sigma$. Let $c_1>0$. Where $\sigma\ge c_1$, $|r_\pm|=\sigma/|r_\mp|$ has a positive lower bound, so $\mu_\pm\ge\mu_{\min}(c_1)>0$. For $\delta<\frac14\mu_{\min}$ there is a function $\Phi_\delta(\theta,\mu)\in[0,1]$, smooth in $\theta\in\RR/\ZZ$ and $\mu\in[\frac12\mu_{\min},1-\frac12\mu_{\min}]$, that is equal to the indicator function of $[0,\mu)$ outside a set of $\theta$ of measure $2\delta$. Let $\chi:\RR\to[0,1]$ be smooth, $0$ on $(-\infty,c_1]$ and $1$ on $[2c_1,\infty)$, and
\[
\omega=\chi(\sigma)\,\big[\vartheta_-+(\vartheta_+-\vartheta_-)\Phi_\delta(\theta,\mu_+)\big].
\]
This is smooth in a neighbourhood of $\mathcal Q$, and $0$ for $\sigma\le c_1$, which gives (d).

\emph{Property (c).} For $\sigma\ge2c_1$ the distance of $\omega$ from $\omega_*$ in $L^1$ is at most $K\delta$, so the error in (c) is at most $K\delta$. For $c_1\le\sigma\le2c_1$ we have $\int\omega^2\le K(c_1+\delta)$, $|\omega_0|\le K\int|\omega|$ and $0\le\int\cosh(\omega+\omega_0)-1\le K\int(\omega+\omega_0)^2$, so $\int|\Gamma-J|^2\le K(c_1+\delta)$. As $\int\Gamma\Gamma-JJ=\int(\Gamma-J)(\Gamma-J)$ by (a), the error in (c) is at most $K(c_1+\delta)$. For $\sigma\le c_1$ it is $|\sigma ff|\le Kc_1$. Choose first $c_1$ and then $\delta$ small.

\emph{Property (e).} The function $\omega$ has values in the interval $[\chi\vartheta_-,\chi\vartheta_+]$. As $\int\sinh(\omega+\omega_0)=0$, $-\omega_0$ lies in the same interval. So the angle $|\omega+\omega_0|$ between $\Gamma$ and $J$ is at most $\vartheta_++|\vartheta_-|$.
\end{proof}

\section{One rank-one term}\label{sec:oneterm}

\subsection{States}\label{sec:states}
The iteration for Theorem~\ref{thm:A} and the one for Theorem~\ref{thm:B} differ in one point only: what is done with the trace of the energy tensor. We therefore treat them together.

\begin{definition}[state]\label{def:state}
A \emph{state} is a smooth triple $(g,J,s)$ on $\Omega$, $g$ a Lorentzian metric, $J$ a timelike vector field, $s:\Omega\to I$, with
\begin{equation}\label{eq:state}
\tr T[g]=3p(s)-\eps(s)=4p(s)-w(s).
\end{equation}
Nothing is required of $\nabla_aJ^a$. For $\eta:\Omega\to(0,1)$ a state $(g',J',s')$ is \emph{$\eta$-close} to $(g,J,s)$ if
\begin{equation}\label{eq:close}
|g'-g|+|\partial g'-\partial g|+|s'-s|\le\eta,\qquad \sqrt{|g'|}\,J'^a-\sg\,J^a=\partial_b\beta^{ab}
\end{equation}
with a smooth antisymmetric $\beta$, $|\beta|\le\eta$.
\end{definition}

As $\partial_a\partial_b\beta^{ab}=0$, the second condition implies $\partial_a(\sqrt{|g'|}J'^a)=\partial_a(\sg J^a)$. We work in one of two \emph{modes}.

\emph{Mode I (free trace), for Theorem~\ref{thm:A}.} The function $3p-\eps$ has a nonzero derivative, so we may use it as the parameter of the law. Then $3p(s)-\eps(s)=s$, and \eqref{eq:state} says $s=\tr T[g]$. Every smooth pair $(g,J)$ with $\tr T[g]\in I$ defines a state. (A bound for $|s-s_0|$ in the new parameter gives one in the old parameter.)

\emph{Mode II (fixed trace), for Theorem~\ref{thm:B}.} The function $s=s_0$ is given and never changed. The scalar curvature of all states is $R_*:=8\pi(\eps(s_0)-3p(s_0))$. It is also required that a certain linear differential equation has only the trivial solution on the sets of a fixed cover. This condition, called \emph{$\Dc$-free}, is defined in Section~\ref{sec:modeII} and plays no role until then.

\begin{proposition}[one term]\label{prop:one}
Let $(g,J,s)$ be a state, $\Dc$-free in mode II. Let $b>0$ and $\sigma\ge0$ be smooth functions on $\Omega$, $f$ a smooth vector field on a neighbourhood of $\supp\sigma$ with $f^2:=g(f,f)>0$ and $\sigma f^2<|J|^2$, and $\eta:\Omega\to(0,1)$ continuous. There is a state $(g',J',s')$, $\eta$-close to $(g,J,s)$, with $s'=s$ and $\Dc$-free in mode II, such that for $T=T[g]$, $T'=T[g']$
\begin{gather}
\big|T'-b\,J'J'-(T-b\,JJ-b\,\sigma ff)\big|\le\eta,\label{eq:one1}\\
\big||J'|^2-(|J|^2-\sigma f^2)\big|\le\eta .\label{eq:one2}
\end{gather}
If $g,J,s,b,\sigma,f$ and $\eta$ are independent of $x^0$, then $g',J',s'$ can be chosen independent of $x^0$.
\end{proposition}

The product $b\,\sigma ff$ is one term of the stress. After the step the current oscillates with $b\int J'J'\approx b\,JJ+b\,\sigma ff$, so the term has moved from the unresolved stress to the resolved flow.

\subsection{Proof of Proposition~\ref{prop:one} in mode I}\label{sec:proofone}
\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.0,>=Stealth]
  \begin{scope}
    \clip plot[smooth cycle,tension=0.8] coordinates {(-2.9,0.1) (-1.9,1.75) (0.3,2.0) (2.4,1.5) (2.9,-0.2) (1.6,-1.8) (-0.7,-1.95) (-2.4,-1.3)};
    \fill[blue!4] (-3.5,-2.5) rectangle (3.5,2.5);
    \foreach \i in {-14,...,14} {
      \pgfmathsetmacro{\y}{\i*0.3}
      \draw[blue!35] (-3.6,{\y+0.72})--(3.6,{\y-0.72});
    }
    \foreach \i/\dir in {-5/1,-3/-1,-1/1,1/-1,3/1,5/-1} {
      \pgfmathsetmacro{\yy}{\i*0.3+0.15}
      \ifnum\dir=1
        \foreach \x in {-2.2,-0.8,0.6,2.0} \draw[->,thick,red!70!black] ({\x-0.42},{\yy-0.2*(\x-0.42)})--({\x+0.42},{\yy-0.2*(\x+0.42)});
      \else
        \foreach \x in {-1.5,-0.1,1.3} \draw[->,thick,red!70!black] ({\x+0.42},{\yy-0.2*(\x+0.42)})--({\x-0.42},{\yy-0.2*(\x-0.42)});
      \fi
    }
  \end{scope}
  \draw[thick] plot[smooth cycle,tension=0.8] coordinates {(-2.9,0.1) (-1.9,1.75) (0.3,2.0) (2.4,1.5) (2.9,-0.2) (1.6,-1.8) (-0.7,-1.95) (-2.4,-1.3)};
  \node[font=\small] at (-2.95,1.55) {$U$};
  \draw[->,very thick] (3.55,-0.75)--(3.79,0.45) node[above,font=\small] {$k$};
  \draw[->,very thick,red!70!black] (3.6,-1.25)--(4.6,-1.45) node[right,font=\small] {$f$};
  \draw[<->] (3.75,1.55)--(3.83,1.94);
  \node[font=\footnotesize,right] at (3.9,1.75) {$\sim1/\lambda$};
  \fill (0,-0.02) circle (0.06);
  \node[font=\small,fill=blue!4,inner sep=1pt] at (0.32,0.17) {$x_U$};
  \draw[<->] (-2.85,-2.35)--(2.85,-2.35) node[midway,below,font=\small] {$\sim\rho$};
\end{tikzpicture}
\caption{One patch $U$, seen at a fixed time in the rest frame of $J$. The current is the mean current plus a shear flow in the directions $\pm f$, constant on the planes $k\cdot x=\mathrm{const}$. The metric oscillates with the same phase. The covector $k$ is constant in $U$ and annihilates $J$ and $f$ at the point $x_U$. The loop shrinks to the constant $J$ at the boundary of $U$.}\label{fig:patch}
\end{figure}

\step{Patches.} We use the following covering lemma of Ostrand \cite[Theorem 1]{Ostrand1965}: \emph{every open cover of an open subset of $\RR^d$, $d\le4$, has a locally finite open refinement that consists of five families of pairwise disjoint sets.} Let $\rho:\Omega\to(0,1)$ be a continuous function, small in a way to be fixed. Take a refinement of the cover of $\Omega$ by balls $B(x,\rho(x))$ whose closures are compact subsets of $\Omega$. Each of its sets lies in one of these balls. Number the sets $U_1,U_2,\dots$; every point lies in at most five of them. Let $\chi_i$ be smooth with compact support in $U_i$ and $\sum_i\chi_i^2=1$. Fix a neighbourhood of $\supp\sigma$ whose closure in $\Omega$ lies in the domain of $f$, and let $\rho$ be so small that every closed ball of the cover that meets $\supp\sigma$ lies in this neighbourhood. Nothing is changed in the $U_i$ whose closure does not meet $\supp\sigma$. If everything is independent of $x^0$, do this in $\Omega'\subset\RR^3$.

The sets are treated one after the other; Figure~\ref{fig:patch} shows one of them. In $U=U_i$ the term $b\,\chi_U^2\sigma ff$ is removed, $\chi_U=\chi_i$. Since $\sum\chi_U^2\sigma=\sigma$, the contributions add up. We write $(g^{(0)},J^{(0)},s^{(0)})$ for the state at the beginning of the proposition, and $(g,J,s)$ for the state immediately before $U$ is treated.

\step{Constants.} $O(\rho)$ means a bound $K_0\rho$, where $K_0$ is a function on $\Omega$ that is bounded on compact sets and depends only on $(g^{(0)},J^{(0)},s^{(0)})$, $b$, $\sigma$ and $f$. For instance $f(x)-f(y)=O(\rho)$ for $x,y\in U_i$ if $\overline{U_i}$ meets $\supp\sigma$: the set $U_i$ need not be connected, but it lies in a ball of the cover on which $f$ is smooth. The constant $K$ may depend on $U$ and on the state before $U$, but not on $\lambda$; $O_K(\lambda^{-1})$ is a bound of this kind. At every point at most five sets act, and by (a), (b), (e) in Lemma~\ref{lem:loop} each of them changes the direction of the current by a bounded angle and increases its length at most by a small error. So near $U$ all states that occur have values $(g,J)$ in a compact set that is given by the data on which $K_0$ may depend.

\step{Direction of the oscillation.} Fix $x_U\in U$. Let $k$ be a covector with constant components, of Euclidean length $1$, and
\[
k(J^{(0)}(x_U))=0,\qquad k(f(x_U))=0,
\]
and $k(\partial_0)=0$ in the case independent of $x^0$. These are at most three linear conditions on $\RR^4$, so $k$ exists. As $k$ annihilates a timelike vector, it is spacelike at $x_U$, and $k^2:=g^{ab}k_ak_b\ge1/K_0>0$ on $\overline U$ if $\rho$ is small. We claim that for $x\in U$
\begin{equation}\label{eq:ksmall}
|k(v)|\le\big(O(\rho)+O_K(\lambda_*^{-1})\big)|v|_J\qquad\text{for }v\in\spn(J(x),f(x)),
\end{equation}
where $\lambda_*$ is the least of the numbers $\lambda$ used in the sets treated before. Indeed, let $\mathsf d(x)$ be the distance of the vector $J(x)$ from the plane $\spn(J^{(0)}(x),f(x))$. The left side of \eqref{eq:ksmall} is at most $K_0(\rho+\mathsf d(x))|v|_J$, since $k$ annihilates $J^{(0)}$ and $f$ at $x_U$, and since $J$ and $f$ are uniformly independent. At the beginning $\mathsf d=0$. By (b) in Lemma~\ref{lem:loop} and by \eqref{eq:newcurrent} below, a set that acts at $x$ replaces $\mathsf d$ by at most $K_0(\rho+\mathsf d)+O_K(\lambda^{-1})$. At most five sets act at $x$. This proves \eqref{eq:ksmall}. We choose the $\lambda$ so large that the second error in \eqref{eq:ksmall} can be included in the first.

\step{The current.} Let $\Gamma(x,\theta)$ be the loop of Lemma~\ref{lem:loop} for the quadruples $(g,J,f,\chi_U^2\sigma)(x)$, $x\in\overline U$, with an error $\eta_1$. The hypothesis $\chi_U^2\sigma f^2<|J|^2$ is satisfied: by \eqref{eq:one2} for the sets before, $|J|^2$ is $|J^{(0)}|^2-\sum\chi_i^2\sigma f^2$ with the sum over these sets, up to arbitrarily small errors, and $\sigma f^2<|J^{(0)}|^2$. By (d) $\Gamma=J$ near $\partial U$ and outside $\supp\sigma$. Let $\mathcal Y(x,\theta)$ be the periodic primitive in $\theta$, of mean $0$, of $\sg(\Gamma-J)$, which has mean $0$ by (a). Let $\ell$ be the constant vector that has the same components as $k$. Then $k(\ell)=1$, the components of $\ell$ are at most $1$, and $\ell^0=0$ in the case independent of $x^0$. Let
\[
\beta^{ab}=\lambda^{-1}\big(\mathcal Y^a\ell^b-\ell^a\mathcal Y^b\big)(x,\lambda\,k\cdot x),\qquad \mathfrak j'^a=\sg\,J^a+\partial_b\beta^{ab}.
\]
When the derivative falls on the fast variable it gives a factor $\lambda k_b$. Hence
\begin{equation}\label{eq:newcurrent}
\begin{aligned}
\mathfrak j'^a&=\sg\,\big[\Gamma^a-\ell^a\,k(\Gamma-J)\big](x,\lambda\,k\cdot x)+O_K(\lambda^{-1})\\
&=\sg\,\Gamma^a(x,\lambda\,k\cdot x)+O(\rho)+O_K(\lambda^{-1}),
\end{aligned}
\end{equation}
the second line by \eqref{eq:ksmall}, since $\Gamma-J\in\spn(J,f)$.

\step{The metric.} Let
\[
X^{ab}(x,\theta)=b\Big[\Gamma^a\Gamma^b-\int_0^1\Gamma^a\Gamma^b\,d\theta'\Big].
\]
This tensor has mean $0$ in $\theta$. By (b) its trace vanishes, $g_{ab}X^{ab}=0$, and by \eqref{eq:ksmall} $X^{ab}k_b=O(\rho)$. Let $X^{(-2)}$ be its periodic second primitive in $\theta$ of mean $0$, and
\begin{equation}\label{eq:H}
g'_{ab}=g_{ab}+\lambda^{-2}H_{ab}(x,\lambda\,k\cdot x),\qquad H_{ab}=-\frac{16\pi}{k^2}\,g_{ac}g_{bd}\,(X^{(-2)})^{cd}.
\end{equation}
Then $g'-g=O_K(\lambda^{-2})$, $\partial g'-\partial g=O_K(\lambda^{-1})$ and $\partial_a\partial_b(g'-g)_{cd}=k_ak_b\ddot H_{cd}+O_K(\lambda^{-1})$, where a dot is $\partial_\theta$ and the argument is $(x,\lambda k\cdot x)$. The Ricci tensor is linear in the second derivatives of the metric, with coefficients that are smooth functions of $g$, plus a smooth function of $g$ and $\partial g$. The terms with second derivatives are those of the linearised Ricci tensor. Hence
\begin{equation}\label{eq:Ric}
R_{ab}[g']=R_{ab}[g]+\tfrac12\big(k_ak^c\ddot H_{bc}+k_bk^c\ddot H_{ac}-k^2\ddot H_{ab}-k_ak_b\,g^{cd}\ddot H_{cd}\big)+O_K(\lambda^{-1}).
\end{equation}
By construction $\ddot H_{ab}=-16\pi X_{ab}/k^2$ has trace $0$, and $k^c\ddot H_{bc}=O(\rho)$. So $R_{ab}[g']=R_{ab}[g]+8\pi X_{ab}+O(\rho)+O_K(\lambda^{-1})$. The trace of the added terms is $O(\rho)+O_K(\lambda^{-1})$, and therefore
\begin{equation}\label{eq:newT}
T[g']=T[g]+X+O(\rho)+O_K(\lambda^{-1}),\qquad \tr T[g']=\tr T[g]+O(\rho)+O_K(\lambda^{-1}).
\end{equation}

\step{Result.} Let $J'=\mathfrak j'/\sqrt{|g'|}$ and $s'=\tr T[g']$. For small errors $s'\in I$, and $(g',J',s')$ is a state. By \eqref{eq:newcurrent} $J'=\Gamma+O(\rho)+O_K(\lambda^{-1})$. With \eqref{eq:newT} and (c) in Lemma~\ref{lem:loop}
\begin{equation}\label{eq:balance}
\begin{aligned}
T[g']-bJ'J'&=T[g]+b\,\Gamma\Gamma-b\int\Gamma\Gamma\,d\theta-b\,\Gamma\Gamma+O(\rho)+O_K(\lambda^{-1})\\
&=T[g]-b\,JJ-b\,\chi_U^2\sigma ff+O(b\eta_1)+O(\rho)+O_K(\lambda^{-1}).
\end{aligned}
\end{equation}
By (b), (a) and (c) $-g(\Gamma,\Gamma)=-\int g(\Gamma,\Gamma)\,d\theta=|J|^2-\chi_U^2\sigma f^2+O(\eta_1)$, which gives the contribution of $U$ to \eqref{eq:one2}. Outside $U$ nothing has changed.

\step{Order of the choices.} First $\rho$ is chosen, so small that five times the terms $O(\rho)$ are below $\frac12\eta$. Here $\rho(x_c)$, for a ball with centre $x_c$ of the cover, is so small that this holds at all points of $B(x_c,\rho(x_c))$, since $K_0$ and $\eta$ depend on the point. Then the sets $U$ are treated in turn; for each of them first $\eta_1$ and $\Gamma$ are chosen, and then $\lambda=\lambda_U$ so large that the remaining errors of this set, including those in \eqref{eq:ksmall}, \eqref{eq:close} and $|\beta|$, are below $\frac1{10}\min_{\overline U}\eta$. The derivatives of $\chi_U$ and of the loops occur only in $O_K(\lambda^{-1})$. At most five sets act at a point, so the errors add up to at most $\eta$. \qed

\begin{table}[t]
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}c>{\raggedright\arraybackslash}p{6.3cm}>{\raggedright\arraybackslash}p{7.3cm}@{}}
\toprule
order & choice & may depend on\\
\midrule
1 & the function $\tau_q$ and the errors $\eta$ allowed in step $q$ & the state $q$; $\tau_{q+1}$; a compact set of values of the state $q+1$ that is known in advance by \eqref{eq:later2}, or by the bound $K_1$ in Proposition~\ref{prop:first}\\
2 & the decomposition $\sum_jb\,\sigma^{(j)}f^{(j)}f^{(j)}$ of the stress that is removed & the state $q$, $\tau_q$\\
3 & for the term $j$: the size $\rho$ of the patches, the $U$, $\chi_U$, $x_U$, $k$ & the state before the term $j$; $b,\sigma^{(j)},f^{(j)}$; $\eta$. The errors are $K_0\rho$, where $K_0$ is known before $\rho$ is chosen\\
4 & for each $U$ in turn: $\eta_1$, that is $c_1$ and then $\delta$ in Lemma~\ref{lem:loop} & the state before $U$. Enters only through (c), in \eqref{eq:balance} and \eqref{eq:one2}\\
5 & last: the frequency $\lambda_U$ & everything above. The errors are $K\lambda_U^{-1}$ (in mode II $K\lambda_U^{-3/4}$), where $K$ is known before $\lambda_U$ is chosen\\
\bottomrule
\end{tabular}
\medskip
\caption{The order of the choices in step $q$ of the iteration. No constant depends on a later choice.}\label{tab:order}
\end{table}

\subsection{Sizes}\label{sec:sizes}
The next lemma controls the quantities that are \emph{not} small in one step: the change of the direction of $J$ and of the second derivatives of the metric. $\partial^2(g'-g)$ is the tensor of second partial derivatives, with four indices.

\begin{lemma}\label{lem:sizes}
In Proposition~\textup{\ref{prop:one}} let the angles and the norms at $x$ be those of $g(x)$ and $J(x)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are universal constants $\varsigma_0>0$ and $K$ with the following property. Suppose that $|f|_J\le2$, $f^2\ge\frac18$ and
\[
\varsigma:=\frac{|g(J,f)|+\sigma^{1/2}}{|J|}\le\varsigma_0
\]
at all points of a neighbourhood of $\supp\sigma$. Then $(g',J',s')$ can be chosen such that in addition
\[
\ang(J,J')\le K\varsigma+\eta,\qquad|\partial^2(g'-g)|_J\le K\,b\,|J|^2\varsigma+\eta .
\]
\item If only $|f|_J\le2$, $f^2\ge1/K_2$, $\sigma\le K_2|J|^2$ and $|J|^2-\sigma f^2\ge|J|^2/K_2$ is known at a point, with a number $K_2$, then there $\ang(J,J')\le K(K_2)$ and $|\partial^2(g'-g)|_J\le K(K_2)\,b\,|J|^2+\eta$, where $K(K_2)$ depends only on $K_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Consider one set $U$, with $J$ the current before it is treated and with $\sigma$ in place of $\chi_U^2\sigma\le\sigma$. With $\bar a=g(J,f)/f^2$ we have $|r_\pm|\le2|\bar a|+\sigma^{1/2}\le16\varsigma|J|$. As $f^2\le|f|_J^2\le4$, $\sigma f^2\le4\varsigma^2|J|^2$, so $N_*\ge\frac12|J|$ if $\varsigma_0$ is small. By \eqref{eq:sinh} and $g(f,\hat e)\le|f|_J\le2$ we get $\sinh|\vartheta_\pm|\le64\varsigma$. By (e) in Lemma~\ref{lem:loop} the angle between $\Gamma$ and $J$ is then at most $128\varsigma$, and the angle between $J'$ and $J$ is at most $128\varsigma+\frac1{10}\eta$ if the errors are small. After this set $|g(J',f)|\le|g(J,f)|+|J'-J|_J|f|_J\le|g(J,f)|+K\varsigma|J|$, and $|f|_{J'}\le e^{K\varsigma}|f|_J$. So the hypotheses hold for the next set with other universal constants. As at most five sets act at a point, the first claim follows.

For the metric, $|k|_J^2=k^2+2k(\uh)^2$, and $k(\uh)$ is small by \eqref{eq:ksmall}. From \eqref{eq:H} we get $|k_ak_b\ddot H_{cd}|_J\le17\pi\,|X|_J$, and
\[
|X|_J\le2b\sup_\theta|\Gamma\Gamma-JJ|_J\le K\,b\,|J|^2\varsigma,
\]
because the angle between $\Gamma$ and $J$ and the relative difference of their lengths are at most $K\varsigma$. By \eqref{eq:normchange} the norms for the at most five currents at the point differ by universal factors.

(b) In the same way all quantities are bounded in terms of $K_2$. The fourth hypothesis remains true, with $K(K_2)$, for each of the at most five sets, since $\sum\chi_U^2\sigma\le\sigma$.
\end{proof}

\section{Decomposition and iteration}\label{sec:iteration}

\subsection{Decomposition of the stress}

\begin{lemma}\label{lem:decomp}
Let $g$ be a Lorentzian inner product on $\RR^4$. The set $\mathcal C_g$ of the symmetric positive definite $A^{ab}$ with $\tr A=g_{ab}A^{ab}>0$ is an open convex cone.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every $A\in\mathcal C_g$ has the form $A=\sum_{i=1}^4f_if_i$ with $g(f_i,f_i)=\frac14\tr A$ and $|f_i|^2\le|A|$ in any given Euclidean norm.
\item For every $A_0\in\mathcal C_g$ there are $44$ vectors $f_l$, a neighbourhood $\mathcal A$ of $A_0$ and positive functions $c_l\le1$ on $\mathcal A$, restrictions of affine functions, with $A=\sum_lc_l(A)f_lf_l$ for $A\in\mathcal A$, $g(f_l,f_l)\ge\frac18\tr A_0$, and $|f_l|^2\le2|A_0|$ in the Euclidean norm used in \textup{(a)}, which may be prescribed.
\end{enumerate}
\end{lemma}

\begin{proof}
The first statement is clear. (a) We use matrices with respect to an orthonormal basis of the given Euclidean product. Write $A=ZZ^{\mathsf T}$ with an invertible matrix $Z$ and diagonalise the symmetric matrix $Z^{\mathsf T}gZ=O\,\mathrm{diag}(d_1,\dots,d_4)\,O^{\mathsf T}$ with an orthogonal $O$. Let
\[
\mathsf H=\frac12\begin{pmatrix}1&1&1&1\\1&-1&1&-1\\1&1&-1&-1\\1&-1&-1&1\end{pmatrix}.
\]
This matrix is orthogonal, and all its entries have the modulus $\frac12$. Let $f_i$ be the columns of $ZO\mathsf H$. Then $\sum f_if_i=ZO\mathsf H\mathsf H^{\mathsf T}O^{\mathsf T}Z^{\mathsf T}=ZZ^{\mathsf T}=A$, and $g(f_i,f_i)$ is the $i$-th diagonal element of $\mathsf H^{\mathsf T}\mathrm{diag}(d)\mathsf H$, that is $\frac14\sum_jd_j=\frac14\tr(Z^{\mathsf T}gZ)=\frac14\tr A$. The length of a column of $ZO\mathsf H$ is at most the operator norm of this matrix, whose square is the operator norm of $A$.

(b) Take a small simplex in the $10$-dimensional space of symmetric tensors with vertices $A_1,\dots,A_{11}\in\mathcal C_g$ near $A_0$ and with $A_0$ in its interior. The barycentric coordinates are affine functions, positive and at most $1$ near $A_0$. Decompose every vertex as in (a).
\end{proof}

The bounds for $f_l$ in (b) do not become worse when $A_0$ approaches a semidefinite tensor with positive trace. We need this at the boundary of $\Omega$. For tensors near $g^{-1}+(1+\zeta)\uh\uh$ with a small number $\zeta>0$ there is an explicit decomposition with only $12$ vectors, see \eqref{eq:twelve}.

\subsection{A fluid with a small turbulent pressure}
We want to approach a perfect fluid through strict subsolutions with small and simple stress. Consider states with
\[
T=(p+\tau)\ginv+\kappa_\tau JJ,
\]
where $\tau>0$ is a small isotropic pressure of unresolved motion and $\kappa_\tau$ is a number to be determined. We want that the stress
\begin{equation}\label{eq:turb}
A=T-p\ginv-\kappa JJ=\tau(\ginv+\uh\uh)+\frac{\tau^2}w\,\uh\uh .
\end{equation}
The first term alone would be only semidefinite, as it vanishes on $\ufl$. The second term is a small addition that makes $A$ definite. Equation \eqref{eq:turb} and the trace condition $\tr T=4p-w$ are two linear equations for $\kappa_\tau|J|^2$ and $\kappa|J|^2$. Their solution is as follows. For $s\in I$ and $\tau\ge0$ with $y:=\tau/w\le\frac12$ let
\begin{equation}\label{eq:Ntau}
N_\tau^2=n^2(1+3y-y^2),\qquad\kappa_\tau=\frac{w+4\tau}{N_\tau^2},\qquad N_0=n,\quad\kappa_0=\kappa .
\end{equation}
If $T=(p+\tau)\ginv+\kappa_\tau JJ$ and $\tr T=4p-w$, then $4p-w=4p+4\tau-\kappa_\tau|J|^2$, so $|J|=N_\tau$, and $(\kappa_\tau-\kappa)N_\tau^2=w+4\tau-w(1+3y-y^2)=\tau+\tau^2/w$, which is \eqref{eq:turb}.

These are functions of $(s,\tau)$; for a state $(g,J,s)$ and a function $\tau$ on $\Omega$ they become functions on $\Omega$. In the iteration $\tau$ is divided by $9$ in every step.

\subsection{The first step}

\begin{proposition}\label{prop:first}
Let $(g,J,s)$ be a state with \eqref{eq:sub2}, $\Dc$-free in mode II. There is a continuous $\tau_*>0$ on $\Omega$, $\tau_*\le\frac12w(s)$, such that for every smooth $\tau$ with $0<\tau<\tau_*$ there is a continuous function $K_1$ on $\Omega$ with the following property. For every continuous $\eta:\Omega\to(0,1)$ there is a state $(g',J',s')$, $\eta$-close to $(g,J,s)$, with $s'=s$ and $\Dc$-free in mode II, such that
\begin{equation}\label{eq:first}
\big|T[g']-(p(s')+\tau)g'^{-1}-\kappa_\tau(s')J'J'\big|\le\eta,\qquad\big||J'|^2-N_\tau^2(s')\big|\le\eta,
\end{equation}
and $\ang(J,J')\le K_1$, $|\partial^2(g'-g)|\le K_1$. The function $K_1$ does not depend on $\eta$. If the data are independent of $x^0$, so is $(g',J',s')$.
\end{proposition}

\begin{proof}
\step{What is to be removed.} Let $b=\kappa_\tau(s)$, a smooth function on $\Omega$, and $A_\tau=T[g]-(p(s)+\tau)\ginv-bJJ$. By \eqref{eq:state} and \eqref{eq:Ntau}
\begin{equation}\label{eq:trAtau}
\tr A_\tau=(4p-w)-4p-4\tau+b|J|^2=b\,(|J|^2-N_\tau^2).
\end{equation}
For $\tau=0$ the tensor $A_\tau$ is $A$, which is positive definite with positive trace. These are open conditions, so there is $\tau_*$ such that $A_\tau\in\mathcal C_g$ at every point if $0<\tau<\tau_*$. Fix such a $\tau$.

\step{Decomposition.} By Lemma~\ref{lem:decomp}(b) every point of $\Omega$ has a neighbourhood in which $A_\tau=\sum_{l\le44}c_lf_lf_l$ with constant vectors $f_l$ that are spacelike in this neighbourhood, and with smooth functions $c_l>0$. By Ostrand's lemma the cover by these neighbourhoods has a locally finite refinement by sets $V$ that consists of five families of pairwise disjoint sets. Let $\supp\chi_V\subset V$, $\sum_V\chi_V^2=1$. Then
\begin{equation}\label{eq:220}
A_\tau=\sum_V\sum_{l\le44}\chi_V^2c_{V,l}f_{V,l}f_{V,l}=\sum_{j=1}^{220}b\,\sigma^{(j)}f^{(j)}f^{(j)}.
\end{equation}
Here $j$ stands for a family and an index $l$, $\sigma^{(j)}=b^{-1}\sum_V\chi_V^2c_{V,l}$ with the sum over the sets of the family, and $f^{(j)}=f_{V,l}$ on $V$. So $\sigma^{(j)}\ge0$ is smooth on $\Omega$, and $f^{(j)}$ is smooth and spacelike near $\supp\sigma^{(j)}$. By \eqref{eq:trAtau}
\begin{equation}\label{eq:budget}
|J|^2-N_\tau^2=\sum_{j}\sigma^{(j)}g(f^{(j)},f^{(j)}).
\end{equation}

\step{The $220$ terms.} Apply Proposition~\ref{prop:one} to the terms $j=1,\dots,220$ one after the other, always with the same function $b$. This gives states $(g_{[j]},J_{[j]},s_{[j]})$, starting with $(g_{[0]},J_{[0]},s_{[0]})=(g,J,s)$. We have to check the hypotheses. The vector $f^{(j)}$ is spacelike for $g_{[j-1]}$ if the errors before are small. By \eqref{eq:one2} and \eqref{eq:budget}, up to arbitrarily small errors,
\begin{equation}\label{eq:margin}
|J_{[j-1]}|^2=|J|^2-\sum_{i<j}\sigma^{(i)}g(f^{(i)},f^{(i)})=N_\tau^2+\sum_{i\ge j}\sigma^{(i)}g(f^{(i)},f^{(i)}).
\end{equation}
So $|J_{[j-1]}|^2-\sigma^{(j)}g_{[j-1]}(f^{(j)},f^{(j)})\ge\frac12N_\tau^2>0$.

\step{Result.} Let $(g',J',s')$ be the last state. By \eqref{eq:one1}, up to small errors, $T[g']-bJ'J'=T[g]-bJJ-A_\tau=(p(s)+\tau)\ginv$. Here $g$ may be replaced by $g'$ and $s$ by $s'$, also in $b=\kappa_\tau(s)$. This is the first part of \eqref{eq:first}. Its trace with $g'$ is, by \eqref{eq:state} for $(g',J',s')$, the number $\kappa_\tau(s')(|J'|^2-N_\tau^2(s'))$. So the second part follows if the error in the first part is small enough.

\step{Bounds.} On a compact set the $\sigma^{(j)}$ and $f^{(j)}$ are fixed before $\eta$ is chosen. After a normalisation $|f^{(j)}|_{J_{[j-1]}}\le1$ the hypotheses of Lemma~\ref{lem:sizes}(b) hold for $j=1$ with a constant $K_2$ that depends on the compact set, by \eqref{eq:margin}. If the angle between $J$ and $J_{[j-1]}$ is bounded there, they hold for $j$, and the angle between $J$ and $J_{[j]}$ is bounded. After $220$ terms this gives $K_1$.
\end{proof}

\subsection{The later steps}

\begin{proposition}\label{prop:later}
There are universal numbers $y_0\in(0,\frac12]$, $c_0>0$ and $K$ with the following property. Let $(g,J,s)$ be a state, $\Dc$-free in mode II, and let $\tau>0$ be smooth with $\tau\le y_0w(s)$. Put $\tau'=\tau/9$ and suppose
\begin{equation}\label{eq:later1}
T[g]=(p(s)+\tau)\ginv+\kappa_\tau(s)JJ+\mathcal E,\qquad|\mathcal E|_J<c_0\,\frac{\tau^2}{w(s)} .
\end{equation}
Then for every continuous $\eta:\Omega\to(0,1)$ there is a state $(g',J',s')$, $\eta$-close to $(g,J,s)$, with $s'=s$ and $\Dc$-free in mode II, that satisfies \eqref{eq:first} with $\tau'$ in place of $\tau$, and
\begin{equation}\label{eq:later2}
\ang(J,J')\le K\Big(\frac\tau{w(s)}\Big)^{1/2},\qquad|\partial^2(g'-g)|_J\le K\,w(s)\Big(\frac\tau{w(s)}\Big)^{1/2}.
\end{equation}
If the data are independent of $x^0$, so is $(g',J',s')$.
\end{proposition}

\begin{proof}
We write $p,w,\kappa_\tau,\dots$ for the values at $s$, $y=\tau/w$, $y'=y/9$, $b=\kappa_{\tau'}$. The letter $K$ stands for universal constants, which may change from line to line.

\step{What is to be removed.} The trace of \eqref{eq:later1} is $4p-w=4p+4\tau-\kappa_\tau|J|^2+\tr \mathcal E$, so
\begin{equation}\label{eq:Jlen}
\kappa_\tau\,(|J|^2-N_\tau^2)=\tr \mathcal E,\qquad|\tr \mathcal E|\le2|\mathcal E|_J .
\end{equation}
By \eqref{eq:Ntau}
\[
(\kappa_\tau-\kappa_{\tau'})N_\tau^2=w\,\frac{(1+4y)(1+3y'-y'^2)-(1+4y')(1+3y-y^2)}{1+3y'-y'^2}=(\tau-\tau')\,\frac{1+y+y'+4yy'}{1+3y'-y'^2}.
\]
As $(\tau-\tau')\ginv=(\tau-\tau')(\ginv+\uh\uh)-(\tau-\tau')\uh\uh$, it follows that
\begin{equation}\label{eq:Alater}
A:=T[g]-(p+\tau')\ginv-\kappa_{\tau'}JJ=(\tau-\tau')\big[\ginv+\uh\uh+\zeta\,\uh\uh\big]+\mathcal E',
\end{equation}
\begin{equation}\label{eq:zeta}
\zeta=\frac{y-2y'+4yy'+y'^2}{1+3y'-y'^2}\in\big[\tfrac12y,2y\big]\quad\text{for small }y_0,\qquad \mathcal E'=\mathcal E+(\kappa_\tau-\kappa_{\tau'})(|J|^2-N_\tau^2)\,\uh\uh .
\end{equation}
For small $y_0$, $0\le\kappa_\tau-\kappa_{\tau'}\le\kappa_\tau$, so $|\mathcal E'|_J\le3|\mathcal E|_J$ by \eqref{eq:Jlen}.

\step{A global frame.} Identify $\RR^4$ with the quaternions and let $\mathbf i,\mathbf j,\mathbf k$ be the imaginary units. At every point $\uh,\mathbf i\uh,\mathbf j\uh,\mathbf k\uh$ are linearly independent. Apply the process of Gram and Schmidt for the inner product $g+2\ufl\ufl$ to these four vectors. The result is $\uh,e_1,e_2,e_3$ with $g(e_i,e_j)=\delta_{ij}$, $g(e_i,\uh)=0$. The $e_i$ are smooth on all of $\Omega$, and at a point $x$ they are functions of $g(x)$ and $J(x)$ alone.

\step{Decomposition.} Let $\mathbf e_0,\dots,\mathbf e_3$ be the standard basis of $\RR^4$ and $\Upsilon$ the linear map $\mathbf e_0\mapsto\zeta^{1/2}\uh$, $\mathbf e_i\mapsto e_i$, extended to symmetric tensors. Then $\Upsilon(\mathbf 1)=\ginv+\uh\uh+\zeta\uh\uh$, and
\[
A=(\tau-\tau')\,\Upsilon(\mathsf M),\qquad \mathsf M=\mathbf 1+\frac{\Upsilon^{-1}(\mathcal E')}{\tau-\tau'},\qquad|\mathsf M-\mathbf 1|\le\frac{K|\mathcal E|_J}{\tau\zeta}\le\frac{K|\mathcal E|_J\,w}{\tau^2}\le Kc_0 .
\]
For every symmetric $4\times4$ matrix $\mathsf M$, with $\mathsf s_{ac}:=\frac12(\mathsf M_{aa}+\mathsf M_{cc})-\frac16(\mathsf M_{00}+\mathsf M_{11}+\mathsf M_{22}+\mathsf M_{33})$,
\begin{equation}\label{eq:twelve}
\mathsf M=\sum_{0\le a<c\le3}\ \sum_{\pm}\ (\mathsf s_{ac}\pm \mathsf M_{ac})\ \frac{\mathbf e_a\pm \mathbf e_c}{\sqrt2}\,\frac{\mathbf e_a\pm \mathbf e_c}{\sqrt2} .
\end{equation}
Indeed, the sum over $\pm$ is $\mathsf s_{ac}(\mathbf e_a\mathbf e_a+\mathbf e_c\mathbf e_c)+\mathsf M_{ac}(\mathbf e_a\mathbf e_c+\mathbf e_c\mathbf e_a)$, and $\sum_{c\ne a}\mathsf s_{ac}=\mathsf M_{aa}$. For $\mathsf M=\mathbf 1$ all twelve coefficients are $\frac13$. Let $c_0$ be so small that they lie between $\frac16$ and $1$. Then
\begin{equation}\label{eq:twelveA}
A=\sum_{j=1}^{12}b\,\sigma^{(j)}f^{(j)}f^{(j)},\qquad\sigma^{(j)}=\frac{\tau-\tau'}b\,(\mathsf s_{ac}\pm \mathsf M_{ac}),\qquad f^{(j)}=\frac{\Upsilon \mathbf e_a\pm\Upsilon \mathbf e_c}{\sqrt2}.
\end{equation}
The $\sigma^{(j)}$ and $f^{(j)}$ are smooth on $\Omega$. The vectors $f^{(j)}$ are $(\zeta^{1/2}\uh\pm e_i)/\sqrt2$ and $(e_i\pm e_l)/\sqrt2$, so
\[
|f^{(j)}|_J\le1,\qquad g(f^{(j)},f^{(j)})\ge\tfrac12(1-\zeta)\ge\tfrac14,\qquad|g(J,f^{(j)})|\le\zeta^{1/2}|J| .
\]
By \eqref{eq:Jlen} and \eqref{eq:later1} $b|J|^2=\kappa_{\tau'}|J|^2$ lies between $\frac12w$ and $2w$ if $y_0$ and $c_0$ are small, so $\sigma^{(j)}\le\tau/b\le2y|J|^2$. The trace of \eqref{eq:twelveA} gives \eqref{eq:budget} with $\tau'$ in place of $\tau$.

\step{The $12$ terms.} Apply Proposition~\ref{prop:one} to these terms one after the other. The hypotheses hold as in the proof of Proposition~\ref{prop:first}: \eqref{eq:margin} holds with $\tau'$. Let $(g_{[j]},J_{[j]},s_{[j]})$ be the states and $\vartheta_j=\ang(J,J_{[j]})$. As long as $\vartheta_{j-1}\le1$,
\[
\frac{|g_{[j-1]}(J_{[j-1]},f^{(j)})|}{|J_{[j-1]}|}\le|g(\uh,f^{(j)})|+|\uh_{[j-1]}-\uh|_J|f^{(j)}|_J+\text{small}\le K(y^{1/2}+\vartheta_{j-1}).
\]
By \eqref{eq:normchange} the hypotheses $|f|\le2$, $f^2\ge\frac18$ of Lemma~\ref{lem:sizes}(a) hold in the norm for $J_{[j-1]}$ if $\vartheta_{j-1}\le\frac12$. So this lemma gives $\vartheta_j\le\vartheta_{j-1}+K(y^{1/2}+\vartheta_{j-1})$, if $\eta$ is replaced by $\min(\eta,y^{1/2})$. The number of terms is $12$; hence all $\vartheta_j\le Ky^{1/2}$, and the condition $\vartheta_{j-1}\le\frac12$ is satisfied if $y_0$ is small. This is the first part of \eqref{eq:later2}. The second part follows from Lemma~\ref{lem:sizes}(a) with $b|J_{[j-1]}|^2\le Kw$. (Here $\eta$ is replaced by $\min(\eta,wy^{1/2})$, with the factor that relates $|\cdot|$ to $|\cdot|_J$.) Finally \eqref{eq:first} with $\tau'$ follows as in the proof of Proposition~\ref{prop:first}.
\end{proof}

\subsection{Convergence}\label{sec:conv2}

\begin{proof}[Proof of Theorem~\ref{thm:A}, and of Theorem~\ref{thm:B} if there is a $\Dc$-free start]
In mode I let $(g_0,J_0,s_0)$ be the given strict subsolution. In mode II we assume that it is $\Dc$-free; Section~\ref{sec:start} shows how this is achieved. Decreasing $\eta_0$, we may assume that every symmetric tensor $g'$ with $|g'-g_0|\le\eta_0$ is a Lorentzian metric for which $J_0$ is timelike, and that $|s-s_0(x)|\le\eta_0(x)$ implies $s\in I$ and $\frac12w(s_0(x))\le w(s)\le2w(s_0(x))$. We write $w_0=w(s_0)$.

\step{Steps.} Let $\bar\eta_q=2^{-q-2}\eta_0$. Choose a smooth $\tau_1>0$ that is smaller than the function $\tau_*$ of Proposition~\ref{prop:first} for $(g_0,J_0,s_0)$ and smaller than $\frac12y_0w_0$, and let $\tau_{q+1}=\tau_q/9$. Proposition~\ref{prop:first} with $\tau=\tau_1$ gives $(g_1,J_1,s_1)$, and Proposition~\ref{prop:later} with $\tau=\tau_q$ gives $(g_{q+1},J_{q+1},s_{q+1})$ from $(g_q,J_q,s_q)$, $q\ge1$. In the step from $q$ to $q+1$, $q\ge0$, the function $\eta$ is chosen such that $\eta\le\bar\eta_{q+1}$ and the following two conditions hold.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\mathcal E_{q+1}:=T[g_{q+1}]-(p(s_{q+1})+\tau_{q+1})g_{q+1}^{-1}-\kappa_{\tau_{q+1}}(s_{q+1})J_{q+1}J_{q+1}$ satisfies $|\mathcal E_{q+1}|_{J_{q+1}}<c_0\tau_{q+1}^2/w(s_{q+1})$. This is \eqref{eq:later1} for the next step. By \eqref{eq:first} $|\mathcal E_{q+1}|\le\eta$ in the coordinates, and $|\cdot|_{J_{q+1}}$ is at most a function of $x$ times $|\cdot|$ that is known before $\eta$ is chosen: by \eqref{eq:later2} for $q\ge1$, and by the bound $K_1$ of Proposition~\ref{prop:first} for $q=0$.
\item For $q\ge1$: $\eta\le2^{-q}\eta_*$, where $\eta_*>0$ is a continuous function, fixed when $(g_1,J_1,s_1)$ is known, such that $-g'(J_1,J_1)\ge-\frac12g_1(J_1,J_1)$ for all $g'$ with $|g'-g_1|\le\eta_*$; and the angles between $J_1$ and $J_{q+1}$, measured with $g_q$ and with $g_{q+1}$, differ by at most $3^{-q}$. This is possible for the same reason.
\end{enumerate}

\step{Limit.} By \eqref{eq:later2} the angle between $J_q$ and $J_{q+1}$, measured with $g_q$, is at most $K(\tau_q/w(s_q))^{1/2}\le K3^{-q}$ for $q\ge1$. With (2) it follows that the angle between $J_1$ and $J_q$, measured with $g_q$, is at most $\sum_q(K+1)3^{-q}$. Over a compact set $\mathcal Q\subset\Omega$ all directions $J_q/|J_q|$, $q\ge1$, therefore stay in a compact set of timelike directions, and the norms $|\cdot|_{J_q}$ are equivalent to $|\cdot|$ with constants that do not depend on $q$. Hence $J_q/|J_q|$ converges uniformly on $\mathcal Q$. The $s_q$ converge uniformly on $\mathcal Q$ to a continuous $s$ with $|s-s_0|\le\eta_0$; in mode II $s=s_0$. By \eqref{eq:first} $|J_q|^2-N_{\tau_q}^2(s_q)\to0$, and $N_{\tau_q}(s_q)\to n(s)$. So $J_q$ converges locally uniformly to a continuous timelike $J$ with $|J|=n(s)$.

The metrics $g_q$ converge in $C^1$, because $\sum\bar\eta_q\le\frac12\eta_0$, and by \eqref{eq:later2}
\[
\sum_{q\ge1}|\partial^2(g_{q+1}-g_q)|_{J_q}\le K\sum_q w(s_q)\Big(\frac{\tau_q}{w(s_q)}\Big)^{1/2}\le K\,w_0\sum_q3^{-q}.
\]
So $\partial^2g_q$ converges locally uniformly, and $g_q\to g$ in $C^2_{loc}$ with $g\in C^2(\Omega)$. Then $T[g_q]\to T[g]$ locally uniformly, and \eqref{eq:first} gives in the limit
\[
T[g]=p(s)\ginv+\kappa(s)JJ .
\]
With $u=J/n(s)$ and $\kappa n^2=w=\eps+p$ this is statement (i). By \eqref{eq:close} $\partial_a(\sqrt{|g_q|}J_q^a)=\partial_a(\sqrt{|g_0|}J_0^a)$ for all $q$, which gives (ii) and the version without conservation. The tensors $\beta$ of all steps add up to a continuous $\beta$ with $|\beta|\le\sum_{q\ge1}\bar\eta_q\le\frac14\eta_0$. With \eqref{eq:close} this gives the first two statements of (iii).

\step{The side of the light cone.} We show $g_q(J_q,J_0)<0$ for all $q$ by induction. By the bounds for the angles $J_q$ and $J_{q+1}$ lie in the same half of the light cone of $g_q$. If $g_q(J_q,J_0)<0$, it follows that $g_q(J_{q+1},J_0)<0$. All metrics on the segment from $g_q$ to $g_{q+1}$ are Lorentzian, and $J_{q+1}$ and $J_0$ are timelike for them; so $g'(J_{q+1},J_0)$ has the same sign for all $g'$ on this segment, and $g_{q+1}(J_{q+1},J_0)<0$. In the limit $g(J,J_0)\le0$, and this is not $0$ since both vectors are timelike for $g$. For (iv) all choices are made independent of $x^0$.
\end{proof}

\subsection{At the boundary}

\begin{lemma}[bounds up to the boundary]\label{lem:boundary}
Let $(g_0,J_0,s_0)$ be a strict subsolution on $\Omega$, with or without conservation, $w_0=w(s_0)$, $n_0=n(s_0)$, and let $A_0$ be its stress \eqref{eq:sub2}. For $x\in\Omega$ and a number $K_0\ge1$ consider, in the norm $|\cdot|_{J_0}$ that belongs to $g_0$, the condition
\begin{equation}\label{eq:bdcond}
\tr A_0\ge\frac{|A_0|}{K_0},\qquad|A_0|\le K_0w_0,\qquad|J_0|\le K_0n_0\qquad\text{at }x.
\end{equation}
There is a nondecreasing function $K(\cdot)$, the same for all laws, all $\Omega$, all strict subsolutions and all $\eta_0$, such that the metrics in Theorems~\textup{\ref{thm:A}} and~\textup{\ref{thm:B}} can be chosen with the following property. At every point $x\in\Omega$, and for every $K_0$ for which \eqref{eq:bdcond} holds at $x$,
\[
|\partial^2(g-g_0)|_{J_0}\le K(K_0)\,w_0\qquad\text{and}\qquad\ang(J_0,u)\le K(K_0)\qquad\text{at }x,
\]
where the norm is again the one that belongs to $g_0$, and the angle is measured with $g$. In this norm we have in addition $|u|_{J_0}\le K(K_0)$ at $x$. In the situation of Theorem~\textup{\ref{thm:A}(iv)} such a metric can be chosen independent of $x^0$.

So one and the same metric satisfies these bounds near all points of $\partial\Omega$ near which \eqref{eq:bdcond} holds with some constant $K_0$, which may depend on the boundary point. If \eqref{eq:bdcond} holds on all of $\Omega$ with one constant $K_0$, the metric satisfies them on all of $\Omega$ with the one constant $K(K_0)$.

Let $g$ be such a metric, and let \eqref{eq:bdcond} hold with one constant $K_0$ near a point of $\partial\Omega$. If in addition $g_0$ extends as a $C^2$ metric to a neighbourhood of the point, $J_0/|J_0|$ stays in a compact set of timelike directions, $w_0\to0$ at $\partial\Omega$, and $\eta_0\le\dist(x,\partial\Omega)^2$, then $g$, extended by $g_0$, is of class $C^2$ near the point.
\end{lemma}

The second condition in \eqref{eq:bdcond} follows from the other two, with $K_0^3$ in place of $K_0$: by \eqref{eq:trA} they give $|A_0|\le K_0\tr A_0=K_0\,w_0\,(|J_0|^2-n_0^2)/n_0^2\le K_0(K_0^2-1)\,w_0$.

\begin{proof}
Let $\mathsf K(x)$ be the least number $K_0\ge1$ with \eqref{eq:bdcond} at $x$, that is, the largest of the quotients $|A_0|/\tr A_0$, $|A_0|/w_0$ and $|J_0|/n_0>1$. By \eqref{eq:sub2} and \eqref{eq:trA} $\tr A_0>0$, so $\mathsf K$ is a continuous function on $\Omega$; it may be unbounded. The proof in Section~\ref{sec:conv2} constructs one metric on all of $\Omega$. We show that its choices can be made such that the bounds hold at every $x\in\Omega$ with $K(\mathsf K(x))$ in place of $K(K_0)$, where $K(\cdot)$ is nondecreasing. This is enough. In the following $K(\mathsf K)$ stands for universal nondecreasing functions of $\mathsf K(x)$, which may change from line to line. The constant $K(K_2)$ in Lemma~\ref{lem:sizes}(b) can be taken nondecreasing in $K_2$, because the hypotheses there become weaker when $K_2$ grows. All errors in the construction can be made smaller than any given positive continuous function on $\Omega$, which may depend on everything that has been chosen before; in the stationary case the function is independent of $x^0$. We then say that they are \emph{small at a rate that may depend on the point}. Norms for different metrics and currents are compared on tensors with at most four indices.

\step{Start.} In mode II the start in Section~\ref{sec:start} replaces $(g_0,J_0,s_0)$ by a state $(\tilde g_0,\tilde J_0,s_0)$ with $\sqrt{|\tilde g_0|}\tilde J_0=\sqrt{|g_0|}J_0$. So $\tilde J_0$ is a multiple of $J_0$, and $\tilde g_0-g_0$ is small in $C^2$ at a rate that may depend on the point. Hence we can achieve that $|\partial^2(\tilde g_0-g_0)|_{J_0}\le w_0$, that the new state satisfies \eqref{eq:bdcond} at $x$ with $2\mathsf K(x)$, and that the norms $|\cdot|_{J_0}$ and $|\cdot|_{\tilde J_0}$ for the two states differ at most by the factor $2$. It suffices to prove the bounds for the new state, which we denote again by $(g_0,J_0,s_0)$, and for its function $\mathsf K$. We may also assume that $\eta_0$ is so small that for all $g'$ with $|g'-g_0|\le\eta_0$ the norms $|\cdot|_{J_0}$ that belong to $g'$ and to $g_0$ differ at most by the factor $2$.

\step{First step.} As $A_\tau\to A_0$ locally uniformly for $\tau\to0$ and $A_0\ne0$, we can take $\tau_1$ so small, at a rate that may depend on the point, that $\tr A_{\tau_1}\ge|A_{\tau_1}|/(2\mathsf K)$ and $|A_{\tau_1}|\le2\mathsf Kw_0$ on $\Omega$, and $\tau_1\le\frac14w_0$. In the proof of Proposition~\ref{prop:first} the stress $A_{\tau_1}$ is decomposed near every point $x\in\Omega$. There use Lemma~\ref{lem:decomp}(b) for $g_0(x)$, $A_{\tau_1}(x)$ and the norm $|\cdot|_{J_0}$ at $x$. It gives $c_l\le1$, $|f_l|^2\le2|A_{\tau_1}|$ and $g_0(f_l,f_l)\ge\frac18\tr A_{\tau_1}\ge|f_l|^2/(32\mathsf K)$ at $x$. By continuity there is a neighbourhood of $x$ at all points of which, with the norm $|\cdot|_{J_0}$ and the value of $\mathsf K$ at the point in question, $c_l\le1$, $|f_l|^2\le4|A_{\tau_1}|$ and $g_0(f_l,f_l)\ge|f_l|^2/(64\mathsf K)$. These neighbourhoods are the cover of $\Omega$ from which the sets $V$ in that proof are obtained. So the $V$, the $\chi_V$ and the $220$ terms in \eqref{eq:220} are chosen once, for all points of $\Omega$ together.

Divide $f^{(j)}$ by the function $|f^{(j)}|_{J_0}$ and multiply $\sigma^{(j)}$ by its square; the terms do not change. Now $|f^{(j)}|_{J_0}=1$ and $g_0(f^{(j)},f^{(j)})\ge1/(64\mathsf K)$. At most one of the sets $V$ of a family contains a given point, so $b\,\sigma^{(j)}\le4|A_{\tau_1}|\le8\mathsf Kw_0$, and as $b=\kappa_{\tau_1}\ge w_0/N_{\tau_1}^2$ we get $\sigma^{(j)}\le8\mathsf KN_{\tau_1}^2$. By \eqref{eq:margin}, for small errors, $|J_{[j-1]}|^2\ge\frac12N_{\tau_1}^2$ and $|J_{[j-1]}|^2-\sigma^{(j)}g_{[j-1]}(f^{(j)},f^{(j)})\ge\frac12N_{\tau_1}^2$, and $|J_{[j-1]}|\le2|J_0|\le2\mathsf Kn_0\le2\mathsf KN_{\tau_1}$.

Suppose that $\ang(J_0,J_{[j-1]})\le K(\mathsf K)$, measured with $g_{[j-1]}$. This is true for $j=1$. Then by \eqref{eq:normchange} $|f^{(j)}|_{J_{[j-1]}}$ lies between $1/K(\mathsf K)$ and $K(\mathsf K)$. Divide $f^{(j)}$ by this function and multiply $\sigma^{(j)}$ by its square. After this the hypotheses of Lemma~\ref{lem:sizes}(b) hold at every point of $\supp\sigma^{(j)}$ with $K_2=K(\mathsf K)$. This lemma is a statement about single points for one choice of the new state, since the errors in its proof only have to be small at a rate that may depend on the point. So on $\supp\sigma^{(j)}$ the angle between $J_{[j-1]}$ and $J_{[j]}$ is at most $K(\mathsf K)$, and the second derivatives of the metric change by at most
\[
K(\mathsf K)\,b\,|J_{[j-1]}|^2\le K(\mathsf K)\,\frac{w_0+4\tau_1}{N_{\tau_1}^2}\,4\mathsf K^2N_{\tau_1}^2\le K(\mathsf K)\,w_0
\]
in the norm $|\cdot|_{J_{[j-1]}}$, plus errors that we take below $w_0$. Outside $\supp\sigma^{(j)}$ there are only such errors. Hence $\ang(J_0,J_{[j]})\le K(\mathsf K)$, measured with $g_{[j]}$, and the next term can be treated. After $220$ terms we have $\ang(J_0,J_1)\le K(\mathsf K)$, measured with $g_1$, and by \eqref{eq:normchange} $|\partial^2(g_1-g_0)|_{J_0}\le K(\mathsf K)\,w_0$ on $\Omega$.

\step{Later steps.} In condition (2) of Section~\ref{sec:conv2} let $\eta_*$ be so small that in addition the angle between $J_0$ and $J_1$ changes by at most $1$ if it is measured with a metric $g'$, $|g'-g_1|\le\eta_*$, in place of $g_1$. For $q\ge1$ we have $|g_q-g_1|\le\eta_*$, and the angle between $J_1$ and $J_q$, measured with $g_q$, is bounded by a universal constant, as was shown in Section~\ref{sec:conv2}. So $\ang(J_0,J_q)\le K(\mathsf K)$, measured with $g_q$, and by \eqref{eq:normchange} the norms $|\cdot|_{J_q}$ and $|\cdot|_{J_0}$ are comparable with constants $K(\mathsf K)$. By \eqref{eq:later2}, where $K$ is universal, and since $w(s_q)\le2w_0$ and $\tau_q/w(s_q)\le9^{1-q}$,
\[
\sum_{q\ge1}|\partial^2(g_{q+1}-g_q)|_{J_0}\le K(\mathsf K)\,w_0\sum_{q\ge1}3^{-q}\le K(\mathsf K)\,w_0 .
\]
For $q\to\infty$ the bounds for $\partial^2(g-g_0)$ and for the angle follow, because $g_q\to g$ in $C^2_{loc}$ and $J_q\to n(s)u$.

For the bound for $u$ let $\vartheta=\ang(J_0,u)$, measured with $g$. In an orthonormal frame for $g$ with first vector $J_0/|J_0|$ the vector $u$ has the component $\cosh\vartheta$ and a spatial part of length $\sinh\vartheta$. So in the norm $|\cdot|_{J_0}$ that belongs to $g$ we have $|u|_{J_0}^2=\cosh2\vartheta\le e^{2K(\mathsf K)}$. This norm and the one that belongs to $g_0$ differ at most by the factor $2$, as $|g-g_0|\le\eta_0$.

If the data are independent of $x^0$, then so is $\mathsf K$, and all choices can be made independent of $x^0$.

\step{Class $C^2$.} For the last statement let $v=g-g_0$, extended by $0$. Under the additional hypotheses $|\partial^2v|\le Kw_0$ in the coordinates, near the point and with a constant $K$. So $\partial^2v\to0$ at $\partial\Omega$, and $v$ and $\partial v$ are $O(\dist^2)$. So $v$ is of class $C^2$.
\end{proof}

\begin{lemma}[no layer on the boundary]\label{lem:glue}
Let $\Omega_0\subset\Omega$ be open, $\mathfrak j_0$ a continuous vector field on $\Omega$ that vanishes outside $\Omega_0$ and satisfies $\partial_a\mathfrak j_0^a=0$ on $\Omega$ in the sense of distributions. Let $\beta^{ab}$ be continuous and antisymmetric on $\Omega_0$, $|\beta|\le K\dist(x,\RR^4\setminus\Omega_0)^2$, and suppose that $\mathfrak j:=\mathfrak j_0+\partial_b\beta^{ab}$ is a continuous vector field on $\Omega_0$ that, extended by $0$, is locally bounded on $\Omega$. Then $\partial_a\mathfrak j^a=0$ on $\Omega$, and $\mathfrak j-\mathfrak j_0=\partial_b(1_{\Omega_0}\beta^{ab})$ on $\Omega$, in the sense of distributions.
\end{lemma}

\begin{proof}
For small $r>0$ let $\chi_r$ be a smooth function on $\RR^4$ with $0\le\chi_r\le1$, $\chi_r=0$ where $\dist(x,\RR^4\setminus\Omega_0)\le r$, $\chi_r=1$ where this distance is at least $2r$, and $|\partial\chi_r|\le K/r$. For a test function $\varphi$ on $\Omega$
\[
\int_{\Omega_0}(\mathfrak j-\mathfrak j_0)^a\varphi\,dx=\lim_{r\to0}\int\chi_r\varphi\,\partial_b\beta^{ab}\,dx=-\lim_{r\to0}\int\big(\varphi\,\partial_b\chi_r+\chi_r\,\partial_b\varphi\big)\beta^{ab}\,dx=-\int_{\Omega_0}\beta^{ab}\,\partial_b\varphi\,dx,
\]
since $|\beta^{ab}\partial_b\chi_r|\le Kr^{-1}(2r)^2$. This is the second claim. The divergence of $\partial_b(1_{\Omega_0}\beta^{ab})$ is $0$ because $\beta$ is antisymmetric.
\end{proof}

\section{Exact correction of the scalar curvature: all laws}\label{sec:exact}

\subsection{What has to be done}
In mode II the function $s=s_0$ is fixed, and every state must have the scalar curvature $R_*=8\pi(\eps(s_0)-3p(s_0))$. After the oscillation of Section~\ref{sec:oneterm} this holds only up to small errors. We remove them by a small change of the metric with compact support. The linearised scalar curvature maps $10$ functions to one, so there is much freedom.

Corrections of the scalar curvature with compact support go back to Corvino \cite{Corvino2000}. An oscillation followed by such a correction was used by Touati and Wan \cite{TouatiWan2026} for Riemannian metrics and limits in $C^0$. They linearise at the oscillating metric, and there the oscillation itself removes the obstruction. In our case the amplitude of the oscillation tends to $0$ from step to step, and we proceed differently.

The error of the scalar curvature in \eqref{eq:newT} is not $O(\lambda^{-1})$: it contains an oscillating term $O(\rho)$, whose H\"older norm is large. This term is removed algebraically, by one more term in $H$. After the oscillation the curvature is of order one and oscillates, so the linearisation at the new metric is not close to the one at the old metric in H\"older norms. A change of the unknown, \eqref{eq:W} below, allows us to linearise at the old metric nevertheless. There remains the kernel of the adjoint of the linearisation, which obstructs a correction with compact support. It can be different from $0$: an example is the metric $-(dx^0)^2+x^0\,((dx^1)^2+(dx^2)^2+(dx^3)^2)$ of the flat radiation universe, with the kernel element $(x^0)^{-1/2}$. We remove the kernel once and for all by a small deformation of the metric at the beginning.

We treat two cases together: $d=4$, all functions depend on $x\in\RR^4$; and $d=3$, everything is independent of $x^0$ and a function on $\RR^3$. Tensor indices $a,b$ always run from $0$ to $3$, indices $i,j$ over the $d$ coordinates in use. $k$ is a constant covector, with $k(\partial_0)=0$ if $d=3$. We fix the H\"older exponent $\alpha=\frac14$. For an open set $D\subset\RR^d$, $C^{m,\alpha}_D$ is the space of functions or tensors of class $C^{m,\alpha}$ on $\RR^d$ with support in $\overline D$, and $C^\infty_D$ is defined likewise. $\|\cdot\|_{m,\alpha}$ are the norms, $\|\cdot\|_\alpha=\|\cdot\|_{0,\alpha}$, and $[\cdot]_\alpha$ is the seminorm.

\subsection{The linearised scalar curvature}
The scalar curvature has the form
\[
R[g]=\mathbf a(g)[\partial\partial g]+\mathbf b(g)[\partial g,\partial g],\qquad \mathbf a(g)[kkH]=\mathsf P_g(k,H):=k^ak^bH_{ab}-k^2\,\tr H,
\]
with $\mathbf a,\mathbf b$ linear and quadratic in the brackets. If $k^2\ne0$, the tensor
\begin{equation}\label{eq:Theta}
\Theta:=-\frac{g}{3k^2}\qquad\text{satisfies}\qquad \mathsf P_g(k,\Theta)=-\tfrac13+\tfrac43=1 .
\end{equation}
The derivative of $R$ at $g$ is $L_gh=\nabla^a\nabla^bh_{ab}-\Box\,\tr h-R^{ab}h_{ab}$, and
\[
R[g+h]=R[g]+L_gh+\mathsf Q_g(h,h)+\dots,
\]
where $\mathsf Q_g$ is a symmetric bilinear differential operator with terms of the types $h\,\partial\partial h$, $\partial h\,\partial h$, $h\,\partial h$, $hh$, and the dots are of third order in $(h,\partial h,\partial\partial h)$ and at most linear in $\partial\partial h$. In particular, for fixed $v$,
\begin{equation}\label{eq:Lchange}
L_{g+h}v=L_gv+2\mathsf Q_g(h,v)+O(\|h\|_{C^2}^2).
\end{equation}
With $\ip e\phi=\int e\phi\sg\,dx$ the formal adjoint of $L_g$ is
\[
L_g^*\phi=\nabla_a\nabla_b\phi-g_{ab}\Box \phi-\phi R_{ab},
\]
because $\phi\,L_gh-(L_g^*\phi)^{ab}h_{ab}=\nabla_a\big[\phi(\nabla_bh^{ab}-\nabla^a\tr h)-h^{ab}\nabla_b\phi+\tr h\,\nabla^a\phi\big]$. Let $\mathbf q=L_g^*\phi$. Then $\tr \mathbf q=-3\Box \phi-\phi R$, hence
\begin{equation}\label{eq:hess}
\nabla_a\nabla_b\phi=\mathbf q_{ab}-\tfrac13g_{ab}\tr \mathbf q+\phi\big(R_{ab}-\tfrac13R\,g_{ab}\big).
\end{equation}
This holds in every signature. The $1$-jet $F=(\phi,\partial_1\phi,\dots,\partial_d\phi)$, with components $F_0,\dots,F_d$, therefore satisfies a linear system
\begin{equation}\label{eq:jet}
\partial_iF=\mathbf M_iF+\mathbf Q_i\mathbf q,\qquad(\partial_iF)_0=F_i,
\end{equation}
with smooth $\mathbf M_i,\mathbf Q_i$, where $\mathbf M_i$ contains $g$, $\partial g$ and, linearly, $\partial\partial g$. Let
\[
\Kd_D(g)=\{\phi\in C^\infty(D):L_g^*\phi=0\}.
\]
Here all components $ab$ of $L_g^*\phi$ are meant; for $d=3$ those with $a=0$ or $b=0$ are not contained in \eqref{eq:jet}. If $D$ is connected, an element of $\Kd_D(g)$ is determined by $F$ at one point. So $\dim\Kd_D(g)\le d+1$, and $\Kd_D(g)=0$ if $\Kd_{D'}(g)=0$ for some nonempty open $D'\subset D$.

\subsection{A right inverse with compact support}
Let $D\subset\RR^d$ be bounded and open, $D^+$ an open ball with $\overline D\subset D^+$ and $g$ smooth on a neighbourhood of $\overline{D^+}$. We say that $D$ is \emph{star-shaped with respect to a ball} $B_0$, $\overline{B_0}\subset D$, if all segments from points of $D$ to points of $\overline{B_0}$ lie in $D$. Then the segments from points of $\overline D$ to $\overline{B_0}$ lie in $\overline D$, and $D$ is connected. A convex $D$ has this property for every $\overline{B_0}\subset D$. We assume it for some $B_0$.

\begin{lemma}\label{lem:rightinv}
There are linear operators $\Sp$, with values in the symmetric tensors, and $\Rp$ on $C^\alpha_D$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $e=\Rp e+L_g\Sp e$.
\item $\Rp e=\int\mathsf r(\cdot,y)e(y)\,dy$ with a smooth kernel $\mathsf r$, and $\mathsf r(x,y)=0$ for $x\notin\overline{B_0}$.
\item $\Sp:C^\alpha_D\to C^{2,\alpha}_D$ is bounded. For $e\in C^{m,\alpha}_D$ and a multi-index $\mathbf m$ of order $m$, $\partial^{\mathbf m}\Sp e=\Sp\,\partial^{\mathbf m} e+\sum_{|\mathbf l|<m}\Sp_{\mathbf m\mathbf l}\partial^{\mathbf l} e$ with bounded operators $\Sp_{\mathbf m\mathbf l}:C^\alpha_D\to C^{2,\alpha}(\RR^d)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The idea is that of Bogovskii: integrate \eqref{eq:jet} along segments, and average over the starting point.

\step{A representation of $\phi$.} Let $x_0\in\overline{B_0}$, $y\in D^+$, $v=y-x_0$, and let $\mathcal V(r',r)$ be the propagator of $dF/dr=v^i\mathbf M_i(x_0+rv)F$. By \eqref{eq:jet}, for $\phi\in C^\infty(D^+)$ and $\mathbf q=L_g^*\phi$,
\[
F(y)=\mathcal V(1,0)F(x_0)+\int_0^1\mathcal V(1,r)\,v^i\mathbf Q_i\mathbf q(x_0+rv)\,dr .
\]
The $0$-component of $\mathbf Q_i\mathbf q$ vanishes. If $\mathbf z$ is a vector with $\mathbf z_0=0$, then by the second equation in \eqref{eq:jet} the $0$-component of $\mathcal V(1,r)\mathbf z$ is $\int_r^1v^j(\mathcal V(r',r)\mathbf z)_j\,dr'$, which is $(1-r)v^j$ times a smooth function. So
\begin{equation}\label{eq:repr}
\phi(y)=\mathbf u(y,x_0)\cdot F(x_0)+\int_0^1(1-r)\,v^iv^j\mathsf A_{ij}(y,x_0,r)\cdot \mathbf q(x_0+rv)\,dr
\end{equation}
with smooth $\mathbf u$ and $\mathsf A_{ij}$.

\step{Definition of the operators.} Let $\varphi_0\in C_c^\infty(B_0)$, $\int\varphi_0=1$. Multiply \eqref{eq:repr} by $\varphi_0(x_0)\,e(y)\sg(y)$ and integrate over $x_0$ and $y$. On the left we get $\ip e\phi$. In the first term on the right integrate by parts in $x_0$; this gives $\ip{\Rp e}\phi$ with (b). In the second term introduce $z=x_0+rv$, $\mathsf x=y-z$ and $\mathsf t=(1-r)^{-1}$ as variables. Then $v=\mathsf t\,\mathsf x$, $x_0=y-\mathsf t\,\mathsf x$, $dx_0=\mathsf t^d\,dz$, $dr=\mathsf t^{-2}d\mathsf t$, and the term is $\int\ip{\Sp e}{\mathbf q}\sg\,dz$ with
\begin{equation}\label{eq:kernel}
\begin{gathered}
\sg\,\Sp e(z)=\int\mathsf k(y,y-z)\,e(y)\sg(y)\,dy,\\
\mathsf k(y,\mathsf x)=\mathsf x^i\mathsf x^j\int_1^\infty\mathsf t^{d-1}\mathsf A_{ij}\big(y,y-\mathsf t\,\mathsf x,1-\tfrac1{\mathsf t}\big)\,\varphi_0(y-\mathsf t\,\mathsf x)\,d\mathsf t .
\end{gathered}
\end{equation}
(The indices of $\Sp e$ are lowered with $g(z)$.) The integrand vanishes unless $\mathsf t|\mathsf x|\le C$. Every derivative with respect to $\mathsf x$ gives at most a factor $\mathsf t$ or $|\mathsf x|^{-1}$. So $\mathsf k$ is smooth for $\mathsf x\ne0$, vanishes for $|\mathsf x|\ge C$, and
\begin{equation}\label{eq:kerbound}
|\partial_y^{\mathbf m}\partial_{\mathsf x}^{\mathbf l}\mathsf k(y,\mathsf x)|\le C_{\mathbf m\mathbf l}|\mathsf x|^{2-d-|\mathbf l|}
\end{equation}
for $y$ in compact subsets of $D^+$. If $\mathsf k(y,y-z)\ne0$, then $z$ lies on a segment from $y$ to $\overline{B_0}$. Hence $\Sp e(z)\ne0$ only for $z\in\overline D$.

\step{Property (c), reduction.} Where $\mathsf k(y,\mathsf x)\ne0$, both $y$ and $z=y-\mathsf x$ are in $D^+$. There the quotient $\sg(y)/\sg(y-\mathsf x)$ and the factors $g(z)$ are smooth functions of $(y,\mathsf x)$. We include them in $\mathsf k$; \eqref{eq:kerbound} remains true. Then
\[
\Sp e(z)=\int\mathsf k(y,y-z)\,e(y)\,dy=\int\mathsf k(z+\mathsf x,\mathsf x)\,e(z+\mathsf x)\,d\mathsf x .
\]
In the last form a derivative $\partial_{z_i}$ falls on $e$ or on the first argument of $\mathsf k$. The kernels $\partial_y^{\mathbf l}\mathsf k$ satisfy \eqref{eq:kerbound} again. This gives the formula for $\partial^{\mathbf m}\Sp e$. It remains to show $\|\Sp e\|_{2,\alpha}\le C\|e\|_\alpha$ for every kernel with \eqref{eq:kerbound} that vanishes for $|\mathsf x|\ge C$. For $\Sp e$ and $\partial_j\Sp e=-\int(\partial_{\mathsf x_j}\mathsf k)(y,y-z)e(y)\,dy$ the kernels are $O(|\mathsf x|^{2-d})$ and $O(|\mathsf x|^{1-d})$, so they are bounded by $C\sup|e|$. There remain the second derivatives.

\step{The kernel of the second derivatives.} Fix $\chi\in C_c^\infty(D^+)$, $\chi=1$ near $\overline D$. The function $\Sp\chi$, defined by the same formula, is smooth on $\RR^d$, since in the form with $d\mathsf x$ all derivatives fall on $\chi$ or on the first argument of $\mathsf k$. Fix $i,j$ and let
\[
\mathsf K(z,y):=(\partial_{\mathsf x_i}\partial_{\mathsf x_j}\mathsf k)(y,y-z)\,\chi(y),\qquad|\mathsf K|\le C|y-z|^{-d},\qquad|\partial_z\mathsf K|\le C|y-z|^{-d-1}.
\]
For all $z\in\RR^d$ and $r>0$
\begin{equation}\label{eq:cancel}
\Big|\int_{|y-z|>r}\mathsf K(z,y)\,dy\Big|\le C .
\end{equation}
Indeed, with $y=z+\mathsf x$,
\begin{align*}
\mathsf K(z,z+\mathsf x)={}&\frac{d}{d\mathsf x_i}\big[(\partial_{\mathsf x_j}\mathsf k)(z+\mathsf x,\mathsf x)\,\chi(z+\mathsf x)\big]\\
&-(\partial_{y_i}\partial_{\mathsf x_j}\mathsf k)(z+\mathsf x,\mathsf x)\,\chi(z+\mathsf x)-(\partial_{\mathsf x_j}\mathsf k)(z+\mathsf x,\mathsf x)\,\partial_i\chi(z+\mathsf x).
\end{align*}
The first term gives an integral over the sphere $|\mathsf x|=r$ of a function $O(r^{1-d})$; the other two are $O(|\mathsf x|^{1-d})$ and vanish for $|\mathsf x|\ge C$.

\step{A formula for the second derivatives.} For $e\in C^\alpha_D$
\begin{equation}\label{eq:second}
\partial_i\partial_j\Sp e(z)=\mathcal I(z)+e(z)\,\partial_i\partial_j\Sp\chi(z),\qquad\mathcal I(z):=\int\mathsf K(z,y)\big(e(y)-e(z)\big)\,dy .
\end{equation}
To see this let $\chi_\delta(\mathsf x)$ be a smooth cut-off, $0$ for $|\mathsf x|\le\delta$ and $1$ for $|\mathsf x|\ge2\delta$, and for $\varphi=e$ or $\varphi=\chi$ let $\mathcal J_\delta[\varphi](z)=-\int(\chi_\delta\partial_{\mathsf x_j}\mathsf k)(y,y-z)\varphi(y)\,dy$. It converges uniformly to $\partial_j\Sp\varphi$ as $\delta\to0$. As $e=\chi e$,
\[
\partial_i\mathcal J_\delta[e](z)=\int\mathsf K_\delta(z,y)\big(e(y)-e(z)\big)\,dy+e(z)\,\partial_i\mathcal J_\delta[\chi](z),\quad\mathsf K_\delta(z,y)=\partial_{\mathsf x_i}(\chi_\delta\partial_{\mathsf x_j}\mathsf k)(y,y-z)\,\chi(y).
\]
$\mathsf K_\delta-\mathsf K$ is $O(|y-z|^{-d})$ and vanishes for $|y-z|\ge2\delta$, so the first term is $\mathcal I(z)+O(\delta^\alpha)$. In $\mathcal J_\delta[\chi]$, written with $d\mathsf x$, the derivative $\partial_i$ falls on $\chi$ and on the first argument of $\partial_{\mathsf x_j}\mathsf k$, so $\partial_i\mathcal J_\delta[\chi]\to\partial_i\partial_j\Sp\chi$ uniformly.

\step{The estimate.} First, $|\mathcal I(z)|\le C[e]_\alpha\int_{|\mathsf x|\le C}|\mathsf x|^{\alpha-d}\,d\mathsf x\le C[e]_\alpha$. Let $r=|z-z'|>0$. Then
\begin{align*}
\mathcal I(z)-\mathcal I(z')={}&\int_{|y-z|<2r}\big[\mathsf K(z,y)(e(y)-e(z))-\mathsf K(z',y)(e(y)-e(z'))\big]dy\\
&+\int_{|y-z|>2r}\big[\mathsf K(z,y)-\mathsf K(z',y)\big](e(y)-e(z))\,dy\\
&+(e(z')-e(z))\int_{|y-z|>2r}\mathsf K(z',y)\,dy .
\end{align*}
The first integral is at most $C[e]_\alpha\int_{|\mathsf x|<3r}|\mathsf x|^{\alpha-d}d\mathsf x\le C[e]_\alpha r^\alpha$. In the second, $|\mathsf K(z,y)-\mathsf K(z',y)|\le Cr|y-z|^{-d-1}$, because on the segment from $z$ to $z'$ the distance from $y$ is at least $\frac12|y-z|$; so it is at most $C[e]_\alpha r\int_{|\mathsf x|>2r}|\mathsf x|^{\alpha-d-1}d\mathsf x\le C[e]_\alpha r^\alpha$. In the third, the region $|y-z|>2r$ differs from $|y-z'|>2r$ only by points with $r<|y-z'|\le3r$, where $|\mathsf K(z',y)|\le Cr^{-d}$; by \eqref{eq:cancel} the integral is bounded, and the term is at most $C[e]_\alpha r^\alpha$. As $\partial_i\partial_j\Sp\chi$ is smooth, \eqref{eq:second} gives $\|\partial\partial\Sp e\|_\alpha\le C\|e\|_\alpha$.

\step{Property (a).} $\Sp e\in C^{2,\alpha}$ has compact support in $D^+$, and the integrated form of \eqref{eq:repr} says $\ip e\phi=\ip{\Rp e}\phi+\ip{L_g\Sp e}\phi$ for all $\phi\in C_c^\infty(D^+)$.
\end{proof}

\begin{lemma}\label{lem:G}
Let $\mathcal M=\{e\in C^\alpha_D:\ip e\phi=0\text{ for all }\phi\in\Kd_D(g)\}$. Then $L_gC^{2,\alpha}_D\subset\mathcal M$, and there is a bounded linear operator $\Gp:\mathcal M\to C^{2,\alpha}_D$ with $L_g\Gp e=e$. It maps smooth functions to smooth tensors, and there are constants $C_*$ and $C_m$, $C_*$ independent of $m$, with
\begin{equation}\label{eq:tame}
\|\partial\partial\,\partial^{\mathbf m}\Gp e\|_\alpha\le C_*\|\partial^{\mathbf m} e\|_\alpha+C_m\|e\|_{m-1,\alpha}\qquad(|\mathbf m|=m\ge1).
\end{equation}
\end{lemma}

\begin{proof}
An element $\phi$ of $\Kd_D(g)$ is given by \eqref{eq:repr} with $\mathbf q=0$, so it extends smoothly to $D^+$, and $L_g^*\phi=0$ on $\overline D$. This gives the first statement. The operator $\Rp$ is compact on $C^\alpha_D$, so $\ker(1-\Rp)$ has finite dimension and $(1-\Rp)C^\alpha_D$ is closed and of finite codimension. Let $\mathcal M'=(1-\Rp)C^\alpha_D+L_gC_c^\infty(D)$. By (a) in Lemma~\ref{lem:rightinv} $1-\Rp=L_g\Sp$, so $\mathcal M'\subset\mathcal M$, and $\mathcal M'$ is closed. Let $\mathsf L$ be a continuous functional on $C^\alpha_D$ that vanishes on $\mathcal M'$. Then $\mathsf L(e)=\mathsf L(\Rp e)=\int e(y)\,\mathsf L(\mathsf r(\cdot,y))\,dy$, so $\mathsf L(e)=\ip e\phi$ with a smooth function $\phi$, and $\ip{L_gh}\phi=0$ for all $h\in C_c^\infty(D)$ gives $\phi\in\Kd_D(g)$. Hence $\mathsf L$ vanishes on $\mathcal M$, and by the theorem of Hahn and Banach $\mathcal M'=\mathcal M$.

Choose $h_1,\dots,h_r\in C_c^\infty(D)$ such that the $L_gh_i$ span a complement of $(1-\Rp)C^\alpha_D$ in $\mathcal M$, and a closed complement $\mathcal M''$ of $\ker(1-\Rp)$ in $C^\alpha_D$. Every $e\in\mathcal M$ is $(1-\Rp)y+\sum c_iL_gh_i$ with unique $y\in\mathcal M''$ and $c\in\RR^r$ that depend boundedly on $e$. Put $\Gp e=\Sp y+\sum c_ih_i$. Then $L_g\Gp e=e$. As $y-e=\Rp y-\sum c_iL_gh_i$, the difference $y-e$ is smooth, and all its norms are bounded by multiples of $\|e\|_\alpha$. So \eqref{eq:tame} follows from Lemma~\ref{lem:rightinv}(c), with $C_*=\|\Sp\|$.
\end{proof}

\begin{lemma}[the kernel does not come back]\label{lem:kernel}
Let $\Kd_D(g)=0$, and let $g_j$ be smooth metrics near $\overline D$ with $g_j\to g$ in $C^1(\overline D)$ and $\sup_j\|\partial\partial g_j\|_{C^0(\overline D)}<\infty$. Then $\Kd_D(g_j)=0$ for all large $j$.
\end{lemma}

\begin{proof}
Otherwise there are, for a subsequence, $\phi_j\in\Kd_D(g_j)$ whose $1$-jets $F^{(j)}$ satisfy $|F^{(j)}(x_c)|=1$ at the centre $x_c$ of $B_0$. In \eqref{eq:jet} with $\mathbf q=0$ the coefficients $\mathbf M_i$ of $g_j$ are bounded. Hence the $F^{(j)}$ are bounded on $D$ (integrate along segments from $x_c$) and equicontinuous on compact subsets, and a subsequence converges uniformly on compact subsets of $D$ to $F=(\phi,\partial \phi)$ with $F(x_c)\ne0$. The $\partial F^{(j)}$ and $\partial\partial g_j$ are bounded, and they converge to $\partial F$ and $\partial\partial g$ in the sense of distributions. \emph{All} components of
\[
0=L_{g_j}^*\phi_j=\nabla_a\nabla_b\phi_j-g_{ab}\Box \phi_j-\phi_jR_{ab}\qquad(\text{for }g_j)
\]
are linear in $\partial\partial \phi_j$ and in $\partial\partial g_j$, with coefficients that are functions of $g_j,\partial g_j,F^{(j)}$ and converge uniformly on compact sets. They pass to the limit as distributions, and $L_g^*\phi=0$ in $D$, for $d=3$ also in the components $00$ and $0i$. In particular $\partial_iF=\mathbf M_iF$ with the smooth coefficients of $g$, so $\phi$ is smooth and $0\ne \phi\in\Kd_D(g)$, a contradiction.
\end{proof}

\subsection{Removing the kernel}
Let $B$ be a ball, $g$ smooth near $\overline B$, and $\phi_1,\dots,\phi_m$ a basis of $\Kd_B(g)$, $m\ge1$. For $v\in C^\infty_B$ with $L_gv=0$ let
\[
\qv(v)=\big(\ip{\mathsf Q_g(v,v)}{\phi_i}\big)_{i\le m}\in\RR^m .
\]
If $v,v'$ have disjoint supports, then $\mathsf Q_g(v,v')=0$. If $h$ is a small change of $g$ with support in $\overline B$ that keeps $R$, then $\ip{\mathsf Q_g(h,h)}{\phi_i}=0$ up to terms of third order. The kernel is thus a restriction of second order, and we first show that $\qv$ takes values in many directions.

\begin{lemma}\label{lem:q}
Let $y\in B$, $\mathfrak s\in\{1,-1\}$, $\delta>0$. In every neighbourhood of $y$ there is the support of a $v\in C^\infty_B$ with $L_gv=0$ and $|\qv(v)-\mathfrak s(\phi_1(y),\dots,\phi_m(y))|\le\delta$.
\end{lemma}

\begin{proof}
Let $k$ be a constant covector with $k^2>0$ at $y$, and $k(\partial_0)=0$ if $d=3$; it exists because a three-dimensional subspace of a Lorentzian space contains spacelike vectors. Let $B'$ be a small ball around $y$. The orthogonal complement of $k$ is Lorentzian. Let $e_0,e_1$ be smooth vector fields in it on $B'$ with $g(e_0,e_0)=-1$, $g(e_1,e_1)=1$, $g(e_0,e_1)=0$. Let $S$ be a multiple of $e_0e_1+e_1e_0$ if $\mathfrak s=1$, and of $e_0e_0+e_1e_1$ if $\mathfrak s=-1$, with indices lowered. In both cases $S_{ab}k^b=0$ and $\tr S=0$, and $S_{ab}S^{ab}=-2\mathfrak s$ before the factor is applied. We choose the factor such that $k^2S_{ab}S^{ab}=-8\mathfrak s$. Let $\chi\in C_c^\infty(B')$ with $\int\chi^2\sg\,dx=1$, and for $\lambda\to\infty$
\[
v_1=\lambda^{-1}\cos(\lambda\,k\cdot x)\,\chi S .
\]
As $\mathsf P_g(k,S)=0$, $L_gv_1=\sin(\lambda k\cdot x)\,\mathsf c_1+\lambda^{-1}\cos(\lambda k\cdot x)\,\mathsf c_0$ with $\mathsf c_0,\mathsf c_1\in C_c^\infty(B')$. By \eqref{eq:Theta} the tensor $v_2=v_1+\lambda^{-2}\sin(\lambda k\cdot x)\,\mathsf c_1\Theta$ satisfies $e_\lambda:=L_gv_2=O(\lambda^{-1+\alpha})$ in $C^\alpha$. As $e_\lambda\in L_gC_c^\infty(B')$, it is orthogonal to $\Kd_{B'}(g)$. With the operator $\Gp$ of Lemma~\ref{lem:G} for $B'$ let $v:=v_2-\Gp e_\lambda$. This is smooth with support in $\overline{B'}$, and $L_gv=0$.

\step{Comparison of $v$ and $v_1$.} The difference $v-v_1$ consists of $\lambda^{-2}\sin(\lambda k\cdot x)\mathsf c_1\Theta$, which is $O(\lambda^{-2})$ in $C^0$, $O(\lambda^{-1})$ in $C^1$, $O(1)$ in $C^2$, and of $-\Gp e_\lambda$, which is $O(\lambda^{-1+\alpha})$ in $C^2$. The tensor $v_1$ is $O(\lambda^{-1})$, $O(1)$, $O(\lambda)$ in $C^0,C^1,C^2$. In $\ip{\mathsf Q_g(v,v)-\mathsf Q_g(v_1,v_1)}{\phi_i}$ all terms therefore tend to $0$; for the products of $\Gp e_\lambda$ with $\partial\partial v_1$ integrate by parts once.

\step{The mean of $\mathsf Q_g(v_1,v_1)$.} For a plane wave $h=S\cos(k\cdot x)$ in flat space with $S_{ab}k^b=0$, $\tr S=0$ one finds $\mathsf Q(h,h)=h^{ab}\Box h_{ab}+\frac34\partial_ch_{ab}\partial^ch^{ab}$, with the mean $(-\frac12+\frac38)k^2S_{ab}S^{ab}=-\frac18k^2S_{ab}S^{ab}$. The terms of order one in $\mathsf Q_g(v_1,v_1)$ are those of this calculation at each point. It follows that $\mathsf Q_g(v_1,v_1)\to-\frac18\chi^2k^2S_{ab}S^{ab}=\mathfrak s\chi^2$ weakly, and $\qv(v)\to\mathfrak s\int\chi^2\phi_i\sg\,dx$. Choose first $B'$ small and then $\lambda$ large.
\end{proof}

\begin{proposition}\label{prop:kernel}
Let $B$ be a ball and $g$ smooth near $\overline B$. For every $\eta>0$ there is a smooth metric $\tilde g$ with $\tilde g-g\in C^\infty_B$, $\|\tilde g-g\|_{2,\alpha}\le\eta$, $R[\tilde g]=R[g]$ and $\Kd_B(\tilde g)=0$.
\end{proposition}

\begin{proof}
Let $\Kd_B(g)\ne0$, with the basis $\phi_1,\dots,\phi_m$.

\step{Directions.} The $\phi_i$ are linearly independent, so there are $y_1,\dots,y_m\in B$ for which the vectors $\mathsf b_j=(\phi_i(y_j))_{i\le m}$ form a basis of $\RR^m$. By Lemma~\ref{lem:q}, applied at $2m$ different points close to the $y_j$ and with a small $\delta$, there are $v_1,\dots,v_{2m}\in C^\infty_B$ with pairwise disjoint supports in $B$, $L_gv_l=0$, and $\qv(v_l)$ arbitrarily close to $\mathsf b_1,-\mathsf b_1,\dots,\mathsf b_m,-\mathsf b_m$. Zero is an interior point of the convex hull of the $\pm\mathsf b_j$, and this is an open condition. The $\qv(v_l)$ therefore span $\RR^m$, and there are numbers $c_l>0$ with $\sum_lc_l^2\qv(v_l)=0$.

\step{Solving.} Let $\mathcal N(h)=R[g+h]-R[g]-L_gh$. For small $h,h'\in C^{2,\alpha}_B$, $\|\mathcal N(h)-\mathcal N(h')\|_\alpha\le C(\|h\|_{2,\alpha}+\|h'\|_{2,\alpha})\|h-h'\|_{2,\alpha}$. Let $\hat\phi_i\in C_c^\infty(B)$ with $\ip{\hat\phi_i}{\phi_j}=\delta_{ij}$, and let $\mathcal P e=e-\sum_i\ip e{\phi_i}\hat\phi_i$, a projection onto the space $\mathcal M$ of Lemma~\ref{lem:G}. For $\mathsf a>0$ and $\mathsf y\in\RR^{2m}$, $|\mathsf y|\le\frac12$, let $v=\mathsf a\sum_lc_l(1+\mathsf y_l)^{1/2}v_l$. For small $\mathsf a$ the map $r\mapsto-\mathcal P\mathcal N(v+\Gp r)$ is a contraction in a ball of radius $C\mathsf a^2$ of $\mathcal M$. Its fixed point $r$ depends continuously on $\mathsf y$. It is smooth by the argument at the end of the proof of Lemma~\ref{lem:correction} below, with $\|h\|_{2,\alpha}=O(\mathsf a)$ in place of the power of $\lambda$ there; the smallness of $\mathsf a$ needed for this does not depend on the order of differentiation. With $h=v+\Gp r$ we have $L_gh=r$ and
\[
R[g+h]-R[g]=r+\mathcal N(h)=\sum_i\ip{\mathcal N(h)}{\phi_i}\,\hat\phi_i .
\]
As $h=v+O(\mathsf a^2)$,
\[
\big(\ip{\mathcal N(h)}{\phi_i}\big)_i=\qv(v)+O(\mathsf a^3)=\mathsf a^2\sum_lc_l^2\,\mathsf y_l\,\qv(v_l)+O(\mathsf a^3).
\]
The linear map $\mathsf y\mapsto\sum_lc_l^2\mathsf y_l\qv(v_l)$ onto $\RR^m$ has a linear right inverse. Hence the left side vanishes if $\mathsf y=\Xi(\mathsf y)$ with a certain continuous map $\Xi=O(\mathsf a)$, and by Brouwer's theorem there is such a $\mathsf y$, $\mathsf y=O(\mathsf a)$. Then $R[g+h]=R[g]$ and $h=\mathsf a\sum_lc_lv_l+O(\mathsf a^2)$ in $C^{2,\alpha}$. Let $\tilde g=g+h$.

\step{The kernel.} Suppose that $\Kd_B(\tilde g)\ne0$ for a sequence $\mathsf a\to0$. As in the proof of Lemma~\ref{lem:kernel} there are $\phi_{\mathsf a}\in\Kd_B(\tilde g)$ that converge, for a subsequence, in $C^1$ on compact subsets of $B$ to some $\phi\in\Kd_B(g)$, $\phi\ne0$. For each $l$, with \eqref{eq:Lchange},
\[
\begin{aligned}
0&=\int\big(L^*_{\tilde g}\phi_{\mathsf a}\big)^{ab}(v_l)_{ab}\sqrt{|\tilde g|}\,dx=\int \phi_{\mathsf a}\,L_{\tilde g}v_l\sqrt{|\tilde g|}\,dx,\\
L_{\tilde g}v_l&=2\mathsf Q_g(h,v_l)+O(\mathsf a^2)=2\mathsf ac_l\,\mathsf Q_g(v_l,v_l)+O(\mathsf a^2).
\end{aligned}
\]
Divide by $\mathsf a$ and let $\mathsf a\to0$: $\ip{\mathsf Q_g(v_l,v_l)}\phi=0$ for all $l$. As the $\qv(v_l)$ span $\RR^m$, $\phi=0$, a contradiction.
\end{proof}

\subsection{The correction}

\begin{lemma}\label{lem:correction}
Let $D,D^+,g$ be as above and $\Kd_D(g)=0$. Let $H(x,\theta)$ be a smooth symmetric tensor, $1$-periodic in $\theta$, $H=0$ for $x$ outside a compact subset of $D^+$ on which $k^2\ne0$, and $\mathsf P_g(k,H)=0$. Let $g_\lambda=g+\lambda^{-2}H(x,\lambda\,k\cdot x)$ and
\begin{equation}\label{eq:W}
\mathcal W_\lambda(h)=h+\lambda^{-2}\mathcal B(x,\lambda\,k\cdot x)h,\qquad\mathcal B(x,\theta)h:=-\mathbf a'(g)[h]\,[kkH(x,\theta)]\ \Theta,
\end{equation}
where $\mathbf a'(g)[h]$ is the derivative of $\mathbf a$ at $g$ in the direction $h$. Let $h^0=h^0_\lambda$ be smooth with compact support in $D^+$, $\|h^0\|_{2,\alpha}\le K_1\lambda^{\alpha-1}$. Let $R_*$ be a smooth function, and suppose that $e:=R[g_\lambda+\mathcal W_\lambda(h^0)]-R_*$ has support in $\overline D$ and $\|e\|_\alpha\le K_1\lambda^{\alpha-1}$. There are $\lambda_0,K_2$, depending on $g,k,H,D,K_1$, such that for $\lambda\ge\lambda_0$ there is $h\in C^\infty_D$ with
\[
R\big[g_\lambda+\mathcal W_\lambda(h^0+h)\big]=R_*,\qquad\|h\|_{2,\alpha}\le K_2\lambda^{\alpha-1}.
\]
\emph{Without oscillation:} there is $\delta_0>0$ such that for every $e\in C^\infty_D$ with $\|e\|_\alpha\le\delta_0$ there is $h\in C^\infty_D$ with $R[g+h]=R[g]+e$ and $\|h\|_{2,\alpha}\le2\|\Gp\|\,\|e\|_\alpha$.
\end{lemma}

\begin{proof}
A dot is $\partial_\theta$. We have $\partial g_\lambda=\partial g+\lambda^{-1}k\dot H+\dots$ and $\partial\partial g_\lambda=\partial\partial g+kk\ddot H+O(\lambda^{-1})$, and in the same way $\partial\partial\mathcal W_\lambda(h)=\partial\partial h+kk\ddot{\mathcal B}h+\lambda^{-1}(\dots)$. Therefore $R[g_\lambda+\mathcal W_\lambda(h)]$ is a smooth function of $x$, $\lambda k\cdot x$, $\lambda^{-1}$, $h$, $\partial h$, $\partial\partial h$ for small $h$, affine in $\partial\partial h$. At $\lambda^{-1}=0$ its linear part in $h$ is
\[
\mathbf a(g)[\partial\partial h]+\mathsf P_g(k,\ddot{\mathcal B}h)+\mathbf a'(g)[h]\,[\partial\partial g+kk\ddot H]+2\mathbf b(g)[\partial g,\partial h]+\mathbf b'(g)[h][\partial g,\partial g]=L_gh,
\]
because $\mathsf P_g(k,\ddot{\mathcal B}h)=-\mathbf a'(g)[h][kk\ddot H]$ by \eqref{eq:Theta}. Without $\mathcal B$ the coefficient of $h$ would contain the oscillating term $\mathbf a'(g)[h][kk\ddot H]$ of order one. Hence
\begin{equation}\label{eq:expand}
R[g_\lambda+\mathcal W_\lambda(h)]=R[g_\lambda]+L_gh+\mathcal N(h),\qquad\mathcal N(h)=\mathcal N_1(x,h,\partial h)\,\partial\partial h+\mathcal N_0(x,h,\partial h),
\end{equation}
where the linear part of $\mathcal N$ has coefficients of the form $\lambda^{-1}\mathsf c(x,\lambda k\cdot x,\lambda^{-1})$, and the rest is at least quadratic, with coefficients $\mathsf c(x,\lambda k\cdot x,\lambda^{-1},h,\partial h)$, all $\mathsf c$ smooth. The H\"older norm of $\mathsf c(x,\lambda k\cdot x,\dots)$ is at most $K\lambda^\alpha$. So for $h,h'$ of norm at most $r\le1$ in $C^{2,\alpha}$
\begin{equation}\label{eq:Nbounds}
\|\mathcal N(h)-\mathcal N(h')\|_\alpha\le K(\lambda^{\alpha-1}+\lambda^\alpha r)\|h-h'\|_{2,\alpha},\qquad\|\mathcal N_1(x,h,\partial h)\|_\alpha\le K(\lambda^{\alpha-1}+\lambda^\alpha r).
\end{equation}
We have to solve $L_gh=-e-[\mathcal N(h^0+h)-\mathcal N(h^0)]$. The right side has support in $\overline D$ if $h$ has. As $\Kd_D(g)=0$, $\Gp$ is defined on all of $C^\alpha_D$. Let $\mathcal F(h)=-\Gp\big(e+\mathcal N(h^0+h)-\mathcal N(h^0)\big)$. For $r=K\lambda^{\alpha-1}$ the Lipschitz constant of $\mathcal F$ is at most $K\lambda^{2\alpha-1}=K\lambda^{-1/2}$. For large $\lambda$ the map $\mathcal F$ is therefore a contraction of the ball of radius $2\|\Gp\|K_1\lambda^{\alpha-1}$ in $C^{2,\alpha}_D$ and has a fixed point $h$ there.

\step{Smoothness.} Let $h_0=0$, $h_{j+1}=\mathcal F(h_j)$. These tensors are smooth and converge to $h$ in $C^{2,\alpha}$. We claim that $\sup_j\|h_j\|_{m+2,\alpha}<\infty$ for every $m$; here $\lambda$ is fixed. This is true for $m=0$. For $|\mathbf m|=m\ge1$ we have, by \eqref{eq:expand},
\[
\partial^{\mathbf m}\big[\mathcal N(h^0+h_j)-\mathcal N(h^0)\big]=\mathcal N_1(x,h^0+h_j,\partial(h^0+h_j))\,\partial\partial\,\partial^{\mathbf m} h_j+\dots,
\]
where the dots are bounded in $C^\alpha$ by a function of $\lambda,m,h^0$ and $\|h_j\|_{m+1,\alpha}$. By \eqref{eq:tame} and \eqref{eq:Nbounds}
\[
\max_{|\mathbf m|=m}\|\partial\partial\,\partial^{\mathbf m} h_{j+1}\|_\alpha\le C_*K\lambda^{2\alpha-1}\max_{|\mathbf m|=m}\|\partial\partial\,\partial^{\mathbf m} h_j\|_\alpha+C\big(\lambda,m,\sup_j\|h_j\|_{m+1,\alpha}\big).
\]
The constants $C_*$ and $K$ do not depend on $m$. If $C_*K\lambda^{2\alpha-1}\le\frac12$, the claim follows by induction on $m$, and $h$ is smooth. The last statement of the lemma is proved in the same way with $H=0$, $h^0=0$ and $\delta_0$ in place of powers of $\lambda$.
\end{proof}

\subsection{One rank-one term in mode II}\label{sec:modeII}
\emph{The cover.}\ Let $\Dc=(D_j)$ be a locally finite cover of $\Omega$, of $\Omega'$ if $d=3$, by open sets that are star-shaped with respect to a ball, with balls $D_j^+\supset\overline{D_j}$ whose closures are compact subsets of $\Omega$ (of $\Omega'$). For Theorem~\ref{thm:B} one can take balls $D_j$. The cover is fixed for the whole construction. A metric $g$ on $\Omega$ is called \emph{$\Dc$-free} if $\Kd_{D_j}(g)=0$ for all $j$.

\begin{proof}[Proof of Proposition~\ref{prop:one} in mode II]
We go through the proof in Section~\ref{sec:proofone} and add what is new.

\step{Patches.} The function $\rho$ is so small that every $\overline{U_i}$ also lies in one of the sets of $\Dc$. Choose one and call it $D(U)$. The correction for $U$ will act in $D(U)$. Every compact set is met by finitely many $D_j$, and every $D_j$ by finitely many $U_i$, so a compact set is changed only finitely often. In \eqref{eq:ksmall} and before, note that the corrections change $J$ only by a scalar factor, since they do not change the density $\mathfrak j'$; so they do not change $\mathsf d(x)$ except by such factors.

\step{The metric.} Let $H^{\rm I}$ be the tensor $H$ in \eqref{eq:H}, and
\begin{equation}\label{eq:H2}
H=H^{\rm I}-\mathsf P_g(k,H^{\rm I})\,\Theta,\qquad g_\lambda=g+\lambda^{-2}H(x,\lambda\,k\cdot x).
\end{equation}
As $\tr H^{\rm I}=0$ and $k^bH^{\rm I}_{ab}=O(\rho)$, the new term is $O(\rho)$ together with its derivatives in $\theta$. Hence \eqref{eq:newT} and \eqref{eq:balance} hold for $g_\lambda$ in place of $g'$. By \eqref{eq:Theta} $\mathsf P_g(k,H)=0$, hence also $\mathsf P_g(k,\ddot H)=0$. As $R$ is affine in the second derivatives, and $\partial\partial g_\lambda=\partial\partial g+kk\ddot H+O(\lambda^{-1})$,
\[
R[g_\lambda]-R[g]=\lambda^{-1}\,\mathsf c(x,\lambda\,k\cdot x,\lambda^{-1}),\qquad\|R[g_\lambda]-R[g]\|_\alpha\le K\lambda^{\alpha-1},
\]
with a smooth function $\mathsf c$ whose support in $x$ is a compact subset of $U$.

\step{The correction.} Lemma~\ref{lem:correction} with $D=D(U)$, $h^0=0$, $R_*=R[g]$ gives $h\in C^\infty_{D(U)}$. Let
\begin{equation}\label{eq:corrected}
g'=g_\lambda+\mathcal W_\lambda(h),\qquad J'=\mathfrak j'/\sqrt{|g'|},\qquad s'=s .
\end{equation}
Then $R[g']=R[g]$, so $(g',J',s)$ is a state. We have $g'-g_\lambda=O_K(\lambda^{\alpha-1})$ in $C^2$, so $T[g']=T[g_\lambda]+O_K(\lambda^{\alpha-1})$ and $J'=\Gamma+O(\rho)+O_K(\lambda^{\alpha-1})$. Hence \eqref{eq:balance} and its consequence for $|J'|^2$ hold with $O_K(\lambda^{\alpha-1})$ in place of $O_K(\lambda^{-1})$. The metric changes by $O_K(\lambda^{-1})+O_K(\lambda^{\alpha-1})$ in $C^1$. In $D(U)\setminus U$ only the correction acts, and it is $O_K(\lambda^{\alpha-1})$ in $C^2$.

\step{The kernel.} For $\lambda\to\infty$ $g'\to g$ in $C^1$ with bounded second derivatives. By Lemma~\ref{lem:kernel}, applied to the finitely many $D_j$ that meet $D(U)$, $g'$ is $\Dc$-free for large $\lambda$.

\step{Order of the choices.} First $\rho$, as in mode I. Number all sets $U$ once and for all, independently of the order in which they are treated. For the sets in turn choose $\eta_1$ and $\Gamma$, then $H$, then the operator $\Gp$ for the present metric $g$ on $D(U)$, and then $\lambda=\lambda_U$ so large that the remaining errors of the set with number $m$ are below $2^{-m-3}\min_{\overline{D(U)}}\eta$. At a point there are at most five oscillations, and the terms $b\chi_U^2\sigma ff$ add up to $b\sigma ff$. The corrections change the state in other patches, before or after these are treated, only by errors of this kind in $C^2$. Altogether the errors add up to at most $\eta$.

\step{Sizes.} Lemma~\ref{lem:sizes} remains true in mode II, because $\partial^2(g'-g)$ differs from the expression used in its proof by $O(\rho)+O_K(\lambda^{\alpha-1})$. If everything is independent of $x^0$, work with $d=3$.
\end{proof}

\subsection{The start, and the end of the proof of Theorem~\ref{thm:B}}\label{sec:start}
Let $(g_0,J_0,s_0)$ be a strict subsolution. Choose $\Dc$, and pairwise disjoint balls $B_j$ with $\overline{B_j}\subset D_j$ (small balls around different points that form a discrete set). In every $B_j$ with $\Kd_{B_j}(g_0)\ne0$ apply Proposition~\ref{prop:kernel} with a small $\eta_j$, and keep the density $\sqrt{|g_0|}J_0$. The new metric has the same scalar curvature, and it is $\Dc$-free, because $D_j$ is connected and so $\Kd_{D_j}=0$ if $\Kd_{B_j}=0$. The inequalities \eqref{eq:sub2} are stable under small changes in $C^2$. We obtain a state with \eqref{eq:sub2} for the same function $s_0$, and the change uses up at most $\frac12\eta_0$ in (iii). With this state as the start the proof in Section~\ref{sec:conv2} gives Theorem~\ref{thm:B}. As all $D_j$ have compact closure in $\Omega$, all errors, those of the start and of the corrections included, can be made smaller than any given positive continuous function on $\Omega$. Theorem~\ref{thm:dust} is the case $p=0$, $\eps=n=s_0=-\tr T_0$. \qed

\section{Locality and non-uniqueness}\label{sec:local}

\subsection{Several states with common choices}
In this section several states are treated at the same time. Let $O\subset\Omega$ be open such that $Z:=\Omega\setminus O$ is the closure in $\Omega$ of its interior. Let finitely many states $(g^\iota,J^\iota,s^\iota)$ be given that all coincide on $Z$. (In mode II the functions $s^\iota$ may be different on $O$.) By the assumption on $Z$ all derivatives coincide on $Z$, too. In mode II we suppose in addition that for every $D\in\Dc$ and every $\iota$
\begin{equation}\label{eq:K}
\begin{gathered}
\Kd_D(g^\iota)=0,\quad\text{and $D\cap O$ is either empty or star-shaped}\\
\text{with respect to a ball, with }\Kd_{D\cap O}(g^\iota)=0 .
\end{gathered}
\end{equation}

\begin{lemma}[common step]\label{lem:common}
For every $\iota$ let $b^\iota,\sigma^\iota,f^\iota$ satisfy the hypotheses of Proposition~\textup{\ref{prop:one}} for $(g^\iota,J^\iota,s^\iota)$, and let them coincide on $Z$. For every $\eta$ the new states of Proposition~\textup{\ref{prop:one}} can be chosen such that they coincide on $Z$ and, in mode II, satisfy \eqref{eq:K}.
\end{lemma}

\begin{proof}
The function $\rho$, the sets $U$, their order and the $\chi_U$ are common to all $\iota$; $\rho$ is so small that it serves for all of them. Suppose that the states before $U$ coincide on $Z$, and in mode II satisfy \eqref{eq:K}.

\step{Case $U\subset O$.} Treat every $\iota$ separately. In mode II make the correction in $D(U)\cap O\supset U$ in place of $D(U)$; this is possible by \eqref{eq:K}. All changes vanish on $Z$: they are smooth, and in mode II their support lies in the closure of $D(U)\cap O$, so they vanish in the interior of $Z$.

\step{Case $U\not\subset O$.} Take $x_U\in U\cap Z$. If $\overline U$ meets the supports of all $\sigma^\iota$, then $J^{(0)\iota}(x_U)$ and $f^\iota(x_U)$ do not depend on $\iota$, and the same $k$ and $\ell$ serve for all $\iota$. Otherwise $\sigma^\iota=0$ on $\overline U$ for some $\iota$, and since the $\sigma^\iota$ coincide on $Z$, they all vanish on $\overline U\cap Z$. In this case put $\Gamma=J$ and $H=0$ for the $\iota$ with $\sigma^\iota=0$ on $\overline U$, and treat each of the others with its own $k$; by (d) in Lemma~\ref{lem:loop} nothing changes on $Z$. Take the same numbers $\eta_1,c_1,\delta$ in Lemma~\ref{lem:loop} and the same $\lambda$ for all $\iota$. This is possible, since these numbers have only to be small and $\lambda$ large. All formulas for $\Gamma$, $\mathcal Y$, $\mathfrak j'$, $H$, $g_\lambda$ and $\mathcal W_\lambda$ at $x$ contain only the values and the derivatives at $x$ of the state and of $b,\sigma,f$, so these objects coincide on $Z$. In mode I this finishes the proof.

In mode II let $D=D(U)$. For one state, $\iota=\iota_0$, let $h^0$ be the correction in $D$, $\|h^0\|_{2,\alpha}\le K\lambda^{\alpha-1}$. For the others let
\[
e^\iota:=R\big[g_\lambda^\iota+\mathcal W_\lambda^\iota(h^0)\big]-R[g^\iota].
\]
This function has support in $\overline D$ and vanishes on $Z$, because there it is equal to the same expression for $\iota_0$. It can therefore be different from $0$ only in $\overline D\cap O\subset\overline{D\cap O}$. If $D\cap O=\emptyset$, then $e^\iota=0$, and we put $h^\iota=0$. Otherwise $\|e^\iota\|_\alpha\le K\lambda^{\alpha-1}$ by \eqref{eq:expand}, \eqref{eq:Nbounds} and the estimate after \eqref{eq:H2}, and Lemma~\ref{lem:correction} for the set $D\cap O$ with this $h^0$ gives $h^\iota\in C^\infty_{D\cap O}$ with $R[g_\lambda^\iota+\mathcal W_\lambda^\iota(h^0+h^\iota)]=R[g^\iota]$ and $\|h^\iota\|_{2,\alpha}\le K\lambda^{\alpha-1}$. The new metrics coincide on $Z$, and all estimates in the proof of Proposition~\ref{prop:one} hold for them.

In both cases \eqref{eq:K} remains true for large $\lambda$ by Lemma~\ref{lem:kernel}, applied to the finitely many sets $D_j$ and $D_j\cap O$ with $D_j\cap D(U)\ne\emptyset$.
\end{proof}

\begin{lemma}[common steps of the iteration]\label{lem:commonit}
Let all $(g^\iota,J^\iota,s^\iota)$ satisfy \eqref{eq:sub2}, or let all satisfy \eqref{eq:later1} with the same function $\tau\le y_0\min_\iota w(s^\iota)$. Then the new states of Proposition~\textup{\ref{prop:first}}, with a common $\tau$ that is smaller than all $\tau_*^\iota$, or of Proposition~\textup{\ref{prop:later}} can be chosen such that they coincide on $Z$ and, in mode II, satisfy \eqref{eq:K}.
\end{lemma}

\begin{proof}
We choose the decompositions such that $b^\iota,\sigma^{(j)\iota},f^{(j)\iota}$ coincide on $Z$ and apply Lemma~\ref{lem:common} to each term. In the later steps this is automatic: by \eqref{eq:twelveA} and the definition of the global frame, $b$, $\sigma^{(j)}$ and $f^{(j)}$ at $x$ are functions of $g(x)$, $J(x)$, $s(x)$, $\tau(x)$ and $T[g](x)$. In the first step $b^\iota=\kappa_\tau(s^\iota)$ coincide on $Z$, and so do the $A_\tau^\iota$. For $x\in Z$ take for all $\iota$ the vectors $f_l$ and the affine functions $c_l$ of Lemma~\ref{lem:decomp}(b) that belong to the common tensor $A_\tau^\iota(x)$, and a neighbourhood of $x$ in which they serve for all $\iota$. For $x\in O$ take a neighbourhood that lies in $O$ and choose for each $\iota$ separately. The refinement $(V)$ of this cover and the $\chi_V$ are common. For every $V$ fix one of the sets of the cover that contains it, and use its data. Where the data depend on $\iota$, $\supp\chi_V\subset V\subset O$. Hence the $\sigma^{(j)\iota}$ and $f^{(j)\iota}$ coincide on $Z$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:E}(a)}
Let $O=\Omega\setminus Z$. In mode I apply Lemma~\ref{lem:commonit} in every step of Section~\ref{sec:conv2} to the two states, with $\tau_1$ smaller than required for each of them and with common $\eta$. The two sequences coincide on $Z$, and so do their limits.

In mode II we have to find a cover $\Dc$ and a start with \eqref{eq:K}. Let $z\in\partial Z\cap\Omega$ be the origin of Cartesian coordinates $x=(x',x^d)$ in which $O=\{x^d>\mathsf h(x')\}$ near $0$, $\mathsf h(0)=0$, with a function $\mathsf h$ that satisfies a Lipschitz condition with a constant $L\ge1$. For small $r$ let
\[
D=\{|x'|<r,\ |x^d|<4(L+1)r\},
\]
and let $B_0$ be the ball of radius $\frac r4$ around the point $(0,(4L+3.5)r)$. Then $D$ is convex and $\overline{B_0}\subset D$. In $D$ we have $\mathsf h(x')<Lr$, so $D\cap\{x^d\ge Lr\}\subset O$, and $\overline{B_0}\subset D\cap O$. \emph{The set $D\cap O$ is star-shaped with respect to $B_0$:} let $x\in D\cap O$ and $\bar x\in\overline{B_0}$. If $x^d\ge Lr$, the segment from $x$ to $\bar x$ stays in $D\cap\{x^d\ge Lr\}$. If $x^d<Lr$, then $\bar x^d-x^d>(3L+3)r$ and $|\bar x'-x'|<\frac54r$, so the segment rises with a slope larger than $L$ and stays above the graph.

Cover $\Omega$ by such cylinders with centres on $\partial Z$ and by balls whose closures do not meet $\partial Z$, so that $D\cap O$ is $D$ or empty for them. All these sets are taken so small that a ball $D^+\supset\overline D$ has its closure in $\Omega$. Take a locally finite subfamily $\Dc$ that covers $\Omega$. Choose pairwise disjoint small balls $B_j$ with $\overline{B_j}\subset D_j\cap O$ if this set is not empty, and $\overline{B_j}\subset D_j$ otherwise. Apply Proposition~\ref{prop:kernel} in the $B_j$ as in Section~\ref{sec:start}; for $B_j\subset O$ this is done for each of the two metrics separately, otherwise with the same change for both. Then \eqref{eq:K} holds, since $D_j$ and $D_j\cap O$ are connected and contain $B_j$, and the states coincide on $Z$. Now proceed as in mode I. In the stationary case do this in $\Omega'$. \qed

\subsection{End points of broken geodesics}\label{sec:end}
To show that two solutions are different we need a way to find the same point of spacetime in both. Let $z$ be an interior point of $Z$ with a fixed frame of tangent vectors, and $\mathsf v=(\mathsf v_1,\dots,\mathsf v_m)$, $\mathsf v_j\in\RR^4$. For a $C^2$ metric $g$ on $\Omega$ let $\End(g;\mathsf v)$ be the end point of the broken geodesic that starts at $z$ and whose $j$-th piece has the initial velocity with the components $\mathsf v_j$, with respect to the frame transported in parallel along the pieces before, and the parameter length $1$, if it exists in $\Omega$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item As $\Omega$ is connected, for given $g$ every point of $\Omega$ is $\End(g;\mathsf v)$ for some $m$ and $\mathsf v$: the set of these points is open and closed in $\Omega$.
\item If $\End(g;\mathsf v)$ exists and $g_\nu\to g$ in $C^1_{loc}$, then $\End(g_\nu;\mathsf v)\to\End(g;\mathsf v)$: geodesics and parallel transport satisfy differential equations whose coefficients converge uniformly, and those of the limit are Lipschitz.
\item Let $\Psi$ and $\Psi'$ be $C^2$ isometric embeddings of $(\Omega,g)$ and $(\Omega,g')$ into a four-dimensional Lorentzian manifold $\widehat\Omega$ with a metric of class $C^2$ (and an atlas of class $C^3$), and let $\Psi=\Psi'$ on $Z$. If both end points exist, then
\[
\Psi(\End(g;\mathsf v))=\Psi'(\End(g';\mathsf v)).
\]
Indeed, $\Psi$ maps geodesics and parallel fields of $g$ to those of $\widehat\Omega$, and $\Psi'$ does the same for $g'$. As $\Psi=\Psi'$ near $z$, both sides are the end point of the same broken geodesic in $\widehat\Omega$. Moreover, $\partial\partial\Psi$ is a function of $\Psi$, $\partial\Psi$ and the connections, which are of class $C^1$. So $\Psi$ is of class $C^3$, and it maps $T[g]$ to the energy tensor of $\widehat\Omega$; the same holds for $\Psi'$ and $T[g']$.
\end{enumerate}

\subsection{Proof of Theorem~\ref{thm:E}(b)}\label{sec:tree}
We work in mode II for every law; the functions $s$ of the family will be different, but each is prescribed.

\step{Preparation.} Let $x_*\in\Omega\setminus Z$, let $\mathfrak b$ be a ball around $x_*$ with $\overline{\mathfrak b}\subset\Omega\setminus Z$, and $O=\mathfrak b$. In the stationary case $\mathfrak b\subset\Omega'$ and $O=\RR\times\mathfrak b$. The lemmas above are applied with this $O$, that is with $\Omega\setminus O$, which contains the given set $Z$, in the place of $Z$. Let $\Dc$ consist of balls. The intersection of two balls is convex, so it is empty or star-shaped with respect to a ball. By Proposition~\ref{prop:kernel} in small disjoint balls $B_j$, with $\overline{B_j}\subset D_j\cap\mathfrak b$ if this set is not empty and $\overline{B_j}\subset D_j$ otherwise, we may assume that $\Kd_{D_j}(g_0)=0$ for all $j$ and $\Kd_{D_j\cap\mathfrak b}(g_0)=0$ whenever $D_j\cap\mathfrak b\ne\emptyset$. Then also $\Kd_{\mathfrak b}(g_0)=0$. This remains so for all states below, because it is part of \eqref{eq:K}. Let $R_*(s)=8\pi(\eps(s)-3p(s))$.

\step{A plateau.} Let $\tilde s=s_0+\chi(\frac{x-x_*}r)(s_0(x_*)-s_0)$, where $\chi\in C_c^\infty$ is $1$ near $0$. On the support of $\chi(\frac{x-x_*}r)$ the difference $s_0(x_*)-s_0$ is $O(r)$, so $e:=R_*(\tilde s)-R_*(s_0)$ satisfies $\|e\|_\alpha=O(r^{1-\alpha})$, and its support is in $\mathfrak b$ for small $r$. By the last part of Lemma~\ref{lem:correction} on $\mathfrak b$ there is a metric with the scalar curvature $R_*(\tilde s)$ that differs from $g_0$ only in $\overline{\mathfrak b}$ and by $O(r^{1-\alpha})$ in $C^{2,\alpha}$. For small $r$ this metric, the old density $\sqrt{|g_0|}J_0$ and $\tilde s$ form a strict subsolution, and the kernels are still trivial by Lemma~\ref{lem:kernel}. We call it $(g_0,J_0,\tilde s)$. The function $\tilde s$ has a constant value $s_*$ on a ball $\mathfrak b_1$ around $x_*$. Now choose a point $z\in\intr Z$ and $\mathsf v$ with $\End(g_0;\mathsf v)=x_*$, and $\varphi\in C_c^\infty(\mathfrak b_1)$ with $\varphi=1$ on a smaller ball $\mathfrak b_2$ around $x_*$. (In the stationary case $\varphi$ is a function on $\RR^3$, and the balls are balls in $\Omega'$, times $\RR$.) All later changes together are made so small in $C^1$ that $\End(\,\cdot\,;\mathsf v)$ stays in $\mathfrak b_2$; this is possible by (2) in Section~\ref{sec:end}.

\step{A tree of states.} Let $\delta_1>\delta_2>\dots>0$ with $\delta_{j+1}\le\frac13\delta_j$. We construct states $(g_q^\iota,J_q^\iota,s_q^\iota)$ for $\iota\in\{0,1\}^q$, $q=0,1,2,\dots$, with
\[
s_q^\iota=\tilde s+\Big(\sum_{j\le q}\iota_j\delta_j\Big)\varphi,
\]
all equal outside $\mathfrak b$. For $q=0$ take $(g_0,J_0,\tilde s)$. Given the $2^q$ states of stage $q$, first replace each of them, $(g,J,s)$, by two states. For $\iota_{q+1}=0$ take the state itself. For $\iota_{q+1}=1$ take the function $s+\delta_{q+1}\varphi$ and a metric with the scalar curvature $R_*(s+\delta_{q+1}\varphi)$ that differs from $g$ only in $\overline{\mathfrak b}$ and by $O(\delta_{q+1})$ in $C^{2,\alpha}$; it exists by the last part of Lemma~\ref{lem:correction} on $\mathfrak b$. The density $\sg J$ is kept. Let $\delta_{q+1}$ be small, depending on these $2^q$ states, such that the following holds.
\begin{itemize}
\item The conditions of the next step remain true. For $q=0$ these are the inequalities \eqref{eq:sub2}. For $q\ge1$ it is \eqref{eq:later1} with $\tau=\tau_q$: the tensor $\mathcal E$, formed with the new values of $p$ and $\kappa_\tau$, changes by $O(\delta_{q+1})$, and $\tau_q\le y_0w$ holds if $\tau_1\le\frac14y_0w(\tilde s)$ and $\sum\delta_j$ is small.
\item The change of the metric is at most $2^{-q-3}\eta_0$ in $C^{2,\alpha}$, and for $q\ge1$ also at most $2^{-q-1}\eta_*$, with the function $\eta_*$ of condition (2) in Section~\ref{sec:conv2}; and the function $\eta$ of the steps $q\ge1$ is taken at most $2^{-q-1}\eta_*$. The change of the metric alters the angles that occur in this condition by at most $3^{-q}$.
\item The kernels remain trivial, by Lemma~\ref{lem:kernel}.
\end{itemize}
Then do the next step of Section~\ref{sec:conv2} for all $2^{q+1}$ states with common choices, according to Lemma~\ref{lem:commonit}.

For every $\iota\in\{0,1\}^{\NN}$ the states of its initial segments converge as in Section~\ref{sec:conv2}, because the additional changes of the metric are summable in $C^{2,\alpha}$ and do not change the directions of $J$. The limits $(g^\iota,u^\iota,s^\iota)$ satisfy (i), (ii), (iii) with $s^\iota=\tilde s+(\sum_j\iota_j\delta_j)\varphi$, which is smooth and as close to $s_0$ as we like. They all coincide outside $\mathfrak b$, hence on $Z$.

\step{No two fit into one spacetime.} Let $\Psi,\Psi'$ be $C^2$ isometric embeddings of $(\Omega,g^\iota)$ and $(\Omega,g^{\iota'})$ into the same manifold $\widehat\Omega$, as in (3) of Section~\ref{sec:end}, that agree on $Z$. Then the points $\End(g^\iota;\mathsf v)$ and $\End(g^{\iota'};\mathsf v)$ have the same image in $\widehat\Omega$, and the tensors $T[g^\iota]$ and $T[g^{\iota'}]$ at these points are mapped to the same tensor. Hence $T^a{}_b$ has the same eigenvalues at both points, namely $-\eps$, which belongs to the timelike eigenvector, and $p$. Both end points lie in $\mathfrak b_2$, so $(\eps,p)$ has the same value at the parameters $s_*+\sum\iota_j\delta_j$ and $s_*+\sum\iota'_j\delta_j$. As $(\eps',p')\ne(0,0)$, the map $s\mapsto(\eps,p)$ is injective near $s_*$; so for small $\delta_1$ the two sums are equal. Since $\delta_{j+1}\le\frac13\delta_j$, $\sum_{i>j}\delta_i\le\frac12\delta_j$, and it follows that $\iota=\iota'$. An isometry $\Psi:\Omega\to\Omega$ from $g^\iota$ to $g^{\iota'}$ that is the identity on $Z$ is the special case in which $\widehat\Omega=(\Omega,g^{\iota'})$ and $\Psi'$ is the identity. \qed

\begin{remark}\label{rem:familybd}
The construction in (b) is that of Theorem~\ref{thm:B} with additional changes in the compact set $\overline{\mathfrak b}$ (times $\RR$ in the stationary case). Outside $\overline{\mathfrak b}$ (times $\RR$) all states of one stage are equal. The choices in the proof of Lemma~\ref{lem:boundary}, namely $\tau_1$, the cover that gives the sets $V$, the function $\eta_*$ and the sizes of the errors, only have to be small, so they can be made in common as in Lemmas~\ref{lem:common} and~\ref{lem:commonit}; the normalised $f^{(j)}$ and $\sigma^{(j)}$ coincide where the states do. The estimates in that proof are estimates at single points. So the bounds of Lemma~\ref{lem:boundary} hold for all members of the family at all points outside $\overline{\mathfrak b}$ (times $\RR$), and near $\partial\Omega$ the last part of this lemma applies to each of them.
\end{remark}

\section{Limits: proofs of Theorems~\ref{thm:C} and~\ref{thm:D}}\label{sec:limitproofs}

\subsection{Convergence of the energy tensor}
$G_{ab}[g]$ is a sum of terms $\mathsf c(g)\,\partial\partial g$ and $\mathsf c(g)\,\partial g\,\partial g$ with smooth functions $\mathsf c$. If $g_\nu\to g$ in $C^1_{loc}$, then $\partial\partial g_\nu\to\partial\partial g$ in the sense of distributions, with coefficients that converge in $C^1$. So
\begin{equation}\label{eq:Tconv}
T_\nu:=T[g_\nu]\to T[g]\qquad\text{in the sense of distributions.}
\end{equation}
If the first derivatives are only bounded, this is false in general, because products of two of them need not converge to the product of the limits.

\begin{proof}[Proof of Theorem~\ref{thm:C}]
On a compact set all $s_\nu$ with large $\nu$ have values in a compact part of $I$. So $p,w,n,\kappa$ at $s_\nu$ converge uniformly there to their values at $s$, and $\kappa,n\ge1/K$. Taking the trace of \eqref{eq:Tconv} we get $\tr T[g]=3p(s)-\eps(s)$, and
\[
\kappa(s_\nu)J_\nu J_\nu=T_\nu-p(s_\nu)g_\nu^{-1}\to \bar T:=T[g]-p(s)\ginv
\]
in the sense of distributions. For a smooth covector field $\xi$ the functions $\kappa(s_\nu)J_\nu(\xi)^2\ge0$ are therefore bounded in $L^1_{loc}$. So $J_\nu$ is bounded in $L^2_{loc}$; let $J$ be the weak limit of a subsequence. Integrate
\[
\kappa(s_\nu)J_\nu(\xi)^2\ge2\kappa(s_\nu)J_\nu(\xi)J(\xi)-\kappa(s_\nu)J(\xi)^2
\]
against a test function $\varphi\ge0$. As $\varphi\,\kappa(s_\nu)J(\xi)$ converges strongly in $L^2$, it follows that $\bar T(\xi,\xi)\ge\kappa(s)J(\xi)^2$ almost everywhere. A countable dense set of $\xi$ gives the first inequality in \eqref{eq:weaksub}, and then $J\in L^\infty_{loc}$, because $\bar T$ is continuous. As $\sqrt{|g_\nu|}\to\sg$ uniformly on compact sets, $\nabla_aJ^a=0$.

Let $\mathbf t$ be a smooth future directed vector field with $g(\mathbf t,\mathbf t)=-1$. By the reversed Cauchy--Schwarz inequality for $g_\nu$, $-g_\nu(J_\nu,\mathbf t)\ge n(s_\nu)(1-o(1))$ locally uniformly, so $-g(J,\mathbf t)\ge n(s)>0$ almost everywhere. For a countable dense set of $\mathbf t$ this says that $J$ is future timelike with $|J|\ge n(s)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}(a)]
Let $t_\nu=\tr T_\nu$. As $\Pi$ is affine, $p(s_\nu)=\Pi(t_\nu)\to\Pi(\tr T)$ and $T_\nu-p(s_\nu)g_\nu^{-1}\to T-\Pi(\tr T)\ginv$ in the sense of distributions. For a smooth covector field $\xi$ and a test function $\varphi\ge0$, $\int\varphi(T_\nu-p(s_\nu)g_\nu^{-1})(\xi,\xi)=\int\varphi\,w(s_\nu)u_\nu(\xi)^2\ge0$, and $-\tr(T_\nu-p(s_\nu)g_\nu^{-1})=w(s_\nu)\ge0$. Both inequalities pass to the limit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}(b)]
Taking the trace of \eqref{eq:Tconv} we get $n_\nu=-\tr T_\nu\to-\tr T=n$ in the sense of distributions, so $n\ge0$. Let $J_\nu=n_\nu u_\nu$ and let $\xi$ be a smooth covector field. As $2|u_\nu(\xi)|\le1+u_\nu(\xi)^2$,
\[
2|J_\nu(\xi)|\le n_\nu+T_\nu(\xi,\xi),\qquad T_\nu(\xi,\xi)-2c\,J_\nu(\xi)+c^2n_\nu=n_\nu\,(u_\nu(\xi)-c)^2\ge0\quad(c\in\RR).
\]
The right side of the first inequality is nonnegative and converges in the sense of distributions to the continuous function $n+T(\xi,\xi)$. So the $J_\nu$ are bounded in $L^1_{loc}$, a subsequence converges to a vector-valued measure, and this measure is $J\,dx$ with $J\in L^\infty_{loc}$. The second relation gives $T(\xi,\xi)-2c\,J(\xi)+c^2n\ge0$ almost everywhere, for all rational $c$ and a countable dense set of $\xi$, hence for all $c$ and $\xi$. This says $n\,T(\xi,\xi)\ge J(\xi)^2$ where $n>0$, and $J(\xi)=0$ where $n=0$.

Let $\mathbf t$ be a smooth future directed vector field with $g(\mathbf t,\mathbf t)=-1$ and $l_\nu=(-g_\nu(\mathbf t,\mathbf t))^{1/2}$, so $l_\nu\to1$ locally uniformly. By the reversed Cauchy--Schwarz inequality $-g_\nu(J_\nu,\mathbf t)\ge n_\nu l_\nu$, and in the limit $-g(J,\mathbf t)\ge n$ almost everywhere. For a countable dense set of $\mathbf t$ this says that $J$ is future timelike with $|J|\ge n$ where $n>0$. As $\sqrt{|g_\nu|}\to\sg$ locally uniformly, the conservation of the $J_\nu$ implies that of $J$.

Conversely, strict inequalities \eqref{eq:dustcurrent} say that $(g,J,n)$ is a strict subsolution for the law of dust. The solutions of Theorem~\ref{thm:A} for it with $\eta_0=1/\nu$ converge to $(g,J)$, and by (iii) their velocities are future directed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}(c)]
\step{Necessity.} $\tr T_\nu=0$ gives $\tr T=0$. Let $\mathbf t$ be a covector field of class $C^2$ on an open set, timelike and normalised for $g$, and $l_\nu^2:=-g_\nu^{-1}(\mathbf t,\mathbf t)$, so $l_\nu\to1$ locally uniformly. As $u_\nu(\mathbf t)^2\ge l_\nu^2$,
\begin{equation}\label{eq:energybound}
T_\nu(\mathbf t,\mathbf t)=4p_\nu u_\nu(\mathbf t)^2-l_\nu^2p_\nu\ge3p_\nu u_\nu(\mathbf t)^2\ge3l_\nu^2p_\nu\ge0 .
\end{equation}
The left side converges as a distribution, so it is bounded in $L^1_{loc}$, and so is $p_\nu\ge0$. For a subsequence $p_\nu\,dx$ converges to a measure. By \eqref{eq:energybound} this measure is at most $\frac13T(\mathbf t,\mathbf t)\,dx$, so it is $\bar p\,dx$ with a locally bounded measurable $\bar p\ge0$. The tensors $T_\nu-p_\nu g_\nu^{-1}=4p_\nu u_\nu u_\nu\ge0$ converge to $T-\bar p\ginv$, so $T\ge\bar p\ginv$ almost everywhere. If $\ginv(\xi,\xi)\ge0$ this gives $T(\xi,\xi)\ge0$, almost everywhere and by continuity everywhere. For timelike $\xi$ pass to the limit in \eqref{eq:energybound}.

\step{Sufficiency.} Let $T>0$, $\tr T=0$, and let $p>0$ be smooth with $T>p\ginv$. Such $p$ exist: locally one can take a small constant, and the condition is convex in $p$, so a partition of unity gives a global $p$. The law $\eps=3p$, $n=p^{3/4}$ with $s=p$ satisfies $\tr T=0=3p-\eps$. By Proposition~\ref{prop:metricsub} there is $J_0$ such that $(g,J_0,p)$ is a strict subsolution without conservation. Apply Theorem~\ref{thm:B} with $\eta_0=1/\nu$.
\end{proof}

\subsection{Radiation with its current}
The function $p\mapsto n=cp^{3/4}$ is concave, and nothing is known about the convergence of $p_\nu$. For this reason we need the following inequality for means.

\begin{lemma}\label{lem:mix}
Let a probability measure be given, with mean $\EE$, and let $p\ge0$ and $u$ be measurable functions with values in $\RR$ and in the future unit timelike vectors of a fixed Lorentzian space, such that all components of $p\,uu$ have a finite mean. Let $\bar p=\EE[p]$, $J=\EE[p^{3/4}u]$, $T=\EE[4p\,uu+p\,\ginv]$. Then \eqref{eq:radcurrent} holds with $c=1$ and $\hat p=\min(\bar p,|J|^{4/3})$.
\end{lemma}

\begin{proof}
If $\bar p=0$, everything vanishes. Let $\bar p>0$. By the Cauchy--Schwarz inequality, for every covector $\xi$
\begin{equation}\label{eq:CS}
J(\xi)^2=\EE\big[p^{1/4}\,p^{1/2}u(\xi)\big]^2\le\EE[p^{1/2}]\;\EE[p\,u(\xi)^2].
\end{equation}
\emph{Case $|J|\ge\bar p^{3/4}$.} Then $\hat p=\bar p$. As $\EE[p^{1/2}]\le\bar p^{1/2}$, \eqref{eq:CS} gives $T-\bar p\ginv=4\EE[p\,uu]\ge4\bar p^{-1/2}JJ$.

\emph{Case $|J|<\bar p^{3/4}$.} Then $\hat p=|J|^{4/3}<\bar p$. By the reversed triangle inequality and Jensen's inequality $\hat p^{3/4}=|J|\ge\EE[p^{3/4}]\ge\EE[p^{1/2}]^{3/2}>0$. Write $J=\hat p^{3/4}\uh$. Then $\EE[p^{1/2}]\le\hat p^{1/2}$, and \eqref{eq:CS} gives $\hat p\,\uh\uh\le\EE[p\,uu]$. We have to show that
\[
A:=4\EE[p\,uu]+(\bar p-\hat p)\ginv-4\hat p\,\uh\uh\ge0 .
\]
If $\ginv(\xi,\xi)\ge0$ this is clear. Let $\ginv(\xi,\xi)=-1$. In an orthonormal frame with $\xi$ as time covector $u(\xi)^2=1+\sum_iu_i^2$ and $\uh(\xi)^2=1+\sum_i\uh_i^2$. By the inequality for the three spatial covectors
\[
\EE[p\,u(\xi)^2]-\hat p\,\uh(\xi)^2=\bar p-\hat p+\sum_i\big(\EE[p\,u_i^2]-\hat p\,\uh_i^2\big)\ge\bar p-\hat p ,
\]
and $A(\xi,\xi)\ge4(\bar p-\hat p)-(\bar p-\hat p)\ge0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}(d)]
\step{Necessity.} Let $|\cdot|_{\mathrm e}$ be the Euclidean norm of the components, also for timelike vectors. By (c) $\tr T=0$. Let $x\in\Omega$, and let $\varphi_\rho\ge0$, $\int\varphi_\rho=1$, be a mollifier with support in the ball of radius $\rho$ around $x$. By \eqref{eq:energybound} $\limsup_\nu\int\varphi_\rho\,p_\nu|u_\nu|_{\mathrm e}^2$ is for small $\rho$ at most a constant that does not depend on $\rho$. As $|u_\nu|_{\mathrm e}\ge1/K$, $p_\nu^{3/4}|u_\nu|_{\mathrm e}\le K(p_\nu|u_\nu|_{\mathrm e}^2)^{3/4}$, and $\int\varphi_\rho\,p_\nu^{3/4}|u_\nu|_{\mathrm e}\le K(\int\varphi_\rho\,p_\nu|u_\nu|_{\mathrm e}^2)^{3/4}$. Hence $J$ is a locally bounded function. As $u_\nu$ is continuous, on the ball all $u_\nu(y)$ point to the same side of the cone; since \eqref{eq:radcurrent} does not change under $J\mapsto-J$, let this be the future. Move the vectors $u_\nu(y)$ into the space with the metric $g(x)$ by linear maps that carry $g_\nu(y)$ to $g(x)$ and differ from the identity by $O(\rho+\|g_\nu-g\|_{C^0})$. The errors in the means of $4p_\nu u_\nu u_\nu+p_\nu g_\nu^{-1}$ and of $p_\nu^{3/4}u_\nu$ are $O(\rho+o(1))$. Apply Lemma~\ref{lem:mix} with the measure $\varphi_\rho\,dy$ and with $J/c$ in place of $J$. Let $\nu\to\infty$ along a subsequence with $p_\nu\,dx\to\bar p\,dx$. The means converge to those of $T,\bar p,J$ with $\varphi_\rho$, up to $O(\rho)$. The number $\hat p$ is a continuous function of the means of $p$ and $J$, and \eqref{eq:radcurrent} is a closed condition. Now let $\rho\to0$. At every common Lebesgue point of $\bar p$ and $J$ this gives \eqref{eq:radcurrent} with $\hat p=\min(\bar p,(|J|/c)^{4/3})$, which is measurable. (If $u_\nu$ changes the side from one $\nu$ to the next, pass to a subsequence.)

\step{Sufficiency.} First, for a fixed point $x$ and a fixed $\xi$ the function $T(\xi,\xi)-\hat p\,\ginv(\xi,\xi)-4c^{-2}\hat p^{-1/2}J(\xi)^2$ is concave in $\hat p>0$. The set of the $\hat p>0$ for which both inequalities \eqref{eq:radcurrent} are strict at $x$ is therefore an interval. Strictness is an open condition in $(x,\hat p)$, and a partition of unity gives a smooth function $\hat p>0$ on $\Omega$ for which they are strict everywhere. Let $s=\hat p$, $p=\hat p$, $w=4\hat p$, $n=c\hat p^{3/4}$, so $\kappa=4c^{-2}\hat p^{-1/2}$. Then \eqref{eq:sub1} is $\tr T=0$ and $\nabla_aJ^a=0$, and \eqref{eq:radcurrent} with strict signs is \eqref{eq:sub2}. Hence $(g,J,\hat p)$ is a strict subsolution, and Theorem~\ref{thm:B} with $\eta_0=1/\nu$ gives the sequence: by (iii) $\sqrt{|g_\nu|}\,n u_\nu-\sg J=\partial_b\beta_\nu^{ab}\to0$ in the sense of distributions.
\end{proof}

\subsection{Convex laws, and an example}\label{sec:complements}

\begin{proposition}[convex laws]\label{prop:convex}
Let a law be given with $\eps\ge0$ and $p\ge0$. Let the values of $3p-\eps$ form an open interval $\mathcal T$, and let $p=\Pi(3p-\eps)$ with a smooth convex function $\Pi$ on $\mathcal T$. Let $g_\nu\in C^2(\Omega)$ satisfy \textup{(i)} of Theorem~\textup{\ref{thm:A}} with measurable $s_\nu,u_\nu$, and let $g_\nu\to g$ in $C^1_{loc}(\Omega)$, $g\in C^2(\Omega)$. If $\tr T[g]$ has all its values in $\mathcal T$, then $T[g]\ge\Pi(\tr T[g])\,\ginv$.
\end{proposition}

\begin{proof}
Let $t_\nu=\tr T_\nu$, $t=\tr T$ and write $\eps_\nu,p_\nu$ for the values of the law at $s_\nu$. Let $\xi$ be a covector field of class $C^2$ on an open set with $\ginv(\xi,\xi)=-1$, and $l_\nu^2=-g_\nu^{-1}(\xi,\xi)\to1$. As $u_\nu(\xi)^2\ge l_\nu^2$,
\begin{equation}\label{eq:convexenergy}
T_\nu(\xi,\xi)=(\eps_\nu+p_\nu)u_\nu(\xi)^2-l_\nu^2p_\nu\ge l_\nu^2\,\eps_\nu\ge0 .
\end{equation}
By \eqref{eq:Tconv} the left side is bounded in $L^1_{loc}$, hence so are $\eps_\nu$ and, since $t_\nu\to t$ in the sense of distributions, $p_\nu=\frac13(t_\nu+\eps_\nu)\ge0$. For a subsequence $p_\nu\,dx$ converges to a measure $\bar{\mathsf p}$. For every $c\in\mathcal T$ we have $p_\nu\ge\Pi(c)+\Pi'(c)(t_\nu-c)$, and so $\bar{\mathsf p}\ge[\Pi(c)+\Pi'(c)(t-c)]\,dx$. Taking the supremum over a countable dense set of $c$ gives $\bar{\mathsf p}\ge\Pi(t)\,dx$. The tensors $T_\nu-p_\nu g_\nu^{-1}\ge0$ converge to $T\,dx-\ginv\,\bar{\mathsf p}\ge0$. If $\ginv(\xi,\xi)\ge0$, it follows that $T(\xi,\xi)\ge\Pi(t)\,\ginv(\xi,\xi)$. If $\ginv(\xi,\xi)<0$, then \eqref{eq:convexenergy} gives $T(\xi,\xi)\ge0\ge\Pi(t)\,\ginv(\xi,\xi)$, since $\Pi\ge0$ on $\mathcal T$.
\end{proof}

If $\eps$ is the parameter of the law and $c_s^2\ne\frac13$, then $\Pi''=-(c_s^2)'/(3c_s^2-1)^3$. So $\Pi$ is convex if and only if $c_s^2$ is a nondecreasing function of $\eps$ below $\frac13$, or a nonincreasing one above $\frac13$. The first case contains $p=K\eps^\gamma$, $\gamma>1$, at densities with $c_s^2<\frac13$. Together with Proposition~\ref{prop:metricsub} and Theorem~\ref{thm:A} we obtain for such laws, as for dust, a description of the limits of the metrics alone, up to strictness and among the metrics for which $\tr T$ has its values in the range of $3p-\eps$.

\begin{example}[the current for $p=\eps$]\label{ex:stiff}
The hypothesis of Theorem~\ref{thm:C} that the densities converge cannot be omitted if one asks for the current, even if $p$ is a linear function of $\eps$. Let $p=\eps$ and $n=\eps^{1/2}$; this law satisfies $dn/n=d\eps/(\eps+p)$. Here $\kappa=2$ and $3p-\eps=2\eps$. Consider at one point, in an orthonormal frame, for $\theta\in\RR/\ZZ$ and with the numbers $a=\frac1{10}$, $\delta=\frac1{100}$
\begin{gather*}
\eps(\theta)=\tfrac52+\tfrac32\sin2\pi\theta,\qquad J(\theta)=(1+\delta)\,\eps(\theta)^{1/2}\,e_0,\\
T(\theta)=\mathrm{diag}\big(5+2a,\ 5,\ \eps(\theta)+a,\ \eps(\theta)+a\big).
\end{gather*}
Then $\tr T(\theta)=2\eps(\theta)$, $|J(\theta)|>n(\eps(\theta))$, and
\[
T(\theta)-\eps(\theta)\,\ginv-2J(\theta)J(\theta)=\mathrm{diag}\big(5+2a-(1+4\delta+2\delta^2)\,\eps(\theta),\ 5-\eps(\theta),\ a,\ a\big)
\]
is positive definite, because $\eps\le4$. All inequalities of a strict subsolution hold for every $\theta$, but not for the means over $\theta$. The mean of $\eps$ is $\frac52$ with $n(\frac52)=1.5811\dots$, but the mean of $J$ has the length $1.01\cdot1.5419\ldots=1.557\dots$

We realise this by an oscillation. Let $g$ be a smooth metric near $0\in\RR^4$ with $g(0)=\mathrm{diag}(-1,1,1,1)$ for which $T[g](0)$ is the mean of $T(\theta)$; there is one, since the second derivatives at a point can be chosen such that the Einstein tensor has any given value. Let $\sg\,J$ be constant and equal to the mean of $J(\theta)$. Put
\[
X(\theta)=\tfrac32\sin2\pi\theta\ \mathrm{diag}(0,0,1,1),\qquad k=dx^1,
\]
with constant components, so $X^{ab}k_b=0$ at every point. The trace of $X$ does not vanish, but with the tensor $\mathsf S_g^\dagger$ of \eqref{eq:symbolinv} in place of \eqref{eq:H}, $\ddot H=8\pi\,\mathsf S_g^\dagger(X)$ with respect to the covector $k$, the metrics $g_\lambda=g+\lambda^{-2}H(x,\lambda x^1)$ satisfy $T[g_\lambda]=T[g]+X(\lambda x^1)+O(\lambda^{-1})$. Let $\mathsf y(\theta)$ be the difference between $(1+\delta)\eps(\theta)^{1/2}$ and its mean. Since $k(\partial_0)=0$, the vector field with the density $\sg\,J+\mathsf y(\lambda x^1)\,\partial_0$ is conserved; let $J_\lambda$ be this density divided by $\sqrt{|g_\lambda|}$, and $\eps_\lambda=\frac12\tr T[g_\lambda]$. In a small ball around $0$ and for large $\lambda$ the values of $(T[g_\lambda],J_\lambda,\eps_\lambda)$ at $x$ are close to those of $(T,J,\eps)$ at $\theta=\lambda x^1$. The $(g_\lambda,J_\lambda,\eps_\lambda)$ are then strict subsolutions with conserved currents, $g_\lambda\to g$ in $C^1$ and $J_\lambda\to J$ in the sense of distributions. By Theorem~\ref{thm:A} with $\eta_0=1/\lambda$ there are exact solutions with the same limits. For the limit $\tr T[g]=5=2\cdot\frac52$ at $0$, but $|J|=1.557\ldots<n(\frac52)$. Hence the second inequality in \eqref{eq:weaksub} fails near $0$.
\end{example}

\section{Bodies with a given exterior field: proof of Theorem~\ref{thm:F}}\label{sec:bodies}

\subsection{Plan and scaling}
We have to find a strict subsolution on a ball that fits to the given exterior field in $C^2$, and whose stress is comparable to the smallest natural size of the pressure. The construction starts from a static ball of mass $M$, adds the deviation of the exterior field from the Schwarzschild field, and corrects the second derivatives at the surface. The difficulty is the momentum density. It is not smaller than the available stress, and has to be carried by the mean current.

Let $\cm=M/R$; this number will be small. We introduce the coordinates $x/R$ and the metric $R^{-2}g_{\rm end}$ and write again $x$ for the coordinates. In these units the body is $\{|x|<1\}$. The components of the scaled metric at $x$ are those of $g_{\rm end}$ at $Rx$. It is $g_1:=g_{\cm}+\mathsf k$, where $g_{\cm}$ is the Schwarzschild metric of mass $\cm$ in isotropic coordinates and, by \eqref{eq:end}, for $\frac12\le|x|\le2$ and in every $C^m$
\begin{equation}\label{eq:kscaled}
\mathsf k_{00},\ \mathsf k_{jl}=O(\cm^3),\qquad\mathsf k_{0j}=O(\cm^2).
\end{equation}
Constants $C$ depend on the exterior field and on the law, but not on $\cm$. Densities are multiplied by $R^2$, and the law becomes $\eps\mapsto R^2p(R^{-2}\eps)$, $R^2n(R^{-2}\eps)$. We write again $p,n$ for these functions. For $0<\eps\le C\cm$ the density in the original units is at most $C\cm^3$. Then \eqref{eq:lawL} gives
\begin{equation}\label{eq:lawscaled}
0\le p(\eps)\le C\cm^{2\gamma-2}\eps^\gamma,\qquad\Big|\frac wn-1\Big|\le C\cm^{3(\gamma-1)}\le C\cm\qquad(0<\eps\le C\cm),
\end{equation}
because $w/n=(1+p/\eps)\exp\int_0^\eps\frac{p\,d\eps'}{\eps'(\eps'+p)}$ and $\gamma>\frac43$. As $p/\eps\to0$ for $\eps\to0$ and $p'\ne\frac13$, we have $p'<\frac13$; so $3p-\eps$ is a strictly decreasing function of $\eps$, and near $0$ its values are the negative numbers near $0$.

\emph{Even and odd.} The map $x^0\mapsto-x^0$ changes the sign of $g_{0j}$. For metrics independent of $x^0$, $T^{jl}$ and $T^{00}$ are therefore even functions of the components $g_{0j}$, and $T^{0j}$ is odd.

\subsection{The static ball}
Let $\mathsf e\ge\max(2,1/(\gamma-1))$ be an integer and $z=1-|x|$, $z_+=\max(z,0)$.

\begin{lemma}\label{lem:ball}
For small $\cm$ there is a static metric $g_*=-\mathsf N^2(dx^0)^2+\psi^4|dx|^2$ on $\RR^4$, $\mathsf N$ and $\psi$ functions of $|x|$, with the following properties. It is $g_{\cm}$ for $|x|\ge1$. For $|x|<1$
\[
T[g_*]=\eps_*\,\uh\uh+p_*(g_*^{-1}+\uh\uh),\qquad\uh=\partial_0/|\partial_0|,\qquad\eps_*=\cm\,c_*\,(1-|x|^2)^{\mathsf e},\qquad p_*=\cm^2\,b_*\,z^{\mathsf e+1},
\]
with a number $c_*$ and a function $b_*$ of $|x|$, smooth on $[0,1]$, both between $1/C$ and $C$. The metric is smooth on $\{|x|\le1\}$, where it differs from the flat metric by $O(\cm)$ in every $C^m$, and for $|x|\ge\frac12$
\begin{equation}\label{eq:Qstar}
g_*=g_{\cm}+z_+^{\mathsf e+2}\,Q_*,\qquad Q_*\ \text{smooth on }\{\tfrac12\le|x|\le1\},\quad Q_*=O(\cm)\ \text{in every }C^m .
\end{equation}
\end{lemma}

\begin{proof}
Let $r=|x|$. For a metric of the given form $T[g_*]$ is diagonal, with an energy density $\eps$, a radial pressure $S_r$ and a tangential pressure $S_t$. A calculation gives
\begin{gather}
\Delta\psi=-2\pi\eps\,\psi^5,\qquad\Delta(\mathsf N\psi)=2\pi\mathsf N\psi^5(\eps+2S_r+4S_t),\label{eq:static1}\\
S_r'=-(\eps+S_r)\frac{\mathsf N'}{\mathsf N}-\frac{2(r\psi^2)'}{r\psi^2}(S_r-S_t),\label{eq:static2}\\
8\pi\psi^4S_r=\frac{4\psi'^2}{\psi^2}+\frac{4\psi'}{r\psi}+\frac{2\mathsf N'}{\mathsf N}\Big(\frac1r+\frac{2\psi'}\psi\Big),\label{eq:static3}
\end{gather}
where $\Delta$ is the flat Laplace operator. (Equation \eqref{eq:static2} is $\nabla_aT^{ab}=0$.)

\step{Existence.} We look for radial functions $\psi_1=\psi$, $\psi_2=\mathsf N\psi$ of class $C^1$ and $p$ of class $C^0$ on the closed unit ball with
\begin{gather*}
\psi_1(x)=1+\frac12\int_{|y|<1}\frac{\eps\,\psi_1^5(y)}{|x-y|}\,dy,\qquad\psi_2(x)=1-\frac12\int_{|y|<1}\frac{\mathsf N\psi_1^5(\eps+6p)(y)}{|x-y|}\,dy,\\
p(r)=\int_r^1(\eps+p)\frac{\mathsf N'}{\mathsf N}\,dr',\qquad\mathsf N=\frac{\psi_2}{\psi_1},\qquad\eps=\cm\,c_*\,(1-r^2)^{\mathsf e},\qquad c_*^{-1}=\int_{|y|<1}(1-|y|^2)^{\mathsf e}\psi_1^5\,dy .
\end{gather*}
Near $(\psi_1,\psi_2,p)=(1,1,0)$ the right sides differ from $(1,1,0)$ by $O(\cm)$, and they are Lipschitz with a constant $O(\cm)$ in $C^1\times C^1\times C^0$. For small $\cm$ there is thus a solution with $\psi_1-1,\psi_2-1=O(\cm)$ in $C^1$, and then $\mathsf N'=O(\cm)$ and $p=O(\cm^2)$. Use the integral formulas for all $x\in\RR^3$, with $\eps=p=0$ outside the ball. As $\int\eps\psi_1^5=\cm$, $\psi=1+\cm/2r$ for $r\ge1$, and $\mathsf N\psi=1-a_*/r$ there with a constant $a_*$. Since $\eps$ and $p$ are Lipschitz functions on $\RR^3$, the metric is of class $C^2$, and by elliptic regularity all functions are smooth for $r<1$ and for $r>1$.

\step{The pressure is isotropic.} By \eqref{eq:static1} $\eps$ is the energy density of $g_*$ and $S_r+2S_t=3p$. Let $\mathsf D=S_r-p$, so $S_t-p=-\frac12\mathsf D$. As $p'=-(\eps+p)\mathsf N'/\mathsf N$, \eqref{eq:static2} gives
\[
\mathsf D'=-\mathsf D\,\frac{\mathsf N'}{\mathsf N}-3\,\frac{(r\psi^2)'}{r\psi^2}\,\mathsf D .
\]
So $\mathsf D\,\mathsf N\,(r\psi^2)^3$ is constant on $(0,\infty)$. It tends to $0$ for $r\to0$; hence $\mathsf D=0$, and $T[g_*]$ has the claimed form with $\eps_*=\eps$, $p_*=p$. For $r>1$ it vanishes. There the terms of order $r^{-3}$ in \eqref{eq:static3} give $2a_*-\cm=0$, so $g_*=g_{\cm}$ for $r\ge1$.

\step{Regularity and size.} Near $r=1$ the functions satisfy, from the inside, ordinary differential equations with smooth coefficients. They are therefore smooth on the closed ball, with $\psi-1,\mathsf N-1=O(\cm)$ in every $C^m$. From $(p\mathsf N)'=-\eps\mathsf N'$, $p(1)=0$ and since $\eps$ is decreasing, $|p|\le C\cm\int_r^1\eps\,dr'\le C\cm\,\eps$. So $\eps+3p\ge\frac12\eps$, and \eqref{eq:static1} gives
\[
(r^2\psi^2\mathsf N')'=4\pi r^2\psi^6\mathsf N(\eps+3p)>0 .
\]
Hence $\mathsf N'=\cm\,r\,\mathsf c(r)$ with a smooth function $\mathsf c$ on $[0,1]$ between $1/C$ and $C$, and
\[
p=\frac1{\mathsf N}\int_r^1\eps\,\mathsf N'\,dr'=\frac{\cm^2c_*}{\mathsf N}\int_r^1(1-r'^2)^{\mathsf e}\,r'\mathsf c(r')\,dr'=\cm^2(1-r^2)^{\mathsf e+1}\,\mathsf b(r)
\]
with a smooth function $\mathsf b$ on $[0,1]$ that also lies between $1/C$ and $C$.

\step{Near the surface.} The function $\psi-(1+\cm/2r)$ vanishes at $r=1$ together with its first derivative, and $\frac1{r^2}(r^2(\,\cdot\,)')'$ of it is $-2\pi\eps\psi^5$, which is $z^{\mathsf e}$ times a smooth function of size $O(\cm)$. So it is $z^{\mathsf e+2}$ times a smooth function of size $O(\cm)$. The same holds for $\mathsf N\psi-(1-\cm/2r)$, since $p$ contains the factor $z^{\mathsf e+1}$. This gives \eqref{eq:Qstar}.
\end{proof}

\subsection{The metric of the subsolution}
For a metric $g$ and a covector $\xi$ with $\xi^2:=\ginv(\xi,\xi)\ne0$ let $\mathsf S_g(\xi)[Q]$ be the part of $G^{ab}$ with second derivatives when $\partial_c\partial_dg_{ab}$ is replaced by $\xi_c\xi_dQ_{ab}$. If $X^{ab}\xi_b=0$, then \eqref{eq:Ric} shows that
\begin{equation}\label{eq:symbolinv}
\mathsf S_g^\dagger(X)_{ab}:=-\frac2{\xi^2}\Big(X_{ab}-\tfrac12g_{ab}X^c{}_c\Big)\qquad\text{satisfies}\qquad\mathsf S_g(\xi)[\mathsf S_g^\dagger(X)]=X .
\end{equation}
The kernel of $\mathsf S_g(\xi)$ consists of the tensors $\xi_av_b+v_a\xi_b$, for every $g$ with $\xi^2\ne0$.

Let $Q$ be smooth on $\{\frac12\le|x|\le1\}$ and let $g$ be one of the vacuum metrics $g_{\cm}$, $g_1$. As $T[g]=0$, for $z>0$
\begin{equation}\label{eq:surface}
8\pi\,T[g+z^{\mathsf e+2}Q]=(\mathsf e+2)(\mathsf e+1)\,z^{\mathsf e}\,\mathsf S_g(dz)[Q]+z^{\mathsf e+1}\cdot(\text{smooth up to }z=0).
\end{equation}

By Lemma~\ref{lem:ball} $\eps_*=\eps_\partial z^{\mathsf e}+O(z^{\mathsf e+1})$ with the constant $\eps_\partial=2^{\mathsf e}\cm c_*$. For a metric $g$ for which $\partial_0$ is timelike let $\uh_g=\partial_0/|\partial_0|_g$ and $X_g=\frac{8\pi \eps_\partial}{(\mathsf e+2)(\mathsf e+1)}\uh_g\uh_g$. Since $dz(\partial_0)=0$, \eqref{eq:symbolinv} applies with $\xi=dz$. On the unit sphere let
\[
Q_1=\mathsf S^\dagger_{g_1}(X_{g_1})-\mathsf S^\dagger_{g_{\cm}}(X_{g_{\cm}}),
\]
and extend $Q_1$ to be constant along the radii. From \eqref{eq:kscaled} and $\eps_\partial=O(\cm)$ we get
\begin{equation}\label{eq:qsize}
(Q_1)_{0j}=O(\cm^3),\qquad (Q_1)_{00},\ (Q_1)_{jl}=O(\cm^4)\qquad\text{in every }C^m .
\end{equation}
Let $\chi_1,\chi_2$ be smooth functions of $|x|$, $\chi_1=0$ for $|x|\le\frac12$, $\chi_1=1$ for $|x|\ge\frac34$, $\chi_2=1$ for $z\le\frac1{16}$, $\chi_2=0$ for $z\ge\frac18$, and
\begin{equation}\label{eq:g0}
g_0=g_*+\chi_1\,\mathsf k+\chi_2\,z_+^{\mathsf e+2}\,Q_1 .
\end{equation}
For $|x|\ge1$ this is $g_1$, the given field. It is of class $C^{\mathsf e+1}$, so at least $C^3$, on $\RR^4$ and smooth on $\{|x|\le1\}$. For $0\le z\le\frac1{16}$ we have $g_0=g_1+z^{\mathsf e+2}(Q_*+Q_1)$. By \eqref{eq:surface} for $g_{\cm}$ and Lemma~\ref{lem:ball}, $\mathsf S_{g_{\cm}}(dz)[Q_*]=X_{g_{\cm}}$ at $z=0$, so $Q_*=\mathsf S^\dagger_{g_{\cm}}(X_{g_{\cm}})$ plus an element of the kernel there. Hence $Q_*+Q_1=\mathsf S^\dagger_{g_1}(X_{g_1})$ plus an element of the kernel, and
\begin{equation}\label{eq:Tsurface}
T[g_0]=\eps_\partial z^{\mathsf e}\,\uh\uh+z^{\mathsf e+1}\cdot(\text{smooth up to }z=0),\qquad\uh=\uh_{g_0}.
\end{equation}
Because of the term with $Q_1$, the leading part of the energy tensor of $g_0$ at the surface is matter at rest.

\begin{lemma}\label{lem:sizesF}
Let $T=T[g_0]$, $\ufl=g_0(\uh,\cdot)$, $\varpi^j=T(\ufl,dx^j)$ and $E=T(\ufl,\ufl)$. For small $\cm$ and $|x|<1$
\[
|T^{jl}-p_*g_0^{jl}|\le C\cm^3z^{\mathsf e+1},\qquad|\varpi^j|\le C\cm^2z^{\mathsf e+1},\qquad|E-\eps_*|\le C\cm\,\eps_* .
\]
\end{lemma}

\begin{proof}
\emph{Away from the surface,} $z\ge\frac1{16}$, all these quantities are smooth functions of the metric and its first two derivatives, and $z$ is bounded below. The difference $g_0-g_*$ has an even part $O(\cm^3)$ and an odd part $O(\cm^2)$ in $C^2$. $T^{jl}$ and $E$ are even and $\varpi^j$ is odd, and for $g_*$ they are $p_*g_*^{jl}$, $\eps_*$ and $0$. Hence the errors in $T^{jl}$ and $E$ are $O(\cm^3)$, $\varpi^j=O(\cm^2)$, and $p_*(g_0^{jl}-g_*^{jl})=O(\cm^5)$.

\emph{Near the surface,} $z\le\frac1{16}$, write $T[g+z^{\mathsf e+2}Q]=z^{\mathsf e}\mathsf F(g,Q)$ for a vacuum metric $g$. Here $\mathsf F$ is a smooth function of $x$ and of the $2$-jets of $g$ and $Q$, up to $z=0$, and it vanishes for $Q=0$. We compare $\mathsf F(g_1,Q_*+Q_1)$ with $\mathsf F(g_{\cm},Q_*)$. The components $\mathsf F^{jl}$ are even in the odd parts $\mathsf k_{0j}$, $(Q_1)_{0j}$ taken together, and $Q_*=O(\cm)$. So by \eqref{eq:kscaled} and \eqref{eq:qsize} the difference of the $\mathsf F^{jl}$ is
\[
O\big(\cm\cdot\cm^3\big)+O\big(\cm^4\big)+O\big(\cm^2\cdot\cm^3\big)+O\big(\cm\cdot(\cm^2)^2\big)=O(\cm^4)\qquad\text{in }C^1;
\]
the four terms come from the even part of $\mathsf k$, the even part of $Q_1$, the product of the odd parts, and the square of the odd part of $\mathsf k$. By \eqref{eq:Tsurface} both $\mathsf F^{jl}$ vanish at $z=0$, since $\uh$ has no spatial components. The difference is then at most $C\cm^4z$, and $|T^{jl}-p_*g_*^{jl}|\le C\cm^4z^{\mathsf e+1}$. In the same way $z^{-\mathsf e}\varpi^j$ is odd, so it is $O(\cm\cdot\cm^2)+O(\cm^3)$ in $C^1$, and by \eqref{eq:Tsurface} it vanishes at $z=0$. Finally $z^{-\mathsf e}(E-\eps_*)$ is even and $O(\cm^4)$.
\end{proof}

\subsection{The current}
Since $\partial_0$ is a Killing field, the vector $\mathsf J^a:=-T^{ab}(g_0)_{b0}$ satisfies $\nabla_a\mathsf J^a=0$. For every smooth function $N_1$ that is independent of $x^0$, $\nabla_a(N_1\partial_0^a)=0$. Let $\mathsf V=|\partial_0|=1+O(\cm)$, and let $\varpi$ be the vector orthogonal to $\uh$ with $dx^j(\varpi)=\varpi^j$. Then $T^{ab}\ufl{}_b=-E\uh^a+\varpi^a$, and
\begin{equation}\label{eq:J0F}
J_0:=\mathsf J+N_1\partial_0=N_u\uh-\mathsf V\varpi ,
\end{equation}
where the function $N_u>0$ can be prescribed by the choice of $N_1$. We use the conserved momentum of the metric itself as the spatial part of the particle current.

\step{The law.} Let $g_{jl}^\perp$ be the metric on the orthogonal complement of $\uh$ in the coordinates $x^j$; its inverse is $g_0^{jl}$. By Lemma~\ref{lem:sizesF}
\[
\tr T=-E+g^\perp_{jl}T^{jl}=-\eps_*(1+O(\cm)).
\]
So for small $\cm$ there is a unique smooth positive function $\eps_0$ on $\{|x|<1\}$ with $3p(\eps_0)-\eps_0=\tr T$, and $\eps_0=\eps_*(1+O(\cm))$ by \eqref{eq:lawscaled}. We write $p,w,n,\kappa$ for the values of the law at $\eps_0$. By \eqref{eq:lawscaled} and since $\mathsf e\gamma\ge\mathsf e+1$,
\begin{equation}\label{eq:psmall}
p\le C\cm^{2\gamma-2}(\cm z^{\mathsf e})^\gamma\le C\cm^{3\gamma-4}\,\cm^2z^{\mathsf e+1}\le C\cm^{3\gamma-4}\,p_* .
\end{equation}
Here the hypothesis $\gamma>\frac43$ is used: the pressure of the law is small compared with the pressure that is needed to support the body.

\step{The length of the current.} Let $\Sigma=g^\perp_{jl}(T^{jl}-p\,g_0^{jl})=3p_*(1+o(1))$, where $o(1)$ is for $\cm\to0$, uniformly in $x$. Define $N_u$ by
\[
\kappa|J_0|^2=w+\tfrac12\Sigma,\qquad\text{that is}\qquad N_u^2=\mathsf V^2g_0(\varpi,\varpi)+\kappa^{-1}\big(w+\tfrac12\Sigma\big).
\]
We have $\kappa^{-1}w=n^2$, $\Sigma/w\le C\cm$ and $g_0(\varpi,\varpi)/n^2\le C\cm^2$. It follows that $N_u=n(1+O(\cm))$, and with \eqref{eq:lawscaled}
\begin{equation}\label{eq:kNV}
\kappa N_u\mathsf V=\frac wn(1+O(\cm))=1+O(\cm).
\end{equation}

\begin{lemma}\label{lem:AF}
The stress $A_0=T-p\,g_0^{-1}-\kappa J_0J_0$ has in a $g_0$-orthonormal frame with first vector $\uh$ the form
\[
A_0=p_*\big[\mathrm{diag}(\tfrac32,1,1,1)+o(1)\big]\qquad(\cm\to0),\ \text{ uniformly for }|x|<1 .
\]
So $(g_0,J_0,\eps_0)$ is a strict subsolution on $\Omega=\RR\times\{|x|<1\}$ for small $\cm$.
\end{lemma}

\begin{proof}
We have $dx^j(J_0)=-\mathsf V\varpi^j$ and $\ufl(J_0)=-N_u$.

\emph{Spatial part.} $A_0^{jl}=T^{jl}-p\,g_0^{jl}-\kappa \mathsf V^2\varpi^j\varpi^l$. As $\kappa=w/n^2\le C(\cm z^{\mathsf e})^{-1}$, the last term is at most $C\cm^3z^{\mathsf e+2}$. With Lemma~\ref{lem:sizesF} and \eqref{eq:psmall} $A_0^{jl}=p_*(g_0^{jl}+o(1))$.

\emph{Mixed part.} $A_0(\ufl,dx^j)=\varpi^j-\kappa N_u\mathsf V\varpi^j=O(\cm)\,\varpi^j=O(\cm)\,p_*$ by \eqref{eq:kNV}. Here the momentum density, which by itself is of the order of $p_*$, is cancelled by the current.

\emph{Energy.} By \eqref{eq:trA} $\tr A_0=\kappa|J_0|^2-w=\frac12\Sigma$. Hence $A_0(\ufl,\ufl)=g^\perp_{jl}A_0^{jl}-\frac12\Sigma=\frac12\Sigma-\kappa \mathsf V^2g_0(\varpi,\varpi)=\frac32p_*(1+o(1))$.

These formulas show that $A_0>0$ and $\tr A_0>0$. The trace condition holds by the definition of $\eps_0$.
\end{proof}

\subsection{End of the proof}
Fix $\cm$, that is $R=M/\cm$, so small that all this holds. Apply Theorem~\ref{thm:B}, in the version (iv) independent of $x^0$, on $\Omega=\RR\times\{|x|<1\}$ to $(g_0,J_0,\eps_0)$, with an $\eta_0\le z^2$ that is so small that $\partial_0$ is timelike for every metric $g$ with $|g-g_0|\le\eta_0$.

The hypotheses of Lemma~\ref{lem:boundary} are satisfied near every boundary point. By Lemma~\ref{lem:AF} $\tr A_0\ge|A_0|/C$, and $|A_0|\le Cp_*\le Cw$, $|J_0|\le Cn$. The direction $J_0/|J_0|$ differs from $\uh$ by $O(\cm)$, $w\to0$ at $\partial\Omega$, and $g_0$ is of class $C^2$ beyond $\partial\Omega$. Therefore $g$, extended by $g_0=g_1$, is of class $C^2$ on $\RR^4$. It solves Einstein's equations for $|x|<1$ with the density $\eps_0>0$ and for $|x|>1$ in vacuum; at $|x|=1$ both sides vanish by continuity, since $\eps_0\to0$ and the directions of $u$ stay in a compact set.

\step{Conservation.} Let $\mathfrak j_0=\sqrt{|g_0|}J_0$ for $|x|<1$ and $0$ otherwise. This is continuous and $|\mathfrak j_0|\le Cz_+^{\mathsf e}\le Cz_+^2$. With the functions $\chi_r$ from the proof of Lemma~\ref{lem:glue} $\int\mathfrak j_0^a\partial_a\varphi\,dx=-\lim_{r\to0}\int\varphi\,\mathfrak j_0^a\partial_a\chi_r\,dx=0$ for every test function $\varphi$ on $\RR^4$. Lemma~\ref{lem:glue} therefore applies with $\Omega_0=\{|x|<1\}$, and $\nabla_a(nu^a)=0$ on $\RR^4$.

\step{The family.} Apply Theorem~\ref{thm:E}(b), stationary case, on $\Omega$ with $Z=\RR\times\{\frac34\le|x|<1\}$. By Remark~\ref{rem:familybd} all members of the family can be extended by $g_0$ to $C^2$ metrics on $\RR^4$, and they have the properties shown above. Let $\Psi$ be a $C^2$ isometry of $\RR^4$ from one member $g$ to another member $g'$ that is the identity for $|x|\ge1$. On the connected set $\{|x|>\frac34\}$ both metrics coincide. The set of the points $x$ in it with $\Psi(x)=x$ and $d\Psi_x=1$ is closed there and not empty. It is also open, since $\Psi$ maps the geodesics of $g$ from $x$ to the geodesics of $g'$ with the same initial velocities, which are the same curves near $x$. So $\Psi$ is the identity on $\{|x|>\frac34\}$, hence on $Z$, and maps $\Omega$ to $\Omega$. By Theorem~\ref{thm:E}(b) $g=g'$. \qed

\section{Dust and collisionless matter: proof of Theorem~\ref{thm:G}}\label{sec:vlasov}

\begin{proof}[Proof of Theorem~\ref{thm:G}]
\step{The subsolution.} As $g(v,v)=-1$, $\tr T=-\int \mathfrak f\,dv=-n$. So $n$ is smooth on $\Omega$, and $\Omega_0$ is open. On $\Omega_0$ consider the law of dust, $\eps=n$, $p=0$, $\kappa=1/n$. The trace condition holds. The function $\mathfrak f(x,\cdot)/n$ is a probability density for $v\in\mathcal H_x$; let $\EE$ be its mean. Then $J_0=n\,\EE[v]$ and
\[
A_0=T-\tfrac1nJ_0J_0=n\,\big(\EE[vv]-\EE[v]\EE[v]\big)=n\,\Cov(v).
\]
For $x\in\Omega_0$ the support of $\mathfrak f(x,\cdot)$ contains an open subset of the hyperboloid $\mathcal H_x$, which lies in no affine hyperplane. Hence $A_0>0$, and $|J_0|>n$ by the reversed triangle inequality. Thus $(g,J_0,n)$ is a strict subsolution for dust on $\Omega_0$.

\step{The boundary of $\Omega_0$.} Let $\mathcal Q\subset\Omega$ be compact. We show that \eqref{eq:bdcond} holds on $\mathcal Q\cap\Omega_0$ with one constant. Let $v,v'$ be independent with the density $\mathfrak f/n$. Then
\[
\tr\Cov(v)=\tfrac12\EE\big[g(v-v',v-v')\big],\qquad|\Cov(v)|\le\tfrac12\EE\big[|v-v'|^2\big].
\]
The velocities in the support of $\mathfrak f$ over $\mathcal Q$ stay in a compact set. In an orthonormal frame $v^0=(1+|\mathbf v|^2)^{1/2}$ with the spatial part $\mathbf v$ of $v$, so $|v^0-v'^0|\le(1-\delta)|\mathbf v-\mathbf v'|$ with a constant $\delta\in(0,1)$, and $g(v-v',v-v')\ge\delta\,|\mathbf v-\mathbf v'|^2\ge|v-v'|^2/K_0$. So $\tr A_0\ge|A_0|/K_0$. The other two inequalities, $|A_0|\le K_0n$ and $|J_0|\le K_0n$, are clear. The directions of $J_0$ over $\mathcal Q\cap\Omega_0$ stay in a compact set of timelike directions, so it does not matter which of the norms is used.

\step{Conclusion.} Apply Theorem~\ref{thm:B} on $\Omega_0$ with $\eta_0\le\min\big(\frac1\nu,\dist(x,\RR^4\setminus\Omega_0)^2\big)$. This gives $g_\nu\in C^2(\Omega_0)$ and $u_\nu$ with the density $n$. As $n\to0$ at the points of $\partial\Omega_0\cap\Omega$, Lemma~\ref{lem:boundary} shows that $g_\nu$, extended by $g$, is of class $C^2$ on $\Omega$, and that $u_\nu$ is bounded on $\mathcal Q\cap\Omega_0$, uniformly in $\nu$: the lemma bounds $|u_\nu|_{J_0}$ in the norm that belongs to $g$, and over $\mathcal Q\cap\Omega_0$ this norm is equivalent to $|\cdot|$. So Einstein's equations hold at every point of $\Omega$, with vacuum outside $\Omega_0$, and $|g_\nu-g|+|\partial g_\nu-\partial g|\le\frac1\nu$ on $\Omega$. The density $\mathfrak j_0=\sg J_0$ is continuous and conserved on $\Omega$ and vanishes outside $\Omega_0$. By Lemma~\ref{lem:glue} the current $nu_\nu$, extended by $0$, is conserved on $\Omega$, and $\sqrt{|g_\nu|}\,nu_\nu^a-\sg J_0^a=\partial_b(1_{\Omega_0}\beta_\nu^{ab})\to0$ in the sense of distributions, as $|\beta_\nu|\le\frac1\nu$.
\end{proof}

\section{Regularity of the velocity, and open questions}\label{sec:sharp}

\subsection{H\"older exponents}
The frequencies in Sections~\ref{sec:oneterm} and~\ref{sec:iteration} grow very fast from step to step, and no H\"older exponent for $u$ is obtained. For the incompressible Euler equations the exponent $\frac13$ of Onsager separates two kinds of behaviour. Above it the kinetic energy is conserved \cite{ConstantinETiti1994}, below it there are solutions that do not conserve it \cite{Isett2018,BuckmasterDeLellisSzekelyhidiVicol2019}, also near given subsolutions \cite{DaneriSzekelyhidi2017}. For the rigid side in compressible and in relativistic fluids see \cite{FeireislGwiazdaSwierczewskaWiedemann2017,EyinkDrivas2018}, for the exponents in the presence of a second conservation law \cite{DeLellisKwon2022}, and for isometric embeddings \cite{CaoHirschInauen2025}.

\emph{Announcement.} The author has treated the exponents for Theorem~\ref{thm:A} with the same methods and the same use of AI (Section~\ref{sec:ai}) in unpublished companion texts. Nothing in this paper depends on them, and their claims should be regarded as unproved until the texts are available. They say that the threshold, for solutions without symmetry, is $\frac13$ for every law with $dn/n=d\eps/(\eps+p)$ and $0\le c_s^2\le1$, dust, radiation and stiff matter included. For $\alpha<\frac13$, on compact parts of $\Omega$ and with a constant $\eta_0$, solutions as in Theorem~\ref{thm:A} without conservation exist with $u\in C^{0,\alpha}$, if $dx^0$ is timelike for $g_0$; the construction uses thin tubes in place of plane waves. For $\alpha>\frac13$ the current $nu$ of every solution with $\eps,u\in C^{0,\alpha}$ is conserved, and such solutions with $\eps>0$ are not dense near all strict subsolutions. Dust with $u\in C^{0,\alpha}$, $\alpha>\frac13$, moves along geodesics and solves the Vlasov equation, and the limits of such solutions in $C^1$ solve the Einstein--Vlasov equations; the strict subsolutions that are such limits form a nowhere dense set in the $C^2$ topology. If the particle number has to be conserved, only $\alpha<0.0375$ is reached so far.

\subsection{Open questions}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Smooth solutions.} Is there a strict subsolution that is a $C^1_{loc}$ limit of \emph{smooth} solutions, or of solutions with a Lipschitz continuous velocity?
\item \emph{The exponent.} What happens for velocities of class $C^{0,1/3}$? Does the threshold change if the particle number has to be conserved?
\item \emph{Larger classes.} What are the limits if the first derivatives of the metrics are only bounded, as in the problem of Huneau and Luk \cite{HuneauLuk2024survey}? Gravitational waves then contribute, too.
\item \emph{Limits without a hypothesis on the densities.} What are the $C^1_{loc}$ limits of metrics for laws covered neither by Theorem~\ref{thm:D} nor by Proposition~\ref{prop:convex}? What are those of the pairs $(g,J)$ for the laws $p=c_s^2\,\eps+\mathrm{const}$, $c_s^2\ne0,\frac13$? For $p=\eps$ see Example~\ref{ex:stiff}.
\item \emph{Stronger fields.} How small can $R/M$ be in Theorem~\ref{thm:F}?
\item \emph{Selection.} Is there a physical principle, for instance the limit of small viscosity, that excludes these solutions or selects some of them?
\item \emph{Uniqueness.} Does a smooth solution of the coupled system agree, up to isometry, with every solution of the class considered here that has the same data?
\end{enumerate}

\raggedbottom
\section{Verification and use of AI}\label{sec:ai}

The results and proofs in this paper were developed with an AI system (Claude, by Anthropic) that was directed by the author. The author chose the questions and organised the work and the checks; the mathematical arguments, the computations and the drafts of the text were produced by the AI system.
\responsibility{The author takes responsibility for the content. At the date of this text no human expert has checked the proofs.}

The following was done to find errors. A proof of Theorem~\ref{thm:A} was written a second time in a session of the AI system that had seen only the statement. It uses the same method with a different decomposition of the stress; the matrix $\mathsf H$ in Lemma~\ref{lem:decomp}(a) and the global frame in Proposition~\ref{prop:later} are taken from it. Another session, which had seen no proof, tried to refute the theorem and failed. Further sessions examined the proofs line by line, looking for errors. Every proof in this paper was read in this way, in its present form up to small corrections, by at least one session that had not written it. Lemma~\ref{lem:boundary} was afterwards stated in a stronger form, with one metric for all points, and its proof was written out in more detail. In this form it was read by one further session that had not written it. This session found no error in it; the bound for $|u|_{J_0}$ and its short proof were added at its suggestion. The changes that were then made, this bound among them, were read by another session, which had written none of them and altered only a few words. The readings before had revealed gaps in proofs and statements that were false as written. For instance, $\eta_0$ has to be independent of $x^0$ in the stationary case, the converse in Theorem~\ref{thm:D}(d) needs the hypothesis $\tr T=0$, and for laws $p=c_s^2\,\eps+\mathrm{const}$ the convergence of the densities cannot be dropped in general if the current is included; Example~\ref{ex:stiff} was found on this occasion. All readers were sessions of the same AI system, so they are not independent like human referees, and their errors may be correlated.

The algebra at a point was checked by computer algebra: the formulas of Section~\ref{sec:iteration} for $N_\tau$, $\kappa_\tau$ and $\zeta$, the decomposition \eqref{eq:twelve}, the linearised scalar curvature and its adjoint, the mean in Lemma~\ref{lem:q}, and the equations of the static ball. There were also numerical tests: a chain of $15$ steps of the iteration at one point with $60$ digits; one step of Proposition~\ref{prop:one} on curved backgrounds with the full Einstein tensor, in which the errors decreased with $\lambda$ as stated; the operators $\Sp$ and $\Rp$ in three variables on a curved background; and the subsolution of Theorem~\ref{thm:F} for the Kerr metric at a number of points. The complete correction in mode II and the removal of the kernel were computed only for fields that depend on one variable.

Parts of this paper have been proved formally in Lean~4 with the library Mathlib. The proofs were checked by AI systems and by the kernel of Lean, by no human expert. Names in \texttt{this type} are those of the formal theorems. \emph{Theorem~\ref{thm:A}} is proved completely for laws that are parametrised by $3p-\eps$, dust included, and for strict subsolutions with a conserved current: (i) to (iii), with the bounds in (iii) for each component, are \texttt{theoremA\_\allowbreak oriented}, and (iv) is \texttt{theoremA\_\allowbreak stationary\_\allowbreak oriented}. For the same laws the following is proved. \emph{Theorem~\ref{thm:C}} is \texttt{Closure.\allowbreak theoremC\_\allowbreak text}. That every strict subsolution with a conserved current is such a limit is \texttt{Closure.\allowbreak weakL2\_\allowbreak oriented}. \emph{Theorem~\ref{thm:E}(a)}, in the situation of Theorem~\ref{thm:A}, is \texttt{Loc.\allowbreak locality}. Of \emph{Theorem~\ref{thm:E}(b)} a weaker form is proved (\texttt{Loc.\allowbreak theoremA2\_\allowbreak id}): a family of solutions, indexed by all sequences of zeros and ones, that coincide on $Z$ and have different metrics, no two of which are related by a $C^2$ isometry of $\Omega$ that is the identity on $Z$. If $x^0$ is a time function, the solutions can be chosen to differ only in a compact set that lies in the domain of dependence of an earlier surface $x^0=\mathrm{const}$ (\texttt{Loc.\allowbreak loss\_\allowbreak of\_\allowbreak determinism}), and \texttt{Loc.\allowbreak dust\_\allowbreak indeterminism} is an example for dust without any hypothesis; the common past is a solution of low regularity there, too. Of \emph{Theorem~\ref{thm:D}} both inequalities in (a) are proved (\texttt{Closure.\allowbreak limit\_\allowbreak affine}), and the inequalities in (b) if the velocities are continuous and the currents converge to a continuous timelike field (\texttt{Closure.\allowbreak limit\_\allowbreak dust\_\allowbreak pair}).

\emph{At the boundary}, the bounds of Lemma~\ref{lem:boundary} are proved for the solutions of Theorem~\ref{thm:A} with a conserved current, for all points of $\Omega$ together and with one function $K(\cdot)$ (\texttt{theoremA\_\allowbreak bounded}). The norms are those of the coordinate components. The hypothesis at $x$ contains in addition that $|g_0|$, $|g_0^{-1}|$ and the components of $J_0/n_0$ are at most $K_0$, and of the two bounds for $u$ in the conclusion only the one for the components of $u$ is stated, not the one for the angle. The gluing is proved, too (\texttt{boundary\_\allowbreak step}, \texttt{boundary\_\allowbreak step\_\allowbreak stationary}). Let $g_0$ be a Lorentzian metric of class $C^{1,1}$ on an open set $M\subset\RR^4$, and let $(g_0,J_0)$ be a strict subsolution on an open set $\Omega\subset M$ that near every point of $M\setminus\Omega$ satisfies this hypothesis and $w_0,n_0\le K_0$ with some constant $K_0$, and let its current density continue to a conserved one on $M$. Then $g_0$ can be replaced in $\Omega$, and only there, by an exact solution. The new metric is $C^{1,1}$ on $M$, and $C^2$ if $g_0$ is $C^2$ and $w_0\to0$ at the edge; current, energy and momentum are conserved on $M$. For vacuum outside see \texttt{fill\_\allowbreak vacuum}.

\emph{Theorem~\ref{thm:B}}, and with it Theorem~\ref{thm:dust}, is proved only in a restricted form (\texttt{Exact.\allowbreak exactSolutions\_\allowbreak oriented}, \texttt{Exact.\allowbreak law\_\allowbreak exact}): for every law, radiation included, and with exactly the given density, pressure and particle density, but only in null coordinates, on a domain that is invariant along the lines of $\partial_0$ up to $x^0=T$, for $x^0<T'$ with any $T'<T$, and with a conserved current. There are no bounds at the boundary in this form, and no stationary solutions. An application is \texttt{Exact.\allowbreak radiation\_\allowbreak background}: near every smooth solution for radiation, in null coordinates on such a domain, there are solutions for radiation whose pressure is smaller by exactly a constant factor.

\emph{Not} proved in Lean are: the versions without conservation; Theorems~\ref{thm:dust} and~\ref{thm:B} in general, and Lemma~\ref{lem:boundary} for the solutions of Theorem~\ref{thm:B}; the statement on common embeddings in Theorem~\ref{thm:E}(b), the stationary case of Theorem~\ref{thm:E}(b), and Theorem~\ref{thm:E} in the situation of Theorem~\ref{thm:B}; Theorem~\ref{thm:D}(b) without the hypotheses on the velocities and the currents named above, in particular the convergence of a subsequence, and (c) and~(d) there; Propositions~\ref{prop:metricsub} and~\ref{prop:convex}; and Theorems~\ref{thm:F} and~\ref{thm:G}. For Theorem~\ref{thm:F} only the general gluing is available, not the subsolution inside the body and its bounds. The formal proof that belongs to \cite{Drazsky2026Kerr} concerns other bodies and does not prove any part of Theorem~\ref{thm:F}.

The formal proofs follow an earlier text, in which some constants and decompositions are different. They use only the three standard axioms of Lean. They were compiled from the sources in an empty directory and were accepted by Lean's own checker and by a second, independently written one (\texttt{nanoda}); both rejected a false theorem that was planted as a test. Such programs do not check whether a formal statement means what the text says. Sessions of the AI system that had not written the formal proofs compared the statements, with the result that they agree within the restrictions named here. The formal proofs, programs for numerical tests and the logs of our runs are in \cite{Package}. The file \texttt{lean/THEOREMS.md} there lists which statement of this paper is which theorem in Lean, with all restrictions.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}